\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{49d34b400eccfaf74a705e9838c63c63d9e5cb796c896a6054f7aa07e9e73bf3}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\nrm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ind}[1]{\mathbf 1_{#1}}
\newcommand{\dd}{\mathrm d}
\newcommand{\orth}[1]{#1^{\perp}}
\newcommand{\T}[1]{T_{#1}}
\newcommand{\Stab}[2]{S_{#1}(#2)}
\newcommand{\hs}[2]{H(#1,#2)}
\newcommand{\Phibar}{\bar\Phi}
\newcommand{\Phiinv}{\Phi^{-1}}
\newcommand{\HS}[2]{\mathrm{HS}_{#1}(#2)}
\newcommand{\Mk}[1]{M_{#1}}
\newcommand{\Qf}[1]{Q_{#1}}
\newcommand{\pdf}[1]{p_{#1}}
\newcommand{\Pup}{\mathcal P}
\newcommand{\Jlo}[1]{J_{#1}}
\newcommand{\Band}[3]{\mathrm{Band}(#1,#2,#3)}
\newcommand{\Cell}[2]{C_{#2}(#1)}
\newcommand{\ck}[1]{c_{#1}}
\newcommand{\lamb}{\bar\lambda}
\newcommand{\rs}[2]{#1^{(#2)}}
\newcommand{\bary}[1]{m_{#1}}
\newcommand{\Wd}[4]{W_{#1,#2,#3}[#4]}
\newcommand{\htil}[1]{h_{#1}}
\newcommand{\quant}[1]{q_{#1}}
\newcommand{\Sm}{\mathsf S}
\newcommand{\In}[1]{I_{#1}}

\newcommand{\OUg}[2]{\mathcal G_{#1}#2}
\newcommand{\OUh}[2]{\mathcal H_{#1}#2}
\newcommand{\OUd}[2]{D_{#1}#2}
\DeclareMathOperator{\Lev}{Lev}

\title{Asymptotic minimisation of Gaussian noise stability at fixed negative correlation}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Gaussian noise stability at fixed negative correlation}

\hypersetup{
  pdftitle={Asymptotic minimisation of Gaussian noise stability at fixed negative correlation},
  pdfauthor={Yifeng Li},
  pdfsubject={Let gamma\_d be the standard Gaussian measure on R\textasciicircum d and, for rho in (-1,1), let S\_rho(A) = P(X in A, Y in A) be the noise stability of a measurable set A, where X and Y are jointly Gaussian standard vectors in R\textasciicircum d with E XY\textasciicircum T = rho I; put c\_k = Gamma(1/(1+rho))\textasciicircum 2 k\textasciicircum(-(1-rho)/(1+rho)) (4 pi log k)\textasciicircum(-rho/(1+rho)) / sqrt(1-rho\textasciicircum 2). For every fixed rho in (-1,0) we prove that the total noise stability of every partition of R\textasciicircum d into k measurable sets is at least (1-epsilon) c\_k for every epsilon > 0 and all k >= k\_0(rho,epsilon), uniformly in the dimension d and with no condition on the measures of the sets. The standard simplex partitions into k cells, which exist when k <= d+1, have total noise stability (1+o(1)) c\_k uniformly in d; for rho in (-1,0) this asymptotic value is due to de Klerk, Pasechnik and Warners. Consequently the total noise stability of a standard simplex partition divided by the infimum over all partitions into k measurable sets tends to 1 as k tends to infinity, uniformly in d >= k-1. This is the asymptotic form, at fixed negative correlation and for many cells, of the lower bound in the Standard Simplex Conjecture of Isaksson and Mossel. The lower bound rests on a structure theorem: for every rho in (-1,0), every C and every epsilon > 0 there are L and p\_0 > 0, independent of d, such that every measurable A with gamma\_d(A) = Phibar(b) = p in (0,p\_0], Phibar the standard normal tail, and S\_rho(A) <= C S\_rho(\{x : <w,x> >= b\}) for every unit vector w satisfies gamma\_d(A minus \{x : |b(<u,x> - b)| <= L\}) <= epsilon p for some unit vector u. The results are formalised in Lean 4.},
  pdfkeywords={Gaussian noise stability, Gaussian partitions, standard simplex conjecture, negative correlation, Borell's inequality, transport inequalities, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $\gamma_d$ be the standard Gaussian measure on $\R^d$ and, for $\rho\in(-1,1)$, let
$\Stab\rho A=\Prob(X\in A,\,Y\in A)$ be the noise stability of a measurable set $A\subseteq\R^d$,
where $X$ and $Y$ are jointly Gaussian standard vectors in $\R^d$ with $\E XY^{\mathsf T}=\rho I$. Put
$\ck k=\Gamma(1/(1+\rho))^2k^{-(1-\rho)/(1+\rho)}(4\pi\log k)^{-\rho/(1+\rho)}/\sqrt{1-\rho^2}$.
For every fixed $\rho\in(-1,0)$ we prove that the total noise stability $\sum_i\Stab\rho{A_i}$ of
every partition of $\R^d$ into $k$ measurable sets $A_i$ is at least $(1-\varepsilon)\ck k$ for every
$\varepsilon>0$ and all $k\ge k_0(\rho,\varepsilon)$, uniformly in the dimension $d$ and with no
condition on the measures of the sets. The standard simplex partitions into $k$ cells, which exist
when $k\le d+1$, have total noise stability $(1+o(1))\ck k$ uniformly in $d$; for $\rho\in(-1,0)$ this
asymptotic value is due to de Klerk, Pasechnik and Warners. Consequently the total noise stability
of a standard simplex partition divided by the infimum over all partitions into $k$ measurable sets
tends to $1$ as $k\to\infty$, uniformly in $d\ge k-1$. This is the asymptotic form, at fixed negative
correlation and for many cells, of the lower bound in the Standard Simplex Conjecture of Isaksson and
Mossel. The lower bound rests on a structure theorem: for every $\rho\in(-1,0)$, every $C$ and every
$\varepsilon>0$ there are $L$ and $p_0>0$, independent of $d$, such that every measurable $A$ with
$\gamma_d(A)=\Phibar(b)=p\in(0,p_0]$, $\Phibar$ the standard normal tail, and
$\Stab\rho A\le C\,\Stab\rho H$ for every half-space $H=\{x:\ip wx\ge b\}$ with $\nrm w=1$
satisfies $\gamma_d(A\setminus\{x:\abs{b(\ip ux-b)}\le L\})\le\varepsilon p$ for some unit vector
$u$. The results are formalised in Lean~4.
\end{abstract}

\keywords{Gaussian noise stability, Gaussian partitions, standard simplex conjecture, negative
correlation, Borell's inequality, transport inequalities, formal verification}

\section{Introduction}\label{sec:intro}

\subsection{Noise stability of partitions}\label{sec:intro-context}

Let $\gamma_d$ be the standard Gaussian measure on $\R^d$, let $\rho\in(-1,1)$, and let $X,Y$ be
jointly Gaussian standard vectors in $\R^d$ with $\E[XY^{\mathsf T}]=\rho I_d$. The noise stability of
a measurable set $A\subseteq\R^d$ is $\Stab\rho A=\Prob(X\in A,\,Y\in A)$, and the noise stability of
a partition $(A_i)_{i<k}$ of $\R^d$ is $\sum_i\Stab\rho{A_i}$, the probability that $X$ and $Y$ lie in
the same cell (\cref{def:ou} and \cref{lem:ou-semigroup}(E)(iv)). Borell's inequality concerns two
sets of given Gaussian measures: for $0<\rho<1$ the probability $\Prob(X\in A_1,\,Y\in A_2)$ is
largest, and for $-1<\rho<0$ smallest, when $A_1$ and $A_2$ are parallel half-spaces of the
prescribed measures \cite[Theorem~1.1, p.~3]{MosselNeeman2015}, the empty set and the whole space
being the half-spaces of measure $0$ and $1$. The form used here is \cref{thm:borell-neg}(A): $\HS\rho{\gamma(A)}\le\Stab\rho A$ for
$\rho\in(-1,0]$, where $\HS\rho{\Phibar(b)}$ is the noise stability of a half-space of measure
$\Phibar(b)$ (\cref{prop:halfspace-value}(A)).

For $k\ge3$ cells, Isaksson and Mossel \cite[Definition~1.3 and Conjecture~1.4, p.~2]{IsakssonMossel2012}
formulate the Standard Simplex Conjecture. A standard simplex partition of $\R^n$ into $q$ cells, for
$n+1\ge q$, is given by unit vectors $a_1,\dots,a_q$ with $a_i\cdot a_j=-1/(q-1)$ for $i\ne j$, the
$i$-th cell containing the points at which $x\cdot a_i$ is strictly largest. For fixed
$\rho\in[-1,1]$ and $3\le q\le n+1$, the conjecture states that (i) if $\rho\ge0$, every partition of
$\R^n$ into $q$ sets of Gaussian measure $1/q$ each has noise stability at most that of a standard
simplex partition, and (ii) if $\rho<0$, every partition of $\R^n$ into $q$ sets, with no condition
on their measures, has noise stability at least that of a standard simplex partition. Isaksson and
Mossel \cite[Theorem~1.13, p.~7]{IsakssonMossel2012} show that Conjecture~1.4 of their paper,
together with the Unique Games Conjecture, determines the optimal approximation ratio of
MAX-$q$-CUT; the infimum in that ratio is attained for $-1/(q-1)\le\rho\le0$
\cite[Lemma~A.4 and the proof of Theorem~A.5, p.~29]{IsakssonMossel2012}. These correlations tend
to $0$ as $q\to\infty$.

This paper concerns part (ii) at a fixed correlation $\rho\in(-1,0)$ as the number $k$ of cells tends
to infinity, in every dimension. The benchmark is the constant $\ck k$ of
\cref{def:simplex-constant}, the first-order value of the simplex cells (\cref{prop:simplex-value}).
Borell's inequality applied to each cell (\cref{thm:borell-neg}(A)), together with the convexity of the
noise stability of half-spaces as a function of their measure (\cref{thm:borell-neg}(B)(i)), gives
the lower bound $k\,\HS\rho{1/k}$ for every partition into $k$ measurable sets
(\cref{prop:halfspace-value}(D)(i)), and this bound is asymptotic to
$\Gamma(1+1/(1+\rho))^{-2}\ck k$ (\cref{cor:borell-loss}(A)(ii)). The main result of this paper is the
lower bound $(1-\varepsilon)\ck k$ for every partition of $\R^d$ into $k\ge k_0(\rho,\varepsilon)$
measurable sets, in every dimension (\cref{thm:simplex}). Its proof rests on a structure theorem for
single sets (\cref{thm:band}): a set of small measure $p=\Phibar(b)$ whose noise stability is at most
a constant multiple of that of a half-space of the same measure lies, up to a fraction $\varepsilon$
of its measure, in a normal band $\Band ubL$, which for $b>0$ lies in the slab
$b-L/b\le\ip ux\le b+L/b$ (\cref{thm:sqrt-lower}(C)(i)), with $L$ independent of $d$ and $p$.

\subsection{Main results}\label{sec:intro-results}

The objects of the statements are defined in \cref{sec:defs}: $\Phibar(z)=\gamma_1((z,\infty))$ is the
standard normal tail, $\hs wb=\{x:b\le\ip wx\}$, partitions, normal bands $\Band ubL$, regular
simplices and their cells $\Cell vi$ are those of \cref{def:partition}, and $\ck k=\ck k(\rho)$ is the
constant of \cref{def:simplex-constant},
\[
\ck k(\rho)=\Gamma\Bigl(\frac1{1+\rho}\Bigr)^2\,k^{-(1-\rho)/(1+\rho)}\,
(4\pi\log k)^{-\rho/(1+\rho)}\,\frac1{\sqrt{1-\rho^2}}.
\]

\begin{theorem}\label{thm:band}
Let $\rho\in\R$ with $-1<\rho<0$, let $C\in\R$, and let $\varepsilon\in\R$ with $\varepsilon>0$. There
are $L,p_0\in\R$ with $p_0>0$ such that for every $d\in\N$, every measurable $A\subseteq\R^d$ and every
$b\in\R$, writing $p=\gamma_d(A)$: if $0<p$, $p\le p_0$, $\Phibar(b)=p$ and
$\Stab\rho A\le C\,\Stab\rho{\hs wb}$ for every $w\in\R^d$ with $\nrm w=1$, then there is $u\in\R^d$
with $\nrm u=1$ and
\[
\gamma_d\bigl(A\setminus\Band ubL\bigr)\le\varepsilon p .
\]
\end{theorem}

The constants $L$ and $p_0$ are chosen after $\rho$, $C$ and $\varepsilon$ and before $d$, $A$ and $b$;
the proof in \cref{sec:band-proof} gives $L$ explicitly. The conclusion is concentration of $A$ in the
band $\Band ubL$.

\begin{theorem}\label{thm:simplex}
Let $\rho\in\R$ with $-1<\rho<0$ and let $\varepsilon\in\R$ with $\varepsilon>0$. There is $k_0\in\N$
such that for all $k,d\in\N$ with $k_0\le k$:
\begin{enumerate}[label=(\alph*)]
\item every partition $(A_i)_{i<k}$ of $\R^d$ satisfies
\[
(1-\varepsilon)\,\ck k(\rho)\le\sum_i\Stab\rho{A_i};
\]
\item if $k\le d+1$, there is a regular simplex $(v_i)_{i<k}$ in $\R^d$, and every regular simplex
$v=(v_i)_{i<k}$ in $\R^d$ satisfies
\[
\Bigl\lvert\sum_i\Stab\rho{\Cell vi}-\ck k(\rho)\Bigr\rvert\le\varepsilon\,\ck k(\rho).
\]
\end{enumerate}
\end{theorem}

Part (a) holds for all measurable partitions, with no condition on the measures of the cells, and in
every dimension; the number $k_0$ is chosen after $\rho$ and $\varepsilon$, so it may depend on
$\rho$. Part (b) is the case $-1<\rho<0$ of
\cref{prop:simplex-value}, which holds for every $\rho\in(-1,1)$.

Both theorems have degenerate ranges. Let $\rho\in(-1,0)$. For $C<1$, $d\ge1$, a measurable
$A\subseteq\R^d$ and $b\ge1$ with $\Phibar(b)=\gamma_d(A)$, the hypothesis of \cref{thm:band} that
$\Stab\rho A\le C\,\Stab\rho{\hs wb}$ for every $w\in\R^d$ with $\nrm w=1$ fails, since
$C\,\Stab\rho{\hs wb}<\Stab\rho{\hs wb}=\HS\rho{\Phibar(b)}\le\Stab\rho A$ for every such $w$
(\cref{prop:halfspace-value}(A) and (C)(i), \cref{thm:borell-neg}(A)). For $\varepsilon\ge1$ and $d\ge1$,
every $A\subseteq\R^d$ and all $b,L\in\R$, every $u\in\R^d$ with $\nrm u=1$ satisfies
$\gamma_d(A\setminus\Band ubL)\le\varepsilon\,\gamma_d(A)$, and such vectors $u$ exist, so the conclusion of
\cref{thm:band} holds. For $\varepsilon\ge1$ and $k\ge2$, $(1-\varepsilon)\ck k(\rho)\le0$ and every partition
$(A_i)_{i<k}$ of $\R^d$ satisfies $(1-\varepsilon)\ck k(\rho)\le\sum_i\Stab\rho{A_i}$, which is
\cref{thm:simplex}(a).

\begin{proposition}\label{prop:simplex-partition}
Let $d,k\in\N$ with $0<k$ and let $v=(v_i)_{i<k}$ be a family of vectors of $\R^d$. Then
$(\Cell vi)_{i<k}$ is a partition of $\R^d$.
\end{proposition}

\begin{corollary}\label{cor:partition-ratio}
Let $\rho\in\R$ with $-1<\rho<0$ and let $\varepsilon\in\R$ with $0<\varepsilon<1$. There is
$k_0\in\N$ such that for all $k,d\in\N$ with $k_0\le k$ and $k\le d+1$:
\begin{enumerate}[label=(\roman*)]
\item the infimum of the set of numbers $\sum_i\Stab\rho{A_i}$, $(A_i)_{i<k}$ a partition of $\R^d$,
lies in $\bigl[(1-\varepsilon)\ck k(\rho),(1+\varepsilon)\ck k(\rho)\bigr]$;
\item every regular simplex $v=(v_i)_{i<k}$ in $\R^d$ and every partition $(A_i)_{i<k}$ of $\R^d$
satisfy
\[
\sum_i\Stab\rho{\Cell vi}\le\frac{1+\varepsilon}{1-\varepsilon}\sum_i\Stab\rho{A_i}.
\]
\end{enumerate}
\end{corollary}

The cells $\Cell vi$ are measurable (\cref{lem:simplex-law}(A)(iii)); a point $x$ lies in the cell of
the least index $i$ at which $\ip{v_i}x$ is largest and in no other cell: not in $\Cell vj$ for $j<i$,
since $\ip{v_j}x<\ip{v_i}x$, and not in $\Cell vj$ for $j>i$, since that cell requires
$\ip{v_i}x<\ip{v_j}x$; this gives \cref{prop:simplex-partition}. For $k\ge1$
and a regular simplex $v$ we call $(\Cell vi)_{i<k}$ a standard simplex partition; regular simplices
with $k$ vectors exist in $\R^d$ whenever $2\le k\le d+1$ (\cref{lem:simplex-law}(A)(ii)).
\Cref{cor:partition-ratio} follows from \cref{thm:simplex} with $k_0\ge1$: by part (b) and
\cref{prop:simplex-partition} the set of (i) contains the total noise stability of a standard simplex
partition, which is at most $(1+\varepsilon)\ck k$, and by part (a) it is bounded below by
$(1-\varepsilon)\ck k$, which gives (i) and, after division by $1-\varepsilon$, (ii).

\subsection{Half-spaces and the bound from Borell's inequality}\label{sec:intro-halfspaces}

The noise stability of a half-space depends only on its measure, through the following function.

\begin{definition}\label{def:hs}
For $a,q\in\R$ let $z=\Phiinv(q)$ and
\[
\HS aq=\begin{cases}
0, & q\le0,\\
1, & q\ge1,\\
\displaystyle\Phi(z)^2+\int_0^a\frac{e^{-z^2/(1+r)}}{2\pi\sqrt{1-r^2}}\,\dd r, & 0<q<1.
\end{cases}
\]
\end{definition}

The next statement collects the value of half-spaces, \cref{thm:band} with a hypothesis on one
half-space only, the order of magnitude of the noise stability of small sets, and the lower bound
that Borell's inequality gives for partitions. In it $\lambda=\rho/(1+\rho)$.

\begin{proposition}\label{prop:halfspace-value}
\begin{enumerate}[label=(\Alph*)]
\item Let $n\in\N$, let $u\in\R^n$ with $\nrm u=1$, let $b\in\R$, and let $\rho\in\R$ with
$-1<\rho<1$. Then
\[
\Stab\rho{\hs ub}=\HS\rho{\Phibar(b)}=\Phibar(b)^2+\int_0^\rho\frac{e^{-b^2/(1+a)}}{2\pi\sqrt{1-a^2}}\,\dd a .
\]
\item Let $\rho\in\R$ with $-1<\rho<0$, let $C\in\R$, and let $\varepsilon\in\R$ with $\varepsilon>0$.
\begin{enumerate}[label=(\roman*)]
\item There are $L,p_0\in\R$ with $p_0>0$ such that for every $d\in\N$, every measurable
$A\subseteq\R^d$ and every $b\in\R$, writing $p=\gamma_d(A)$: if $0<p$, $p\le p_0$, $\Phibar(b)=p$ and
$\Stab\rho A\le C\,\HS\rho p$, then there is $u\in\R^d$ with $\nrm u=1$ and
$\gamma_d(A\setminus\Band ubL)\le\varepsilon p$.
\item There are $L,p_0\in\R$ with $p_0>0$ such that for every $d\in\N$, every measurable
$A\subseteq\R^d$, every $b\in\R$ and every $w\in\R^d$ with $\nrm w=1$, writing $p=\gamma_d(A)$: if
$0<p$, $p\le p_0$, $\Phibar(b)=p$ and $\Stab\rho A\le C\,\Stab\rho{\hs wb}$, then there is $u\in\R^d$
with $\nrm u=1$ and $\gamma_d(A\setminus\Band ubL)\le\varepsilon p$.
\end{enumerate}
\item Let $\rho\in\R$ with $-1<\rho<0$. There is $c\in\R$ with $c>0$ such that:
\begin{enumerate}[label=(\roman*)]
\item for every $n\in\N$, every $u\in\R^n$ with $\nrm u=1$ and every $b\in\R$ with $b\ge1$,
\[
c\,\Phibar(b)^2e^{\lambda b^2}\le\Stab\rho{\hs ub}\le2\,\Phibar(b)^2e^{\lambda b^2};
\]
\item for every $n\in\N$, every measurable $A\subseteq\R^n$ and every $b\in\R$ with
$\gamma_n(A)=\Phibar(b)$ and $b\ge1$, $c\,\Phibar(b)^2e^{\lambda b^2}\le\Stab\rho A$.
\end{enumerate}
\item
\begin{enumerate}[label=(\roman*)]
\item Let $\rho\in\R$ with $-1<\rho\le0$, let $d,k\in\N$ with $0<k$, and let $(A_i)_{i<k}$ be a
partition of $\R^d$. Then $k\,\HS\rho{1/k}\le\sum_i\Stab\rho{A_i}$.
\item Let $\rho\in\R$ with $-1<\rho<0$. There are $c'\in\R$ with $c'>0$ and $k_0\in\N$ such that for
all $k,d\in\N$ with $k_0\le k$ and every partition $(A_i)_{i<k}$ of $\R^d$,
$c'\,\ck k(\rho)\le\sum_i\Stab\rho{A_i}$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
(A) By \cref{prop:plackett}(C), $\Stab\rho{\hs ub}=\HS\rho{\gamma(\hs ub)}$, and
$\gamma(\hs ub)=1-\Phi(b)=\Phibar(b)$ by \cref{prop:plackett}(D) and \cref{def:gaussian}; this is the
first equality. By \cref{prop:plackett}(C) again, $\Stab\rho{\hs ub}=\Pup(\rho,b,b)$, and by
\cref{prop:plackett}(A)(iv), $\Pup(\rho,b,b)=(1-\Phi(b))^2+\int_0^\rho\pdf a(b,b)\,\dd a$, where
$\pdf a(b,b)=e^{-b^2/(1+a)}/(2\pi\sqrt{1-a^2})$ for every $a$ between $0$ and $\rho$
(\cref{prop:plackett}(A)(i)). This is the second equality.

(B) For (i), take $L$ and $p_0$ from \cref{thm:band} for $\rho$, $C$ and $\varepsilon$; by (A) and
$\Phibar(b)=p$, $\Stab\rho{\hs wb}=\HS\rho p$ for every unit vector $w$, so the hypothesis of
\cref{thm:band} holds. For (ii), take $L$ and $p_0$ from (i); by (A), $\Stab\rho{\hs wb}=\HS\rho p$,
so the hypothesis of (i) holds.

(C) Let $c$ be the constant of \cref{cor:borell-loss}(B)(ii). In (i) the lower bound follows from it
and (A), and the upper bound is \cref{cor:borell-loss}(B)(i). In (ii),
$\HS\rho{\Phibar(b)}=\HS\rho{\gamma_n(A)}\le\Stab\rho A$ by \cref{thm:borell-neg}(A).

(D) For (i), $\sum_i\gamma_d(A_i)=1$ since the $A_i$ are measurable, pairwise disjoint and cover
$\R^d$. The function $\HS\rho\cdot$ is convex on $[0,1]$ (\cref{thm:borell-neg}(B)(i)), so Jensen's
inequality with the weights $1/k$ and \cref{thm:borell-neg}(A) give
\[
k\,\HS\rho{1/k}=k\,\HS\rho{\textstyle\frac1k\sum_i\gamma_d(A_i)}\le\sum_i\HS\rho{\gamma_d(A_i)}
\le\sum_i\Stab\rho{A_i}.
\]
Part (ii) follows from (i) and \cref{cor:borell-loss}(A)(ii): for all large $k$ the quotient there
exceeds $1/2$ and $\ck k(\rho)>0$, so $c'=\Gamma(1+1/(1+\rho))^{-2}/2$ is admissible.
\end{proof}

The proof of part (D)(ii) does not use \cref{thm:band}. The next statement gives the asymptotics of
the bound of part (D)(i) and the order of the noise stability of high half-spaces. In it
$\lambda=\rho/(1+\rho)$ and $\sigma=\sqrt{1-\rho^2}$.

\begin{corollary}\label{cor:borell-loss}
\begin{enumerate}[label=(\Alph*)]
\item Let $\rho\in\R$ with $-1<\rho<1$.
\begin{enumerate}[label=(\roman*)]
\item As $b\to\infty$,
\[
\frac{\HS\rho{\Phibar(b)}}{\Phibar(b)^2e^{\lambda b^2}}\to\frac{(1+\rho)^2}\sigma .
\]
\item As $k\to\infty$ in $\N$,
\[
\frac{k\,\HS\rho{1/k}\,\Gamma\bigl(1+\frac1{1+\rho}\bigr)^2}{\ck k(\rho)}\to1 .
\]
\item For every $\varepsilon\in\R$ with $\varepsilon>0$ there is $k_0\in\N$ such that for all
$k,d\in\N$ with $k_0\le k$, every $u\in\R^d$ with $\nrm u=1$ and every $b\in\R$ with
$\gamma_d(\hs ub)=1/k$,
\[
\Bigl\lvert\frac{k\,\Stab\rho{\hs ub}\,\Gamma\bigl(1+\frac1{1+\rho}\bigr)^2}{\ck k(\rho)}-1\Bigr\rvert
\le\varepsilon .
\]
\end{enumerate}
\item Let $\rho\in\R$ with $-1<\rho<0$ and let $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For $u\in\R^n$ with $\nrm u=1$ and $b\ge1$,
$\Stab\rho{\hs ub}\le2\,\Phibar(b)^2e^{\lambda b^2}$.
\item There is $c>0$ such that for all $t\ge1$, $c\,\Phibar(t)^2e^{\lambda t^2}\le\HS\rho{\Phibar(t)}$.
\end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}
Put $\beta=(1-\rho)/\sigma>0$. Since $\beta^2=(1-\rho)/(1+\rho)$ and
$\frac12-\lambda=\frac{1-\rho}{2(1+\rho)}$, \cref{lem:phi}(A)(a) gives
\begin{equation}\label{eq:intro-beta}
\varphi(\beta x)=\varphi(x)\,e^{\lambda x^2}\qquad(x\in\R).
\end{equation}

(A)(i) Put $N(t)=\HS\rho{\Phibar(t)}$ and $G(t)=\Phibar(t)^2e^{\lambda t^2}$. By
\cref{prop:plackett}(A)(v), $N(t)=\Pup(\rho,t,t)$, and the chain rule \cref{prop:plackett}(A)(viii)
with $\alpha$ constant equal to $\rho$ and $\kappa(s)=\mu(s)=s$ gives
$N'(x)=-2\psi_{\rho,x}(x)=-2\varphi(x)\Phibar(\beta x)$, where
$\psi_{\rho,y}(s)=\varphi(s)\Phibar((y-\rho s)/\sigma)$ and $(x-\rho x)/\sigma=\beta x$. By \cref{lem:phi}(A)(d),
$G'(x)=-2\Phibar(x)e^{\lambda x^2}D(x)$ with $D(x)=\varphi(x)-\lambda x\Phibar(x)$, and $D(x)>0$ for
$x>0$: if $\lambda\le0$ since $\varphi(x)>0$ and $x\Phibar(x)>0$, and if $\lambda>0$ since $x\Phibar(x)\le\varphi(x)$
(\cref{lem:phi}(B)(a)) and $\lambda<1$. Both functions tend to $0$ at $+\infty$: $N$ since
$\Phibar(t)\to0$ (\cref{lem:phi}(A)(d)), $\HS\rho\cdot$ is continuous and $\HS\rho0=0$
(\cref{prop:plackett}(E)(d), (a)); $G$ since $0\le G(t)\le\varphi(t)^2e^{\lambda t^2}=\varphi(t)\varphi(\beta t)$
for $t\ge1$, by \cref{lem:phi}(B)(a) and \eqref{eq:intro-beta}. For $x>0$, by \eqref{eq:intro-beta},
\[
\frac{N'(x)}{G'(x)}
=\frac{\beta x\,\Phibar(\beta x)}{\varphi(\beta x)}\cdot\frac{\varphi(x)}{x\Phibar(x)}\cdot
\frac{\varphi(x)}{D(x)}\cdot\frac1\beta .
\]
As $x\to\infty$ the first two factors tend to $1$ by \cref{lem:phi}(B)(d), since $\beta x\to\infty$, and
$D(x)/\varphi(x)=1-\lambda\,x\Phibar(x)/\varphi(x)\to1-\lambda=1/(1+\rho)$, so the quotient tends to
$(1+\rho)/\beta=(1+\rho)^2/\sigma$. L'H\^opital's rule at $+\infty$ gives (i).

(A)(ii) For $k\ge2$ choose $b_k$ with $\Phibar(b_k)=1/k$ (\cref{lem:thresholds}(b)), and put $b_k=0$
for $k<2$; then $(b_k)$ is a threshold sequence and $b_k\to\infty$ (\cref{lem:thresholds}(e)). Put $\Gamma_a=\Gamma(1/(1+\rho))$. By (i),
$k^2\HS\rho{1/k}e^{-\lambda b_k^2}\to(1+\rho)^2/\sigma$, and
$\Gamma_a^2e^{\lambda b_k^2}/(\sigma k\,\ck k)\to1$ (\cref{lem:normalisation}(iii)). Since $\ck k>0$
for $k\ge2$ and $\Gamma(1+a)=a\Gamma(a)$ for $a=1/(1+\rho)$, the product of the two quotients and
$\sigma/(1+\rho)^2$ is the quotient of (ii) for $k\ge2$, and it tends to $1$.

(A)(iii) If $\nrm u=1$ and $\gamma_d(\hs ub)=1/k$, then $\Stab\rho{\hs ub}=\HS\rho{1/k}$ by
\cref{prop:plackett}(C), and (iii) follows from (ii).

(B)(i) Put $H=\hs ub$ and $x_0=\beta b$; then $b\le x_0$ since $\sigma\le1-\rho$, and
$(b^2-x_0^2)/2=\lambda b^2$. For $x\in H$, $\rho\ip ux\le\rho b$, so by \cref{prop:plackett}(D),
$\T\rho\ind H(x)=\Phi((\rho\ip ux-b)/\sigma)\le\Phi(-x_0)=\Phibar(x_0)$. Integrating
$\ind H\T\rho\ind H\le\Phibar(x_0)\ind H$ gives $\Stab\rho H\le\Phibar(x_0)\Phibar(b)$. By
\cref{lem:phi}(B)(a), (A)(a) and (B)(b),
$\Phibar(x_0)\le\varphi(x_0)/x_0=\varphi(b)e^{\lambda b^2}/x_0\le(1+b)\Phibar(b)e^{\lambda b^2}/x_0
\le2\Phibar(b)e^{\lambda b^2}$, as $1+b\le2b\le2x_0$.

(B)(ii) Put $l=\beta$, $c'=-\rho/\sigma>0$, $\kappa=lc'+c'^2/2$ and $c=e^{-\kappa}/(4(l+c'))>0$. Let
$t\ge1$ and $X=lt+c'/t=(t-\rho(t+1/t))/\sigma$. Then $1\le X\le(l+c')t$ and, as $l^2=1-2\lambda$,
$\lambda t^2-\kappa\le(t^2-X^2)/2$. By \cref{lem:phi}(B)(a), (A)(a) and (B)(b),
\[
\frac{\Phibar(t)e^{\lambda t^2-\kappa}}{2(l+c')}\le\frac{\varphi(t)e^{(t^2-X^2)/2}}{2(l+c')t}
=\frac{\varphi(X)}{2(l+c')t}\le\frac{\varphi(X)}{2X}\le\Phibar(X).
\]
By \cref{prop:plackett}(A)(v), $\HS\rho{\Phibar(t)}=\Pup(\rho,t,t)=\int_{(t,\infty)}\psi_{\rho,t}$. For
$s\in(t,t+1/t]$, $(t-\rho s)/\sigma\le X$ as $\rho<0$, so $\psi_{\rho,t}(s)\ge\varphi(s)\Phibar(X)$;
and $\int_{(t,t+1/t]}\varphi=\Phibar(t)-\Phibar(t+1/t)\ge\Phibar(t)/2$ by \cref{lem:phi}(A)(c) and
$\Phibar(t+1/t)\le e^{-1}\Phibar(t)$ (\cref{lem:phi}(C)(a)). As $\psi_{\rho,t}\ge0$ is integrable,
\[
c\,\Phibar(t)^2e^{\lambda t^2}=\frac{\Phibar(t)}2\cdot\frac{\Phibar(t)e^{\lambda t^2-\kappa}}{2(l+c')}
\le\int_{(t,t+1/t]}\psi_{\rho,t}\le\HS\rho{\Phibar(t)} .\qedhere
\]
\end{proof}

\subsection{Earlier work}\label{sec:intro-earlier}

\paragraph{The simplex partition.} de Klerk, Pasechnik and Warners
\cite[Theorem~9.1, eq.~(35), p.~284]{deKlerkPasechnikWarners2004} give, for $-1<\rho<0$ and
$k\to\infty$,
\[
I(\rho)\sim\Gamma\Bigl(\frac1{1+\rho}\Bigr)^2\,(4\pi\ln(k-1))^{-\rho/(1+\rho)}\,
\frac1{\sqrt{1-\rho^2}}\,(k-1)^{-2/(1+\rho)},
\]
where $I(\rho)$ is the integral of \cite[eq.~(28), p.~280]{deKlerkPasechnikWarners2004}. Khot, Kindler,
Mossel and O'Donnell \cite[Theorem~8, p.~13]{KKMO2007} identify, for fixed $q$ and
$-1/(q-1)\le\rho\le1$, the limit of the noise stability of plurality on $n$ variables as $n\to\infty$
with $q\,I(q,\rho)$, and give \cite[Corollary~9, p.~13]{KKMO2007} its equivalent
$(q-1)^{-(1-\rho)/(1+\rho)}(4\pi\ln(q-1))^{-\rho/(1+\rho)}\Gamma(1/(1+\rho))^2(1-\rho^2)^{-1/2}$ as
$q\to\infty$ for fixed $0\le\rho<1$. \Cref{prop:simplex-value} gives the value of the standard simplex
partitions in the form $(1+o(1))\ck k$ for every $\rho\in(-1,1)$; like the results above, it concerns
the simplex partition alone.

\paragraph{Exact results at vanishing correlation.} Heilman \cite[Theorem~3, p.~4]{Heilman2026MaxkCut},
in the file stamped version~3 and dated 22~December 2026, states that the Standard Simplex Conjecture holds for
fuzzy partitions of $\R^d$, $d\ge k-1$, for $k\ge3$ and $-1/(k-1)\le\rho\le0$, with equality for
$\rho\ne0$ only for standard simplex partitions, and for balanced partitions and $0\le\rho\le r_k$,
for a number $r_k>0$ given there.
He states \cite[Theorem~6, p.~9]{Heilman2026MaxkCut}, for $k\ge3$ and $d\ge k-1$, the quantitative form
$S_{-s}(f)-S_{-s}(C)\ge(cs/k^2)\,d(f,C)^2$ for fuzzy partitions $f$ and
$0<s\le\max\{(1+\eta)/(k-1),(\log k)^{-B}\}$, where $C$ is a standard simplex partition,
$d(f,C)$ is the distance of $f$ from the standard simplex partitions defined there, and $c,\eta,B>0$ are
absolute constants. The negative-correlation ranges of these two theorems tend to $0$ as $k\to\infty$,
whereas \cref{thm:simplex} concerns a fixed $\rho\in(-1,0)$.

\paragraph{Borell's inequality and its stability.} For $0<\rho<1$, Mossel and Neeman
\cite[Theorem~1.4, pp.~4--5]{MosselNeeman2015} bound the $L^1$ distances of functions
$f,g\colon\R^n\to[0,1]$ to $\Phi(\ip a{x-b})$ and $\Phi(\ip a{x-d})$, for some $a,b,d\in\R^n$, by
$C(\rho)\,m^{c(\rho)}\delta^{(1-\rho)(1-\rho^2)/(4(1+3\rho))}$, where
$\delta=J(\E f,\E g)-\E J(f(X),g(Y))$, $J(x,y)=\Prob(X_1\le\Phiinv(x),\,Y_1\le\Phiinv(y))$ for the
jointly Gaussian pair $X,Y$, and $m=\E f(1-\E f)\,\E g(1-\E g)$; the range
$-1<\rho<0$ follows by symmetry \cite[p.~5]{MosselNeeman2015}. For sets, Eldan
\cite[Corollary~4, p.~5]{Eldan2013} bounds the symmetric difference from the half-space in the
direction of the Gaussian centroid by the deficit, for $0<\rho<1$, with a constant depending on the
mass and a logarithmic loss, and Heilman \cite[Theorem~1.6, p.~5]{Heilman2021Robust} compares the
deficit with a weighted symmetric difference along the barycentre, assuming a lower bound $z_0>0$ on
the norm of the barycentre. For fixed $0<r<1$, Lu \cite[Theorem~15.1, p.~39]{Lu2026} shows
$c_rD(f)^2\le1-\E[f\T rf]/\HS ra\le C_rD(f)^{1/(1+r)}$ for $0\le f\le1$ of mean $0<a\le1/2$, where
$\HS ra$ is the noise stability of a half-space of measure $a$ and $D(f)$ is the least $L^1$ distance
of $f$ to a half-space of measure $a$, divided by $a$.

\paragraph{What this paper adds.} The paper proves the lower bound of \cref{thm:simplex}(a) over all
measurable partitions at fixed negative correlation, with no condition on the measures of the cells
and in every dimension, and the small-set band theorem \cref{thm:band}. Together with part (b),
\cref{thm:simplex} answers Conjecture~1.4(ii) of Isaksson and Mossel in its asymptotic form at fixed
correlation $\rho\in(-1,0)$ and for many cells, in the sense of \cref{cor:partition-ratio}. The exact
inequality of Conjecture~1.4(ii) at a fixed $\rho\in(-1,0)$ and for all large $k$ is question~(1) of
\cref{sec:open}.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:defs} fixes the definitions and collects the standard facts that the proofs use: the
preliminary lemma on the semigroup (\cref{lem:ou-semigroup}), the list of tail estimates
(\cref{lem:phi}), the orthogonal decomposition (\cref{lem:marginals}), the bivariate formulas
(\cref{prop:plackett}), the spectral gap (\cref{thm:spectral-gap}) and Borell's inequality at
nonpositive correlation with the convexity of $\HS\rho\cdot$ (\cref{thm:borell-neg}).

\paragraph{\Cref{thm:band}.} \Cref{sec:band} proves it in two steps. First, the barycentric bound
(\cref{thm:crude-transport}) compared with the upper bound \cref{cor:borell-loss}(B)(i) for
half-spaces shows that almost all of $A$ lies above $\theta b$ in the direction $u$ of the barycentre
of $A$ (\cref{prop:step-one}). Second, a triangular transport map
(\cref{prop:fibre-transport}) is applied to this part of $A$: orthogonally to $u$ it is the map of
\cref{thm:talagrand} for the density $x$ of the fibre masses, and along each fibre a one-dimensional
quantile transport. Let $D=\int x\log x$ be the entropy of the fibre masses. In the quadratic quantity whose exponential
bounds $\Stab\rho A$ from below, the change of measure with the quadratic loss
(\cref{prop:quadratic-loss}) loses at most $8\rho^2D$, and the fibre estimates
(\cref{lem:fibre-ingredients}) give a gain $2(\rho^2-\rho)\alpha D$ from the second moment of
$\ip u\cdot$ on $A$, up to bounded terms. The parameter $\alpha$ is fixed by $\alpha(1-\rho)=-4\rho$,
so that
\[
2(\rho^2-\rho)\,\alpha=8\rho^2 ,
\]
and the entropy disappears from the bound of \cref{thm:fibre-estimate}. What remains is a gain
proportional to $L$ times the relative mass of $A$ lying more than $L/b$ below $b$; with the
hypothesis on $\Stab\rho A$ it puts all but a fraction $\varepsilon$ of $A$ into $\Band ubL$
(\cref{sec:band-proof}). Every constant of the proof depends only on $\rho$, $C$ and $\varepsilon$.

\paragraph{\Cref{thm:simplex}.} Part (b) is \cref{prop:simplex-value}, proved in \cref{sec:simplex} by
reducing the sum over the cells to an integral of a power of the lower orthant probability and
computing its limit at the threshold $\Phibar(b)=1/k$. For part (a), \cref{sec:revhc} bounds the
square root of the noise stability of a set in one normal band from below by a linear functional of
the set. The smooth-duality lemma (\cref{thm:dual-bound}) gives, for $h$ with values in $[0,H]$,
\[
\int h\,\bigl(\Wd{1+\rho}s\delta h\bigr)^{\lambda}\dd\gamma_n
\le\Bigl(\int h\,\T\rho h\,\dd\gamma_n\Bigr)^{1/2}+\varepsilon ,
\]
where $\Wd{1+\rho}s\delta h$ is a smoothed H\"older-dual density of $h$ for the reverse
hypercontractive inequality at the exponent $1+\rho$, with $s$ and $\delta$ depending only on $\rho$,
$H$ and $\varepsilon$. Applied to the tilted fibre average $\htil{\rho,b,u,A}$ of a set $A$ in $\Band ubL$, it gives the
one-band estimate (\cref{thm:sqrt-lower}), whose functional has the integrand
$\ind A(x)e^{\lambda b(\ip ux-b)}W(x)^\lambda$. Since $W>0$, $b>0$ and $\lambda<0$, for $c>0$ the set
where $e^{\lambda b(\ip ux-b)}W(x)^\lambda\ge c^{-\lambda}$ is the curved half-space
$\{x:\ip ux\le b-\log(cW(x))/b\}$: the smooth density $W$ acts as a smooth random threshold.
\Cref{sec:thresholds} bounds from below the Gaussian measure of an intersection of many half-spaces
with high thresholds, uniformly in the dimension, the number of half-spaces and their angles, by
$\exp(-\sum_i\Phibar(z_i))$ up to an arbitrarily small error (\cref{thm:poisson}); this unweighted
comparison is also stated by Lu \cite[Lemma~10.1, p.~27]{Lu2026}. \Cref{thm:weighted-thresholds} extends it
to the curved thresholds $b-\ell_i(x)/b$ at $\Phibar(b)=1/k$, with
$k^{-1}\sum_i\int e^{\ell_i}\,\dd\gamma$ in place of $\sum_i\Phibar(z_i)$.

The proof of \cref{thm:banded-partitions} combines the two for a partition whose cells lie mostly in
normal bands at the common threshold. A layer-cake decomposition writes the sum over the cells of
the functionals of \cref{thm:sqrt-lower} as a sum over heights $y$ of the measures of the superlevel sets.
The sum over the cells of the measures of the parts of the cells in their
bands where the integrand is at least $y$ is at least the measure of the intersection of their curved
half-spaces, less the measure of the points that lie in no cell within its band; through this
intersection the cells compete, and by \cref{thm:weighted-thresholds} its measure is at least
$e^{-t}-\varepsilon$ with $t=y^{-1/\lambda}$. The resulting sums are Riemann--Stieltjes sums of
\[
\int_0^\infty e^{-t}\,\dd\bigl(t^{-\lambda}\bigr)=\Gamma(1-\lambda)=\Gamma\Bigl(\frac1{1+\rho}\Bigr),
\]
and the Cauchy--Schwarz inequality turns the resulting bound on the sum of the square roots into the
bound $(1-\eta)\ck k$ on $\sum_i\Stab\rho{A_i}$. Finally (\cref{thm:a-implies-lower}), at the
threshold $\Phibar(b)=1/k$ one may assume that the total noise stability is below a fixed multiple of
$\ck k$. Cells of measure below $1/(Rk)$ then have total measure at most $1/R$. For cells of measure
above $R/k$, and for cells whose noise stability exceeds a fixed multiple of that of a half-space of
the same measure, the convexity of $\HS\rho\cdot$, Borell's inequality and
\cref{cor:borell-loss}(B)(ii) bound the measure of the cell by a multiple of its noise stability, and
the assumed bound on the total noise stability makes their total measure small. Every other cell lies
mostly in a normal band by \cref{thm:band}, applied at the threshold of the cell, and
\cref{thm:banded-partitions} gives the bound; the proof of \cref{thm:simplex} is completed in
\cref{sec:partitions-proof}.

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0124}{\texttt{B0124}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where \cref{thm:band,thm:simplex} are the results
\texttt{R0298} and \texttt{R0299}, and in the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0042/lean}{\texttt{papers/P0042/lean}} of
\cite{li2026math}. \Cref{app:lean} lists the declarations of every numbered statement.

\section{Gaussian preliminaries and the benchmark}\label{sec:defs}

The first part of this section fixes the conventions of the paper and defines the Gaussian model of
the main theorems: the normal distribution, the standard Gaussian measure, the Ornstein--Uhlenbeck
operator, noise stability and half-spaces, partitions, normal bands, regular simplices and their cells,
and the constant $\ck k$; the remaining definitions are given where they are first used.

\subsection{Conventions}\label{sec:conventions}

The natural numbers $\N$ contain $0$. For $d\in\N$, $\R^d$ is the space of functions
$\{0,\dots,d-1\}\to\R$ with the inner product $\ip xy=\sum_{i<d}x_iy_i$ and the norm
$\nrm x=\ip xx^{1/2}$; for $d=0$ it consists of a single point. A unit vector is a vector $u$ with
$\nrm u=1$. Measurability refers to the Borel $\sigma$-algebra. A family indexed by
$\{0,\dots,k-1\}$ is written $(A_i)_{i<k}$, and $\sum_i$ means $\sum_{i<k}$. For a set $A$, $\ind A$
is its indicator function and $A\setminus B$ the set difference.

Division by zero, logarithms of nonpositive numbers, real powers, square roots of negative numbers,
subtraction of natural numbers, oriented integrals, integrals of nonintegrable functions or of
functions with values in an incomplete space, and the measure of nonmeasurable sets are taken in the
sense of the Lean expressions; these conventions are stated at the beginning of \cref{app:lean}.

\subsection{The Gaussian measure and noise stability}\label{sec:defs-gaussian}

\begin{definition}\label{def:normal}
For $t,z\in\R$ put $\varphi(t)=(2\pi)^{-1/2}e^{-t^2/2}$ and $\Phi(z)=\int_{(-\infty,z]}\varphi(t)\,\dd t$.
For $q\in(0,1)$, $\Phiinv(q)$ is the real number $z$ with $\Phi(z)=q$, which exists and is unique
since $\Phi$ is continuous and strictly increasing with limits $0$ and $1$; for $q\notin(0,1)$,
$\Phiinv(q)=0$.
\end{definition}

\begin{definition}\label{def:gaussian}
$\gamma_1$ is the measure on $\R$ with density $\varphi$ with respect to Lebesgue measure, the
standard normal distribution. For $z\in\R$, $\Phibar(z)=\gamma_1\bigl((z,\infty)\bigr)$ is the
standard normal tail; $\Phibar(z)=1-\Phi(z)$. For a finite-dimensional real inner product space $E$
of dimension $m$ with its Borel $\sigma$-algebra, the standard Gaussian measure $\gamma_E$ on $E$ is
the image of $\gamma_1^{\otimes m}$ under $x\mapsto\sum_{i<m}x_if_i$ for an orthonormal basis
$(f_i)_{i<m}$ of $E$; it does not depend on the basis. We write $\gamma_d=\gamma_{\R^d}$, and
$\gamma=\gamma_d$ when $d$ is clear from the context.
\end{definition}

\begin{definition}\label{def:ou}
Let $n\in\N$. For $\rho\in\R$, $f\colon\R^n\to\R$, $x\in\R^n$ and $A\subseteq\R^n$, the
Ornstein--Uhlenbeck operator and the noise stability of $A$ at correlation $\rho$ are
\[
\T\rho f(x)=\int f\bigl(\rho x+\sqrt{1-\rho^2}\,y\bigr)\,\dd\gamma_n(y),\qquad
\Stab\rho A=\int\ind A\,\T\rho\ind A\,\dd\gamma_n .
\]
For $u\in\R^n$ and $b\in\R$, the closed half-space is $\hs ub=\{x\in\R^n:b\le\ip ux\}$.
\end{definition}

\subsection{Partitions, bands and simplices}\label{sec:defs-partitions}

\begin{definition}\label{def:partition}
Let $d,k\in\N$.
\begin{enumerate}[label=(\alph*)]
\item A family $(A_i)_{i<k}$ of subsets of $\R^d$ is a \emph{partition} of $\R^d$ if every $A_i$ is
measurable, $A_i\cap A_j=\emptyset$ for $i\ne j$, and $\bigcup_{i<k}A_i=\R^d$.
\item For $u\in\R^d$ and $b,L\in\R$, the \emph{normal band} is
$\Band ubL=\{x\in\R^d:\abs{b(\ip ux-b)}\le L\}$.
\item A family $v=(v_i)_{i<k}$ of vectors of $\R^d$ is a \emph{regular simplex} if
$\ip{v_i}{v_j}=\delta_{ij}-1/k$ for all $i,j<k$, where $\delta_{ij}=1$ if $i=j$ and $\delta_{ij}=0$
otherwise.
\item For a family $v=(v_i)_{i<k}$ of vectors of $\R^d$ and $i<k$, the \emph{simplex cell}
\[
\Cell vi=\{x\in\R^d:\ip{v_j}x\le\ip{v_i}x\text{ for all }j<k,\text{ and }\ip{v_j}x<\ip{v_i}x
\text{ for all }j<i\}
\]
is the set of points at which $\ip{v_i}{\cdot}$ is largest among $\ip{v_0}{\cdot},\dots,
\ip{v_{k-1}}{\cdot}$ and $i$ is the least index with this property.
\end{enumerate}
\end{definition}

\begin{definition}\label{def:simplex-constant}
For $\rho\in\R$ and $k\in\N$,
\[
\ck k=\ck k(\rho)=\Gamma\Bigl(\frac1{1+\rho}\Bigr)^2\,k^{-(1-\rho)/(1+\rho)}\,
(4\pi\log k)^{-\rho/(1+\rho)}\,\frac1{\sqrt{1-\rho^2}}.
\]
\end{definition}

\subsection{Notation used in the proofs}\label{sec:defs-notation}

Let $n\in\N$. On $\R^n\times\R^n$ with the measure $\gamma_n\otimes\gamma_n$ we write $X$ and $X'$ for
the two coordinates, $\E$ for the integral with respect to $\gamma_n\otimes\gamma_n$ and $\Prob$ for
the measure $\gamma_n\otimes\gamma_n$; for $\rho\in\R$ we put $Y_\rho=\rho X+\sqrt{1-\rho^2}\,X'$.
For a unit vector $u$ of $\R^n$, $\orth u$ is the orthogonal complement of $\R u$, a
finite-dimensional real inner product space with the standard Gaussian measure $\gamma_{\orth u}$.

For $\rho\in(-1,0)$ we use the constants
\[
\sigma=\sqrt{1-\rho^2},\qquad \lambda=\frac\rho{1+\rho},\qquad \lamb=-\lambda=\frac{-\rho}{1+\rho},
\qquad \nu=\frac{-\rho}{1-\rho},\qquad \tau=\frac{4\rho^2}{1-\rho^2},\qquad \alpha=\frac{-4\rho}{1-\rho}.
\]
A \emph{threshold sequence} is a sequence $(b_k)_{k\in\N}$ of real numbers with $\Phibar(b_k)=1/k$
for every $k\ge2$; no condition is imposed for $k<2$.

\subsection{The Ornstein--Uhlenbeck semigroup}\label{sec:semigroup}

Throughout this subsection $n\in\N$, $\gamma=\gamma_n$, and functions on $\R^n$ are real valued. The
preliminary lemma on the semigroup, \cref{lem:ou-semigroup}, collects the semigroup and symmetry
identities, the Mehler formula with the kernel bounds, the pointwise bounds, the elementary properties
of noise stability and the gradient estimate that the later proofs use.

\begin{definition}\label{def:linear-growth}
A function $g\colon\R^n\to\R$ has \emph{linear growth} if it is measurable and there is a real $C$
with $\abs{g(x)}\le C(1+\nrm x)$ for every $x\in\R^n$.
\end{definition}

\begin{definition}\label{def:mehler}
Let $n\in\N$. For $s\in\R$ and $x,z\in\R^n$, the Mehler kernel is
\[
\Mk s(x,z)=\Bigl(\bigl(\sqrt{1-s^2}\bigr)^n\Bigr)^{-1}
\exp\Bigl(\frac{2s\ip xz-s^2\bigl(\nrm x^2+\nrm z^2\bigr)}{2(1-s^2)}\Bigr).
\]
For $\rho\in\R$ and $a,b\in\R^n$, the correlated quadratic form is
$\Qf\rho(a,b)=\rho^2\nrm a^2-2\rho\ip ab+\rho^2\nrm b^2$.
\end{definition}

\begin{lemma}\label{lem:ou-semigroup}
\begin{enumerate}[label=(\Alph*)]
\item Let $f,g\colon\R^n\to\R$ and $x\in\R^n$.
\begin{enumerate}[label=(\alph*)]
\item $\T1g=g$, and $\T0g(x)=\int g\,\dd\gamma$.
\item For all real $\rho$ and $c$: $\T\rho(y\mapsto c)(x)=c$ and $\T\rho(y\mapsto c\,g(y))(x)=c\,\T\rho g(x)$.
\item If $g(y)\ge0$ for every $y$, then $\T\rho g(x)\ge0$ for every real $\rho$.
\item If $f$ and $g$ have linear growth, then for every real $\rho$:
$\T\rho(f+g)(x)=\T\rho f(x)+\T\rho g(x)$, $\T\rho(f-g)(x)=\T\rho f(x)-\T\rho g(x)$, and, if
$f(y)\le g(y)$ for every $y$, $\T\rho f(x)\le\T\rho g(x)$.
\item For measurable $B\subseteq\R^n$, $\ind B$ has linear growth and $\T\rho\ind B(x)\in[0,1]$ for every
real $\rho$. If $g$ has linear growth and $\abs\rho\le1$, then $\T\rho g$ has linear growth.
\item If $\rho\in(-1,1)$ and $f=g$ $\gamma$-almost everywhere, then $\T\rho f(x)=\T\rho g(x)$.
\item Let $\rho\in[-1,1]$. The image of $\gamma\otimes\gamma$ under
$(p_1,p_2)\mapsto\bigl(\rho p_1+\sqrt{1-\rho^2}\,p_2,\ \sqrt{1-\rho^2}\,p_1-\rho p_2\bigr)$ is
$\gamma\otimes\gamma$, and its image under $(p_1,p_2)\mapsto\rho p_1+\sqrt{1-\rho^2}\,p_2$ is $\gamma$.
\item Let $\rho\in[-1,1]$ and let $f$ and $g$ have linear growth. Then
$\int\T\rho g\,\dd\gamma=\int g\,\dd\gamma$,
\[
\int f\,\T\rho g\,\dd\gamma=\int f(p_1)\,g\bigl(\rho p_1+\sqrt{1-\rho^2}\,p_2\bigr)\,\dd(\gamma\otimes\gamma)(p_1,p_2)
=\E f(X)g(Y_\rho),
\]
and $\int f\,\T\rho g\,\dd\gamma=\int g\,\T\rho f\,\dd\gamma$.
\item If $g$ has linear growth and $a,b\in[0,1]$, then $\T a(\T bg)=\T{ab}g$.
\item If $g$ has linear growth and $s\in[0,1]$, then
$\int g\,\T{s\cdot s}g\,\dd\gamma=\int(\T sg)^2\,\dd\gamma$; if $\rho\in[0,1]$, then
$\int g\,\T\rho g\,\dd\gamma\ge0$.
\item For measurable $A\subseteq\R^n$, $\Stab0A=\gamma(A)^2$.
\end{enumerate}
\item Let $s\in\R$ and $x,y,z,e\in\R^n$.
\begin{enumerate}[label=(\alph*)]
\item If $s\in(-1,1)$, then $\Mk s(x,z)>0$,
\[
\Mk s(x,z)=\bigl((\sqrt{1-s^2})^n\bigr)^{-1}\exp\Bigl(\frac{\nrm z^2}2-\frac{\nrm{z-sx}^2}{2(1-s^2)}\Bigr)
=\exp\Bigl(-\frac n2\log(1-s^2)+\frac{\nrm z^2}2-\frac{\nrm{z-sx}^2}{2(1-s^2)}\Bigr),
\]
and for every $g\colon\R^n\to\R$,
$\int g\bigl(sx+\sqrt{1-s^2}\,w\bigr)\,\dd\gamma(w)=\int g(z)\Mk s(x,z)\,\dd\gamma(z)$.
\item If $s\in(-1,1)$, $R\in\R$ and $\nrm x\le R$, then
$\Mk s(x,z)\le\bigl((\sqrt{1-s^2})^n\bigr)^{-1}\exp\bigl(R\nrm z/(1-s^2)\bigr)$.
\item For $k\in\N$ and $\beta\in\R$, the function $z\mapsto(1+\nrm z)^k e^{\beta\nrm z}$ is
$\gamma$-integrable.
\item If $s\in(-1,1)$, then
$\nrm{\tfrac s{1-s^2}(z-sy)}\le(1-s^2)^{-1}(\nrm z+\nrm y)$ and
$\abs{\ip{\tfrac s{1-s^2}(z-sy)}e}\le(1-s^2)^{-1}(1+\nrm y)\nrm e\,(1+\nrm z)$.
\end{enumerate}
\item For $s\in\R$, $f\colon\R^n\to\R$ and $y,e\in\R^n$ put
\begin{align*}
\OUg sf(y,e)&=\int f(z)\,\Mk s(y,z)\,\ip{\tfrac s{1-s^2}(z-sy)}e\,\dd\gamma(z),\\
\OUh sf(y,e)&=\int f(z)\,\Mk s(y,z)\Bigl(\ip{\tfrac s{1-s^2}(z-sy)}e^2-\frac{s^2}{1-s^2}\Bigr)\dd\gamma(z).
\end{align*}
If $s\in(-1,1)$, $A\subseteq\R^n$, $y,e\in\R^n$ and $\nrm e=1$, then
$\abs{\OUh s{\ind A}(y,e)}\le2s^2/(1-s^2)$.
\item Let $f\colon\R^n\to\R$.
\begin{enumerate}[label=(\roman*)]
\item If $f$ is measurable and $M\in\R$ satisfies $\abs{f(z)}\le M$ for all $z$, then $f$ has linear
growth. In particular a measurable $F$ with $\abs{F(z)}\le1$ for all $z$ has linear growth.
\item If $M\in\R$ and $\abs{f(z)}\le M$ for all $z$, then $\abs{\T\rho f(x)}\le M$ for all
$\rho\in\R$ and $x\in\R^n$.
\item If $c_1,c_2\in\R$, $f$ is measurable and $f(z)\in[c_1,c_2]$ for all $z$, then
$\T sf(x)\in[c_1,c_2]$ for all $s\in\R$ and $x\in\R^n$. If $0\le c$ and $F(z)\in[c,1]$ for all $z$,
then $\abs{F(z)}\le1$ for all $z$, and if moreover $F$ is measurable, then $\T sF(y)\in[c,1]$ for all
$s\in\R$ and $y\in\R^n$.
\item For $r\in\R$ with $\abs r\le1$ and $y,z\in\R^n$,
$\nrm{ry+\sqrt{1-r^2}\,z}\le\nrm y+\nrm z$.
\item Let $a,b\in\R$ with $b\ge0$, let $\abs{f(x)}\le a+b\nrm x$ for all $x$, and let $\abs r\le1$.
Then $\abs{\T rf(y)}\le a+b\nrm y+b\int\nrm z\,\dd\gamma(z)$ for every $y\in\R^n$.
\item Let $a,b\colon\R^n\to\R$ be measurable and $A,B\in\R$ with $\abs{a(z)}\le A$ and
$\abs{b(z)}\le B$ for all $z$. Then for every $r\in\R$ the function
$(p_1,p_2)\mapsto a(p_1)\,b\bigl(rp_1+\sqrt{1-r^2}\,p_2\bigr)$ is $\gamma\otimes\gamma$-integrable,
and for $\abs r\le1$ the function $y\mapsto a(y)\,\T rb(y)$ is $\gamma$-integrable.
\item Let $g$ be measurable and $r,s\in\R$, $x\in\R^n$. Then
$\T{-r}g(x)=\T r\bigl(z\mapsto g(-z)\bigr)(x)$ and, for measurable $f$,
$\T s\bigl(z\mapsto f(-z)\bigr)(x)=\T sf(-x)$. For measurable $A\subseteq\R^n$ and $r\in\R$,
$\Stab{-r}A=\int\ind A(x)\,\T r\ind{-A}(x)\,\dd\gamma(x)$, where $-A=\{x:-x\in A\}$.
\end{enumerate}
\item Let $\rho\in\R$.
\begin{enumerate}[label=(\roman*)]
\item $\Stab\rho A\ge0$ for every measurable $A\subseteq\R^n$.
\item $\Stab\rho A\le\Stab\rho B$ for measurable $A,B\subseteq\R^n$ with $A\subseteq B$.
\item $\Stab\rho{\R^n}=1$.
\item If $\rho\in[-1,1]$ and $C\subseteq\R^n$ is measurable, then
$\Stab\rho C=\E\bigl[\ind C(X)\,\ind C(Y_\rho)\bigr]$.
\item For $u\in\R^n$ and $b,L\in\R$ the normal band $\Band ubL$ is measurable.
\end{enumerate}
\item Let $f\colon\R^n\to\R$ be measurable with $\abs{f(z)}\le1$ for all $z$, and let $s\in(-1,1)$.
For $y\in\R^n$ let $\OUd sf(y)$ be the continuous linear functional on $\R^n$ given by the Bochner
integral, in the normed space of continuous linear functionals on $\R^n$,
$\OUd sf(y)=\int f(z)\,\Mk s(y,z)\,\ip{\tfrac s{1-s^2}(z-sy)}{\cdot}\,\dd\gamma(z)$. Then for all
$x,y,v\in\R^n$ the function $\T sf$ has Fr\'echet derivative $\OUd sf(y)$ at $y$,
$\OUd sf(y)v=\OUg sf(y,v)$, the operator norm satisfies $\nrm{\OUd sf(y)}\le\abs s/\sqrt{1-s^2}$, and
\[
\abs{\T sf(y)-\T sf(x)}\le\frac{\abs s}{\sqrt{1-s^2}}\,\nrm{y-x}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Write $\sigma_\rho=\sqrt{1-\rho^2}$, and $c=\sigma_s$ in (B), (C) and (F).

(A) (a) and (b) are read off from \cref{def:ou}: for $\rho=1$ the integrand is $g(x)$, for $\rho=0$
it is $g(y)$, and constants leave the integral of a probability measure. (c) is the positivity of
the integral. (d) If $g$ has linear growth with constant $C$, then for fixed $a,c'\in\R$ and $x$ the
function $y\mapsto g(ax+c'y)$ is measurable and bounded by $\abs C(1+\abs a\nrm x+\abs{c'})(1+\nrm y)$,
which is $\gamma$-integrable by (B)(c) with $k=1$ and $\beta=0$; additivity and monotonicity of the
integral give (d). (e) $\ind B$ is measurable and bounded by $1\le1+\nrm x$; by (c), (d) and (b),
$0\le\T\rho\ind B(x)\le\T\rho1(x)=1$. If $\abs\rho\le1$, then
$\nrm{\rho x+\sigma_\rho y}\le\nrm x+\nrm y$, so $\abs{\T\rho g(x)}\le\abs C(1+M)(1+\nrm x)$ with
$M=\int\nrm y\,\dd\gamma(y)$, and $\T\rho g$ is measurable as a parametric integral of a jointly
measurable function. (f) By (B)(a), $\T\rho f(x)=\int f(z)\Mk\rho(x,z)\,\dd\gamma(z)$, and the same for
$g$; the two integrands agree almost everywhere.

(g) Let $\theta=\arccos\rho$, so $\cos\theta=\rho$ and $\sin\theta=\sigma_\rho$. The rotation
$(p_1,p_2)\mapsto(\cos\theta\,p_1+\sin\theta\,p_2,\ -\sin\theta\,p_1+\cos\theta\,p_2)$ preserves the product of a centred Gaussian measure with itself (a
theorem of Mathlib), the map $(p_1,p_2)\mapsto(p_1,-p_2)$ preserves $\gamma\otimes\gamma$ since
$\gamma$ is invariant under $x\mapsto-x$, and the map of (g) is the composite of the two; the image of
$\gamma\otimes\gamma$ under the first projection is $\gamma$.

(h) By (B)(c) with $k=1$ and $\beta=0$, $g$ is $\gamma$-integrable, so by (g) $g(\rho p_1+\sigma_\rho p_2)$
is $(\gamma\otimes\gamma)$-integrable, and Fubini and (g) give
$\int\T\rho g\,\dd\gamma=\int g(\rho p_1+\sigma_\rho p_2)\,\dd(\gamma\otimes\gamma)
=\int g\,\dd\gamma$. The function $f(p_1)g(\rho p_1+\sigma_\rho p_2)$ is measurable and bounded by
$\abs C\abs D(1+\nrm{p_1})^2(1+\nrm{p_2})^2$, with $C,D$ the constants of $f,g$, which is integrable; Fubini
gives the second identity, whose right side is $\E f(X)g(Y_\rho)$ in the notation of
\cref{sec:defs-notation}. For the symmetry, compose $g(p_1)f(\rho p_1+\sigma_\rho p_2)$ with the
measure-preserving map of (g): since $\rho(\rho p_1+\sigma_\rho p_2)+\sigma_\rho(\sigma_\rho p_1-\rho p_2)=p_1$,
it becomes $g(\rho p_1+\sigma_\rho p_2)f(p_1)$.

(i) Fix $x$ and put $\kappa=\sigma_{ab}$; then $(b\sigma_a)^2+\sigma_b^2=\kappa^2$ and
$b\sigma_a,\sigma_b\ge0$. For $\beta,\beta'\ge0$ with $\beta^2+\beta'^2=\kappa^2$, the image of
$\gamma\otimes\gamma$ under $(p_1,p_2)\mapsto\beta p_1+\beta'p_2$ is the image of $\gamma$ under
$y\mapsto\kappa y$: if $\kappa=0$ both maps are $0$, and otherwise (g) applies with
$\rho'=\beta/\kappa$. Since $b(ax+\sigma_ay)+\sigma_bw=ab\,x+b\sigma_ay+\sigma_bw$, Fubini and this image
give $\T a(\T bg)(x)=\int g(ab\,x+\kappa y)\,\dd\gamma(y)=\T{ab}g(x)$; the integrability needed is that of
$y\mapsto g(ab\,x+\kappa y)$, by (d).

(j) By (e), $\T sg$ has linear growth; by (i) and the symmetry of (h),
$\int g\,\T{s\cdot s}g\,\dd\gamma=\int g\,\T s(\T sg)\,\dd\gamma=\int(\T sg)^2\,\dd\gamma$. For
$\rho\in[0,1]$ write $\rho=\sqrt\rho\cdot\sqrt\rho$. (k) By (a), $\T0\ind A=\gamma(A)$, so
$\Stab0A=\gamma(A)^2$.

(B) (a) Positivity is that of the exponential. Expanding $\nrm{z-sx}^2=\nrm z^2-2s\ip xz+s^2\nrm x^2$
gives the first identity, and $(c^n)^{-1}=\exp(-\tfrac n2\log(1-s^2))$ the second. The measure
$\gamma$ has the density $g_n(w)=((\sqrt{2\pi})^n)^{-1}e^{-\nrm w^2/2}$ with respect to Lebesgue
measure: $g_n$ is a probability density by the Gaussian integral of Mathlib, and the characteristic
function of $g_n\,\dd w$ is $e^{-\nrm t^2/2}$, that of $\gamma$. Hence
$\int g(sx+cw)\,\dd\gamma(w)=\int g_n(w)g(sx+cw)\,\dd w$, and the substitution $w=c^{-1}(z-sx)$, valid for
the Bochner integral without integrability assumptions, turns this into
$\int c^{-n}g_n(c^{-1}(z-sx))g(z)\,\dd z$. By the first identity,
$g_n(z)\Mk s(x,z)=c^{-n}g_n(c^{-1}(z-sx))$, and reading the density backwards gives the Mehler formula.
(b) Since $\abs s\le1$, $2s\ip xz\le2R\nrm z$ and $-s^2(\nrm x^2+\nrm z^2)\le0$. (c) $(1+\nrm z)^k\le
e^{k\nrm z}$ and $(k+\beta)\nrm z\le(k+\abs\beta)^2+\tfrac14\nrm z^2$, so the function is at most
$e^{(k+\abs\beta)^2}e^{\nrm z^2/4}$, and $g_n(z)e^{\nrm z^2/4}$ is a multiple of $e^{-\nrm z^2/4}$.
(d) $\abs s\nrm{z-sy}\le\nrm z+\nrm y$, then the Cauchy--Schwarz inequality and
$\nrm z+\nrm y\le(1+\nrm y)(1+\nrm z)$.

(C) By (B)(a) applied to $z\mapsto\ind A(z)(\ip{\frac s{1-s^2}(z-sy)}e^2-\frac{s^2}{1-s^2})$ and the
substitution $z=sy+cw$, for which $\frac s{1-s^2}(z-sy)=\frac scw$,
\[
\OUh s{\ind A}(y,e)=\frac{s^2}{1-s^2}\int\ind A(sy+cw)\bigl(\ip we^2-1\bigr)\dd\gamma(w).
\]
If the integrand is not integrable its integral is zero. Otherwise the bound follows by integration of
its absolute value: $\abs{\ind A(sy+cw)(\ip we^2-1)}\le\ip we^2+1$, and
$\int(\ip we^2+1)\,\dd\gamma(w)=\nrm e^2+1=2$, since $\int\ip vw\ip{v'}w\,\dd\gamma(w)=\ip v{v'}$.

(D) (i) $\abs{f(x)}\le\abs M(1+\nrm x)$. (ii) The integrand of $\T\rho f(x)$ is bounded by $M$ and
$\gamma$ is a probability measure; if the integrand is not integrable, the integral is $0\le M$.
(iii) By (i), $f$ and the constants have linear growth, and (A)(b),(d) give
$c_1\le\T sf(x)\le c_2$; for the second sentence, $c\ge0$ gives $-1\le F\le1$. (iv)
$\abs r\le1$ and $\sqrt{1-r^2}\le1$. (v) By (iv), the integrand is bounded by $a+b\nrm y+b\nrm z$,
which is integrable by (B)(c). (vi) The first function is measurable and bounded by $AB$; the
function $\T rb$ is measurable, as a parametric integral of a jointly measurable function, and
$\abs{a\,\T rb}\le AB$ by (ii). (vii) $\gamma$ is invariant under $y\mapsto-y$, so
$\int h(-y)\,\dd\gamma(y)=\int h\,\dd\gamma$ for measurable $h$; with $h(y)=g(-rx+\sqrt{1-r^2}\,y)$ this is
the first identity. The second is the first with $r=s$ applied to $f$, since
$-sx+\sqrt{1-s^2}\,y=s(-x)+\sqrt{1-s^2}\,y$, and the third is the first with $g=\ind A$.

(E) For measurable $C$, $\T\rho\ind C$ takes values in $[0,1]$ by (A)(e). (i) The integrand is
nonnegative. (ii) The functions $\ind A\T\rho\ind A$ and $\ind B\T\rho\ind B$ are measurable by
parametric measurability and bounded by one by (D)(iii), hence integrable. Pointwise $\ind A\le\ind B$
and $\T\rho\ind A\le\T\rho\ind B$ by (A)(d),(e); all four factors are nonnegative, and we integrate.
(iii) $\T\rho1=1$ by (A)(b). (iv) is (A)(h) with $f=g=\ind C$. (v) $\Band ubL$ is the set where the
continuous function $x\mapsto\abs{b(\ip ux-b)}$ is at most $L$.

(F) By (B)(a), $\T sf(x)=\int f(z)\Mk s(x,z)\,\dd\gamma(z)$ for every $x$. For fixed $z$, by the
second form of $\Mk s$ in (B)(a), $x\mapsto\Mk s(x,z)$ has Fr\'echet derivative
$\Mk s(x,z)\ip{\frac s{1-s^2}(z-sx)}{\cdot}$, the derivative of $-\nrm{z-sx}^2/(2(1-s^2))$ being
$v\mapsto s\ip{z-sx}v/(1-s^2)$. Let $R=\nrm y+1$ and $c_0=(c^n)^{-1}$. For $\nrm{x-y}<1$, (B)(b),(d)
bound the operator norm of $f(z)\Mk s(x,z)\ip{\frac s{1-s^2}(z-sx)}{\cdot}$ by
$c_0(1-s^2)^{-1}(1+R)(1+\nrm z)e^{R\nrm z/(1-s^2)}$, which is integrable by (B)(c), and
$f\,\Mk s(y,\cdot)$ is integrable by (B)(b),(c). Differentiation under the integral sign gives the
Fr\'echet derivative $\OUd sf(y)$. Along the line $\theta\mapsto y+\theta v$ the same argument, with
the kernel derivative $\Mk s(y+\theta v,z)\ip{\frac s{1-s^2}(z-s(y+\theta v))}v$ and the same bounds
for $\abs\theta<1$, shows that $\theta\mapsto\T sf(y+\theta v)$ has at $0$ the derivative
$\OUg sf(y,v)$; by the chain rule this derivative is also $\OUd sf(y)v$, and derivatives are unique.
For the norm, the substitution $z=sy+cw$ in (B)(a) gives
$\OUg sf(y,e)=\frac sc\int f(sy+cw)\ip we\,\dd\gamma(w)$; for $\nrm e=1$,
$\abs{f(sy+cw)\ip we}\le(\ip we^2+1)/2$, whose integral is $1$ (\cref{lem:marginals}(A)(d)), so
$\abs{\OUg sf(y,e)}\le\abs s/c$. Since $\OUg sf(y,tv)=t\,\OUg sf(y,v)$ for real $t$, this gives
$\abs{\OUd sf(y)v}\le(\abs s/c)\nrm v$ for every $v$. The last claim is the mean value inequality on the
convex set $\R^n$.
\end{proof}

\subsection{One-dimensional Gaussian tails}\label{sec:tails}

This subsection lists the one-dimensional estimates on $\varphi$ and $\Phibar$ that the later
proofs cite (\cref{lem:phi}) and derives the growth of the thresholds $b$ with $\Phibar(b)=1/k$
(\cref{lem:thresholds}). The shift bounds at scale $1/b$ describe the normal band $\Band ubL$, which
for $b>0$ lies in the slab $b-L/b\le\ip ux\le b+L/b$. Each item of \cref{lem:phi} follows from
\cref{def:normal,def:gaussian} by elementary calculus.

\begin{lemma}\label{lem:phi}
\begin{enumerate}[label=(\Alph*)]
\item
\begin{enumerate}[label=(\alph*)]
\item For all $t,x,y\in\R$: $\varphi(t)>0$, $\varphi(-t)=\varphi(t)$,
$\varphi(y)=\varphi(x)\exp\bigl((x^2-y^2)/2\bigr)$, and $\varphi(t)\le\varphi(0)\le\frac12$; if
$0\le x\le y$, then $\varphi(y)\le\varphi(x)$. The function $\varphi$ is continuous, has at $t$ the
derivative $-t\varphi(t)$, and tends to $0$ at $+\infty$; the density of $\gamma_1$ given by Mathlib
is $\varphi$, and for every function $f$ from $\R$ to a real normed space,
$\int f\,\dd\gamma_1=\int\varphi(t)f(t)\,\dd t$.
\item For $n\in\N$ the functions $x\mapsto x^ne^{-x^2/2}$ and $x\mapsto x^n\varphi(x)$ are Lebesgue
integrable; $\int\varphi=1$, $\int_{(0,\infty)}\varphi=\frac12$, and
$\int_{(t,\infty)}s\varphi(s)\,\dd s=\varphi(t)$ for every $t$. For $f\colon\R\to\R$ and $a,b\in\R$,
$\int_{(a,\infty)}f(x+b)\,\dd x=\int_{(a+b,\infty)}f(x)\,\dd x$.
\item For measurable $S\subseteq\R$, $\gamma_1(S)=\int_S\varphi$. For $z\in\R$:
$\Phibar(z)=\int_{(z,\infty)}\varphi=\frac12-\int_0^z\varphi$; $\gamma_1((-\infty,z])=\gamma_1((-\infty,z))=1-\Phibar(z)$,
$\gamma_1([z,\infty))=\Phibar(z)$ and $\gamma_1((z,\infty))=1-\Phi(z)$; for $t\le u$,
$\int_{(t,u]}\varphi=\Phibar(t)-\Phibar(u)$.
\item $\Phibar$ has at $z$ the derivative $-\varphi(z)$; it is continuous and nonincreasing, takes
values in $[0,1]$, and tends to $0$ at $+\infty$.
\item Let $a\in\R$ and $g,g'\colon\R\to\R$ be such that $g$ has at every $x\ge a$ the derivative
$g'(x)\le0$, and $g(x)\to0$ as $x\to\infty$. Then $g(x)\ge0$ for every $x\ge a$.
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item If $x>0$, then $\Phibar(x)\le\varphi(x)/x$ and $\Phibar(x)\le1/(2x)$.
\item If $x\ge0$, then $\varphi(x)\le(1+x)\Phibar(x)$, that is $\varphi(x)/(1+x)\le\Phibar(x)$. If
$x\ge1$, then $\varphi(x)/x\le2\Phibar(x)$.
\item If $t\ge0$, then $t\varphi(t)/(1+t^2)\le\Phibar(t)$; if $t>0$, then
$\varphi(t)\le(t+t^{-1})\Phibar(t)$.
\item If $b>0$, then $1\le\varphi(b)/(b\Phibar(b))\le1+b^{-1}$; and
$\varphi(b)/(b\Phibar(b))\to1$ as $b\to\infty$.
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item For $x,y\in\R$ with $y\ge0$: $\Phibar(x+y)\le e^{-xy}\Phibar(x)$.
\item For $x,y\in\R$ with $y\le0$: $\exp(-xy-y^2/2)\Phibar(x)\le\Phibar(x+y)$.
\item For $0\le\delta\le z$: $\Phibar(z-\delta)-\Phibar(z)\le\delta\varphi(z-\delta)$.
\item For $b,s\in\R$ with $b\ne0$: $\varphi(b+s/b)/\varphi(b)=\exp(-s-s^2/b^2/2)$.
\item For $b>0$: $\Phibar(b+b^{-1})\le\Phibar(b)/2$.
\item For $b\ge1$: $\varphi(2b)\le\Phibar(b)$.
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item Let $b,s\in\R$ with $b>0$ and $b+s/b>0$. Then
\[
\frac1{b^{-1}+1+sb^{-2}}\exp\Bigl(-s-\frac{s^2b^{-2}}2\Bigr)\le\frac{\Phibar(b+s/b)}{\Phibar(b)}
\le\frac{b^{-1}+1}{1+sb^{-2}}\exp\Bigl(-s-\frac{s^2b^{-2}}2\Bigr).
\]
\item For every $s\in\R$ there is $b_0$ such that $b>0$ and $b+s/b>0$ for every $b>b_0$, and
$\Phibar(b+s/b)/\Phibar(b)\to e^{-s}$ as $b\to\infty$.
\item Let $b,Y_0,y\in\R$ with $b>0$, $Y_0b^{-2}<1$, $Y_0/b<b$ and $\abs y\le Y_0$. Then
\[
\Phibar(b-y/b)\le\frac{b^{-1}+1}{1-Y_0b^{-2}}\,\Phibar(b)\,e^y .
\]
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item $\Phi$ has at every $z\in\R$ the derivative $\varphi(z)$; $\Phi$ is strictly increasing,
$\Phi(z)\in(0,1)$ and $\Phi(-z)=1-\Phi(z)$ for every $z$.
\item $\Phiinv(\Phi(z))=z$ for every $z$; $\Phiinv$ is strictly increasing on $(0,1)$;
$\Phiinv(1-q)=-\Phiinv(q)$ for $q\in(0,1)$.
\item For $q\in(0,1)$, $\Phiinv$ is continuous at $q$ and has at $q$ the derivative
$1/\varphi(\Phiinv(q))$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{lemma}\label{lem:thresholds}
\begin{enumerate}[label=(\alph*)]
\item $\Phibar(z)>0$ for every $z$; $\Phibar(0)=\frac12$; $\Phibar$ is strictly decreasing; and if
$\Phibar(t)\le\Phibar(c)$, then $c\le t$.
\item For every $q$ with $0<q\le\frac12$ there is $b\ge0$ with $\Phibar(b)=q$.
\item For every $b$, $\log\varphi(b)=-b^2/2-\log(2\pi)/2$. If $b\ge1$, then
\[
\frac{b^2}2+\frac{\log(2\pi)}2+\log b\le-\log\Phibar(b)\le\frac{b^2}2+\frac{\log(2\pi)}2+\log(1+b).
\]
\item With $\Lambda(b)=-\log\Phibar(b)$: $b^2-2\Lambda(b)+\log\Lambda(b)+\log(4\pi)\to0$ as $b\to\infty$.
\item Let $(b_k)_{k\in\N}$ be a threshold sequence. Then $b_k\to\infty$; for every $s\in\R$,
$k\,\Phibar(b_k+s/b_k)\to e^{-s}$; and $k\varphi(b_k)/b_k\to1$, as $k\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $y\ge0$, $0<\varphi(y)\le(1+y)\Phibar(y)$ by \cref{lem:phi}(B)(b), and $\Phibar$ is
nonincreasing; $\Phibar(0)=\frac12$ by \cref{lem:phi}(A)(c); $\Phibar'=-\varphi<0$. If $t<c$, then
$\Phi(t)<\Phi(c)$ by \cref{lem:phi}(E)(a), so $\Phibar(t)>\Phibar(c)$.
(b) At $M=1/(2q)$, $\Phibar(M)\le1/(2M)=q\le\Phibar(0)$ by \cref{lem:phi}(B)(a); apply the intermediate
value theorem to $\Phibar$ on $[0,M]$.
(c) Take logarithms of $\varphi(b)=(2\pi)^{-1/2}e^{-b^2/2}$ and of
$\varphi(b)/(1+b)\le\Phibar(b)\le\varphi(b)/b$ (\cref{lem:phi}(B)(a),(b)).
(d) Put $c=\log(2\pi)/2$ and $\delta(b)=\Lambda(b)-b^2/2-c-\log b$. By (c), $0\le\delta(b)\le
\log(1+b^{-1})\le b^{-1}$ for $b\ge1$, so $\Lambda(b)\ge b^2/2>0$ and $2\Lambda(b)/b^2=1+(2c+2\log b+2\delta(b))b^{-2}\to1$. Since
$\log(4\pi)=\log2+2c$,
\[
b^2-2\Lambda(b)+\log\Lambda(b)+\log(4\pi)=\log\frac{2\Lambda(b)}{b^2}-2\delta(b)\to0 .
\]
(e) By (a), $1/k<\Phibar(M)$ for every $M$ and all large $k$, so $b_k\ge M$ eventually. For $k\ge2$,
$k\Phibar(b_k+s/b_k)=\Phibar(b_k+s/b_k)/\Phibar(b_k)$ and $k\varphi(b_k)/b_k=\varphi(b_k)/(b_k\Phibar(b_k))$;
compose the limits of \cref{lem:phi}(D)(b) and \cref{lem:phi}(B)(d) with $b_k\to\infty$.
\end{proof}

\subsection{Gaussian vectors}\label{sec:gaussian}

In this subsection $E$ is a finite-dimensional real inner product space with its Borel
$\sigma$-algebra, and for $e\in E$ we write $\orth{(\R e)}$ for the orthogonal complement of $\R e$,
again such a space. The orthogonal decomposition, \cref{lem:marginals}, collects the laws of linear
functionals, the splitting of $\gamma_E$ along a unit vector, the joint law of two projections, sums of
independent Gaussians, Stein's identity and the resampling of one coordinate;
\cref{lem:density-neg,lem:decorrelation} are used in \cref{sec:thresholds}.

\begin{lemma}\label{lem:marginals}
\begin{enumerate}[label=(\Alph*)]
\item
\begin{enumerate}[label=(\alph*)]
\item For $v\in E$, the image of $\gamma_E$ under $x\mapsto\ip vx$ is the image of $\gamma_1$ under
$t\mapsto\nrm vt$. Consequently, for every strongly measurable function $\psi$ from $\R$ to a real
normed space, $\int\psi(\ip vx)\,\dd\gamma_E(x)=\int\psi(\nrm vt)\,\dd\gamma_1(t)$, and for every
measurable $S\subseteq\R$, $\gamma_E(\{x:\ip vx\in S\})=\gamma_1(\{t:\nrm vt\in S\})$.
\item For $u\in E$ with $\nrm u=1$ and $b\in\R$, $\gamma_E(\{x:b<\ip ux\})=\Phibar(b)$.
\item For $v\in E$, the functions $x\mapsto\ip vx$ and $x\mapsto\nrm x$ are $\gamma_E$-integrable.
\item Let $n\in\N$ and $u\in\R^n$ with $\nrm u=1$. Then $y\mapsto\ip uy^2$ is $\gamma_n$-integrable
with $\int\ip uy^2\,\dd\gamma_n(y)=1$, and for every measurable $\psi\colon\R\to\R$,
$\int\psi(\ip uy)\,\dd\gamma_n(y)=\int\psi\,\dd\gamma_1$. The function $x\mapsto\nrm x^2$ is
$\gamma_n$-integrable.
\end{enumerate}
\item
Let $e\in E$ with $\nrm e=1$ and $W=\orth{(\R e)}$.
\begin{enumerate}[label=(\alph*)]
\item $\gamma_E$ is the image of $\gamma_1\otimes\gamma_W$ under $(t,w)\mapsto te+w$. For every
$\gamma_E$-integrable function $f$ from $E$ to a real Banach space,
\[
\int f\,\dd\gamma_E=\int_W\int_\R f(te+w)\,\dd\gamma_1(t)\,\dd\gamma_W(w)
=\int_\R\int_Wf(te+w)\,\dd\gamma_W(w)\,\dd\gamma_1(t).
\]
\item In any real inner product space, if $w$ is orthogonal to $e$, then $\ip e{te+w}=t\nrm e^2$ for
every real $t$; and if $\nrm{w_1}=1$, then the orthogonal projection $P$ onto $\orth{(\R w_1)}$
satisfies $\nrm{Pw_2}=\sqrt{\nrm{w_2}^2-\ip{w_1}{w_2}^2}$ for every $w_2$.
\item Let $n\in\N$ and $u\in\R^n$ with $\nrm u=1$. For $w\in\orth u$ and $t\in\R$,
$\ip u{tu+w}=t$ and $\ip uw=0$. There is a measurable map $P\colon\R^n\to\orth u$ with
$P(y)=y-\ip uyu$ for every $y$; every such map satisfies $P(tu+w)=w$ for $t\in\R$ and $w\in\orth u$,
and the image of $\gamma_n$ under a measurable such map is $\gamma_{\orth u}$.
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item Let $w_1,w_2\in E$ with $\nrm{w_1}=\nrm{w_2}=1$, put $r=\ip{w_1}{w_2}$, and let $f,g\colon\R\to\R$
be continuous with $\abs f\le C$ and $\abs g\le C$. Then
\[
\int f(\ip{w_1}x)\,g(\ip{w_2}x)\,\dd\gamma_E(x)=\int f(t)\int g\bigl(rt+\sqrt{1-r^2}\,b\bigr)\,\dd\gamma_1(b)\,\dd\gamma_1(t).
\]
\item For $g\colon\R\to\R$, $\sigma>0$ and $a\in\R$:
$\int g(a+\sigma b)\,\dd\gamma_1(b)=\int\varphi\bigl((y-a)/\sigma\bigr)\sigma^{-1}g(y)\,\dd y$.
\item A continuous $g\colon\R\to\R$ with $g(t)=0$ for $t\notin[\alpha,\beta]$ is Lebesgue integrable.
\item Let $f,g\colon\R\to\R$ be continuous and nonnegative with $f(t)=0$ for $t\notin[\alpha_1,\beta_1]$
and $g(t)=0$ for $t\notin[\alpha_2,\beta_2]$, and let $c,\sigma,M\in\R$ with $\sigma>0$ and
$\varphi(t)\,\varphi\bigl((y-ct)/\sigma\bigr)/\sigma\le M$ for all $t\in[\alpha_1,\beta_1]$ and
$y\in[\alpha_2,\beta_2]$. Then
\[
\int f(t)\int g(ct+\sigma b)\,\dd\gamma_1(b)\,\dd\gamma_1(t)\le M\Bigl(\int f(t)\,\dd t\Bigr)\Bigl(\int g(y)\,\dd y\Bigr).
\]
\end{enumerate}
\item
\begin{enumerate}[label=(\alph*)]
\item For $c\in\R$ and $v\ge0$ with $v=c^2$, the image of $\gamma_1$ under $x\mapsto cx$ is the normal
law with mean $0$ and variance $v$.
\item Let $f\colon\R\to\R$ be measurable with $\abs f\le C$, and $\alpha,\beta\in\R$. Then
$\int\!\!\int f(\alpha g+\beta h)\,\dd\gamma_1(h)\,\dd\gamma_1(g)=\int f\bigl(\sqrt{\alpha^2+\beta^2}\,t\bigr)\,\dd\gamma_1(t)$.
\item For $c>0$ and $y\in\R$: $\int\ind{(y,\infty)}(ct)\,\dd\gamma_1(t)=\Phibar(y/c)$.
\item For $\alpha,y\in\R$ and $\beta>0$:
$\int\Phibar\bigl((y-\alpha g)/\beta\bigr)\,\dd\gamma_1(g)=\Phibar\bigl(y/\sqrt{\alpha^2+\beta^2}\bigr)$.
\item If $\rho^2<1$, then $\sqrt{\rho^2+\sqrt{1-\rho^2}^{\,2}}=1$, and for every $y$,
$\int\Phibar\bigl((y-\rho g)/\sqrt{1-\rho^2}\bigr)\,\dd\gamma_1(g)=\Phibar(y)$.
\item For $\sigma>0$ and $a,z\in\R$:
$\int\ind{(-\infty,z)}(a+\sigma t)\,\dd\gamma_1(t)=\int\ind{(-\infty,z]}(a+\sigma t)\,\dd\gamma_1(t)=1-\Phibar((z-a)/\sigma)$
and $\int\ind{(z,\infty)}(a+\sigma t)\,\dd\gamma_1(t)=\Phibar((z-a)/\sigma)$.
\end{enumerate}
\item
Let $v\in E$ and let $A,A'\colon E\to\R$ be continuous with $\abs A\le C$, $\abs{A'}\le C$, and
such that for every $x$ the function $\tau\mapsto A(x+\tau v)$ has at $0$ the derivative $A'(x)$.
Then $\int\ip vxA(x)\,\dd\gamma_E(x)=\int A'\,\dd\gamma_E$.
\item Let $u\in E$, and for $x\in E$ and $t\in\R$ put $\rs xt=x+(t-\ip ux)u$, the point obtained from
$x$ by replacing its coordinate along $u$ by $t$ when $\nrm u=1$. Then
$a\rs xt+c\rs y{t'}=\rs{(ax+cy)}{at+ct'}$ for $x,y\in E$ and $t,t',a,c\in\R$, and $w(\rs xt)=w(x)$ for
every $w\colon E\to\R$ with $w(x+\tau u)=w(x)$ for all $x$ and $\tau$; if $\nrm u=1$, then all of the
following hold: $\ip u{\rs xt}=t$ and $\nrm{\xi-\ip u\xi u}^2=\nrm\xi^2-\ip u\xi^2$ for all $x,\xi\in E$
and $t\in\R$; the image of $\gamma_E\otimes\gamma_1$ under $(x,t)\mapsto\rs xt$ is $\gamma_E$;
$\int F\,\dd\gamma_E=\int\int F(\rs xt)\,\dd\gamma_1(t)\,\dd\gamma_E(x)$ for every $\gamma_E$-integrable
$F\colon E\to\R$; and for every measurable $F\colon E\times E\to\R$ with $\abs F\le C$ for a real $C$
\[
\int\!\!\int F(x,y)\,\dd\gamma_E(y)\,\dd\gamma_E(x)
=\int\!\!\int\!\!\int\!\!\int F\bigl(\rs xt,\rs y{t'}\bigr)\,\dd\gamma_1(t')\,\dd\gamma_1(t)\,\dd\gamma_E(y)\,\dd\gamma_E(x);
\]
finally, for $d\in\N$, $u\in\R^d$ and $f\colon\R^d\to\R$ with $f(x+\tau u)=f(x)$ for all $x$ and
$\tau$, $\T sf(x+\tau u)=\T sf(x)$ for all $s,\tau\in\R$ and $x\in\R^d$, and, if $\nrm u=1$,
$\rs{(x+\tau u)}t=\rs xt$ for all $x\in\R^d$ and $\tau,t\in\R$.
\end{enumerate}
\end{lemma}

\begin{proof}
(A) (a) The functional $\ip v\cdot$ is continuous and linear, so by Mathlib its image under $\gamma_E$
is the normal law with mean $0$ and variance $\nrm v^2$, which is also the image of $\gamma_1$ under
$t\mapsto\nrm vt$; the two consequences are the change of variables for image measures. (b) is (a)
with $S=(b,\infty)$. (c) $\gamma_E$ has a first moment (Mathlib), and $\abs{\ip v\cdot}\le\nrm v\nrm\cdot$.
(d) $\int\ip uy\ip uy\,\dd\gamma_n(y)=\nrm u^2=1$ by the covariance of $\gamma_n$; the second claim is
(a); and $\nrm x^2\le(1+\nrm x)^2$ is integrable by \cref{lem:ou-semigroup}(B)(c).

(B) (a) Both measures are probability measures, and for $\xi\in E$,
$\ip{te+w}\xi=\ip e\xi t+\ip w{P_W\xi}$ with $P_W$ the orthogonal projection onto $W$, so the
characteristic function of the image is $\exp(-\frac12\ip e\xi^2-\frac12\nrm{P_W\xi}^2)
=\exp(-\frac12\nrm\xi^2)$ by Pythagoras; the integrals follow by the change of variables and Fubini's
theorem in both orders. (b) $\ip e{te+w}=t\nrm e^2+\ip ew$, and Pythagoras with the projection
$w_2\mapsto\ip{w_1}{w_2}w_1$ onto $\R w_1$. (c) The first two identities are (b). The map
$y\mapsto y-\ip uyu$ is continuous with values in $\orth u$ and sends $tu+w$ to $w$; by (a), $\gamma_n$ is
the image of $\gamma_1\otimes\gamma_{\orth u}$ under $(t,w)\mapsto tu+w$, and composing with $P$ gives
the second projection, whose image is $\gamma_{\orth u}$.

(C) (a) The integrand is continuous and bounded by $C^2$. With $W=\orth{(\R w_1)}$ and $P$ the
projection onto $W$, (B)(a) writes the integral over $t$ and $w\in W$, where $\ip{w_1}{tw_1+w}=t$ and
$\ip{w_2}{tw_1+w}=rt+\ip{Pw_2}w$; by (A)(a) in $W$ and $\nrm{Pw_2}=\sqrt{1-r^2}$ ((B)(b)) the inner
integral is $\int g(rt+\sqrt{1-r^2}\,b)\,\dd\gamma_1(b)$. (b) By \cref{lem:phi}(A)(a) and the
substitution $y=a+\sigma b$. (c) Continuity and compact support. (d) By (b), (c) and
\cref{lem:phi}(A)(a) the left side is
$\int\varphi(t)f(t)\int\varphi((y-ct)/\sigma)\sigma^{-1}g(y)\,\dd y\,\dd t$, with nonnegative integrand
vanishing unless $t\in[\alpha_1,\beta_1]$ and $y\in[\alpha_2,\beta_2]$, where it is at most
$Mf(t)g(y)$.

(D) (a) Mathlib. (b) By (a) the double integral is the integral of the bounded measurable $f$ against
the convolution of the normal laws of variances $\alpha^2$ and $\beta^2$, which by Mathlib is the
normal law of variance $\alpha^2+\beta^2$. (f) $a+\sigma t<z$ if and only if $t<(z-a)/\sigma$, and
similarly for $\le$ and $>$; apply \cref{lem:phi}(A)(c). (c) is (f) with $a=0$. (d) By (f),
$\Phibar((y-\alpha g)/\beta)=\int\ind{(y,\infty)}(\alpha g+\beta h)\,\dd\gamma_1(h)$; integrate over $g$
and apply (b) and (c). (e) is (d) with $\alpha=\rho$, $\beta=\sqrt{1-\rho^2}>0$.

(E) If $v=0$, then $A'=0$ and both sides vanish. Otherwise let $c=\nrm v$ and $e=v/c$; both integrands
are integrable by (A)(c). By (B)(a) both integrals are integrals over $w\in\orth{(\R e)}$ of integrals
along the lines $te+w$, on which $\ip v{te+w}=ct$ and $s\mapsto A(se+w)$ has derivative
$A'(se+w)/c$. On each line apply the one-dimensional identity: if $g$ has derivative $g'(t)$ at every
$t$, $\abs g\le M$ and $\abs{g'}\le M'$, then $\int tg(t)\varphi(t)\,\dd t=\int g'(t)\varphi(t)\,\dd t$,
by integration by parts on $\R$ with $\varphi'(t)=-t\varphi(t)$, all three products being integrable.

(F) The algebraic identities are expansions of $\rs xt$ with $\nrm u=1$ where it is assumed; for $w$
take $\tau=t-\ip ux$. The image of $\gamma_E\otimes\gamma_1$ is a probability measure whose
characteristic function at $\xi$ is, since $\ip{\rs xt}\xi=\ip x{\xi-\ip u\xi u}+\ip u\xi t$,
$\exp(-\frac12\nrm{\xi-\ip u\xi u}^2-\frac12\ip u\xi^2)=\exp(-\frac12\nrm\xi^2)$; the integral identity
follows by Fubini. For bounded measurable $F$ on $E\times E$ apply this in $y$ for fixed $x$, then in
$x$ to the resulting bounded function, which is jointly measurable as a parametric integral, and
exchange the integrals over $y$ and $t$ by Fubini. Finally
$s(x+\tau u)+\sqrt{1-s^2}\,y=sx+\sqrt{1-s^2}\,y+(s\tau)u$, so the integrands of \cref{def:ou} agree.
\end{proof}

\begin{lemma}\label{lem:density-neg}
\begin{enumerate}[label=(\alph*)]
\item Let $0<r<1$, $t,y>0$ and $\sigma=\sqrt{1-r^2}$. Then
$r\,\varphi(t)\,\varphi\bigl((y+rt)/\sigma\bigr)/\sigma\le\bigl(\varphi(t)/t\bigr)\bigl(\varphi(y)/y\bigr)e^{-1}$.
\item Let $z\ge2$, $0\le\eta\le1$ and $t\in[z-\eta/z,z]$. Then $\varphi(t)/t\le4e\,\Phibar(z)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Put $v=(y+rt)/\sigma$ and $z=rty/(1-r)>0$. Then $(y^2-v^2)/2\le-z$: multiplied by $1-r^2>0$
this reads $y^2(1-r^2)-(y+rt)^2\le-2rty(1+r)$, and the difference of the two sides is
$-r^2(y-t)^2\le0$. By \cref{lem:phi}(A)(a), $\varphi(v)=\varphi(y)e^{(y^2-v^2)/2}\le\varphi(y)e^{-z}$.
Next $re^{-z}ty=ze^{-z}(1-r)$, $ze^{-z}\le e^{-1}$ (as $z\le e^{z-1}$), and $1-r\le\sigma$ (as
$(1-r)^2\le1-r^2$ for $0\le r\le1$); hence $re^{-z}/\sigma\le e^{-1}/(ty)$, and
\[
r\varphi(t)\frac{\varphi(v)}\sigma\le\varphi(t)\varphi(y)\frac{re^{-z}}\sigma\le\frac{\varphi(t)}t\,\frac{\varphi(y)}y\,e^{-1}.
\]

(b) Here $\eta/z\le\frac12$, so $t\ge z/2>0$. By \cref{lem:phi}(A)(a), $\varphi(t)=\varphi(z)e^{(z^2-t^2)/2}$,
and $z^2-t^2=(z-t)(z+t)\le(\eta/z)(2z)=2\eta\le2$, so $\varphi(t)\le e\varphi(z)$. Hence
$\varphi(t)/t\le2e\varphi(z)/z\le4e\Phibar(z)$ by \cref{lem:phi}(B)(b).
\end{proof}

\begin{lemma}\label{lem:decorrelation}
Let $n\in\N$, $\gamma=\gamma_n$, and let $f\colon\R^n\to\R$ be differentiable with $\nrm{Df(x)}\le\ell$ for
every $x$, where $Df$ is the Fr\'echet derivative. Then for $\theta\in[0,\pi]$,
$\E\abs{f(\cos\theta\,X+\sin\theta\,X')-f(X)}\le\theta\ell$.
\end{lemma}

\begin{proof}
Fix $(p_1,p_2)$ and let $q(\phi)=\cos\phi\,p_1+\sin\phi\,p_2$. On $[0,\theta]$ the composite $f\circ q$
has derivative $Df(q(\phi))q'(\phi)$, bounded by $\ell(\nrm{p_1}+\nrm{p_2})$. The mean value theorem
makes $f\circ q$ Lipschitz, hence absolutely continuous, so the fundamental theorem of calculus gives
$\abs{f(q(\theta))-f(p_1)}\le\int_0^\theta\abs{Df(q(\phi))q'(\phi)}\,\dd\phi$. Integrate over $(p_1,p_2)$
and exchange the integrals by Fubini. For each $\phi$ the map
$(p_1,p_2)\mapsto(q(\phi),\sin\phi\,p_1-\cos\phi\,p_2)$ preserves $\gamma\otimes\gamma$
(\cref{lem:ou-semigroup}(A)(g)) and sends the integrand to $\abs{Df(X)X'}$, so the right side becomes
$\theta\,\E\abs{Df(X)X'}$. Finally, for each $x$, $\int\abs{Df(x)w}\,\dd\gamma(w)\le\nrm{Df(x)}$: this is
clear if $Df(x)=0$, and otherwise $Df(x)=\nrm{Df(x)}\ip{e_x}\cdot$ with $\nrm{e_x}=1$ (Riesz) and
$\int\abs{\ip{e_x}w}\,\dd\gamma(w)\le\frac12\int(\ip{e_x}w^2+1)\,\dd\gamma(w)=1$; so
$\E\abs{Df(X)X'}\le\ell$ by Fubini.
\end{proof}

\subsection{Orthants and half-spaces}\label{sec:ou}

This subsection collects the formulas for the orthant probabilities of a jointly Gaussian pair of
standard normal variables and for the noise stability of half-spaces. They are standard facts on the
bivariate normal distribution~\cite{Plackett1954}. Throughout, $n\in\N$ and $\gamma=\gamma_n$.

\begin{definition}\label{def:orthant}
For $\rho,x,y\in\R$ put
\[
\pdf\rho(x,y)=\frac{\exp\bigl(-(x^2-2\rho xy+y^2)/(2(1-\rho^2))\bigr)}{2\pi\sqrt{1-\rho^2}},\qquad
\Pup(\rho,x,y)=\int_{(x,\infty)}\varphi(t)\Bigl(1-\Phi\Bigl(\frac{y-\rho t}{\sqrt{1-\rho^2}}\Bigr)\Bigr)\dd t,
\]
\[
\Jlo\rho(x,y)=\int\ind{(-\infty,x]}(g)\Bigl(1-\Phibar\Bigl(\frac{y-\rho g}{\sqrt{1-\rho^2}}\Bigr)\Bigr)
\dd\gamma_1(g).
\]
For $\abs\rho<1$ we call $\pdf\rho$ the bivariate normal density, $\Pup(\rho,\cdot,\cdot)$ the upper
orthant probability and $\Jlo\rho$ the lower orthant probability of a jointly Gaussian pair of standard
normal variables with correlation $\rho$.
\end{definition}

For $\rho,y,t\in\R$ we
write
\[
\psi_{\rho,y}(t)=\varphi(t)\Bigl(1-\Phi\Bigl(\frac{y-\rho t}{\sqrt{1-\rho^2}}\Bigr)\Bigr),
\qquad\text{so that}\qquad \Pup(\rho,x,y)=\int_{(x,\infty)}\psi_{\rho,y}(t)\,\dd t .
\]

\begin{proposition}\label{prop:plackett}
\begin{enumerate}[label=(\Alph*)]
\item
\begin{enumerate}[label=(\roman*)]
\item (The density.) For $\rho\in(-1,1)$ and $x,y,z\in\R$: $\pdf\rho(x,y)>0$,
$\pdf\rho(x,y)\le1/(2\pi\sqrt{1-\rho^2})$ and
$\pdf\rho(z,z)=e^{-z^2/(1+\rho)}/(2\pi\sqrt{1-\rho^2})$. For all $\rho,x,y\in\R$:
$\pdf\rho(x,y)=\pdf\rho(y,x)$, $\pdf\rho(-x,-y)=\pdf\rho(x,y)$ and $\pdf\rho(x,-x)=\pdf{-\rho}(x,x)$.
For all $r,z\in\R$, $e^{-z^2/(1+r)}/(2\pi\sqrt{1-r^2})$ is unchanged when $z$ is replaced by $-z$.
For $x,y\in\R$ the function $a\mapsto\pdf a(x,y)$ is continuous on $(-1,1)$, and the map
$(\rho,x,y)\mapsto\pdf\rho(x,y)$ is continuous at every point with $\rho\in(-1,1)$.
\item (Completing the square.) For $a\in(-1,1)$ and $t,y,x\in\R$,
\[
\varphi(t)\,\varphi\Bigl(\frac{y-at}{\sqrt{1-a^2}}\Bigr)=\frac{e^{-y^2/2}}{2\pi}\exp\Bigl(-\frac{(t-ay)^2}{2(1-a^2)}\Bigr),
\qquad
\varphi(x)\,\varphi\Bigl(\frac{y-ax}{\sqrt{1-a^2}}\Bigr)=\sqrt{1-a^2}\,\pdf a(x,y).
\]
\item (The integrand.) For all $\rho,y,t\in\R$: $\psi_{\rho,y}$ is continuous and Lebesgue integrable
on $\R$, and $\abs{\psi_{\rho,y}(t)}\le\varphi(t)$. For every $c\in\R$, $t\mapsto\varphi(t)(\abs t+c)$
is Lebesgue integrable on $\R$. For $a\in(-1,1)$ and $t,y\in\R$, the functions
$a\mapsto(y-at)/\sqrt{1-a^2}$ and $a\mapsto1-\Phi((y-at)/\sqrt{1-a^2})$ have at $a$ the derivatives
\[
\frac{ay-t}{(1-a^2)\sqrt{1-a^2}}\qquad\text{and}\qquad
-\varphi\Bigl(\frac{y-at}{\sqrt{1-a^2}}\Bigr)\frac{ay-t}{(1-a^2)\sqrt{1-a^2}} .
\]
If $a\in(-1,1)$, $x,y\in\R$, and the function
$t\mapsto-\varphi(t)\varphi\bigl(\frac{y-at}{\sqrt{1-a^2}}\bigr)\frac{ay-t}{(1-a^2)\sqrt{1-a^2}}$ is
Lebesgue integrable on $(x,\infty)$, then its integral over $(x,\infty)$ equals $\pdf a(x,y)$.
\item (Plackett's identity.) For all $\rho,x,y\in\R$, $0\le\Pup(\rho,x,y)\le1$, and
$\Pup(0,x,y)=(1-\Phi(x))(1-\Phi(y))$. For $\rho\in(-1,1)$ and $x,y\in\R$, the function
$a\mapsto\Pup(a,x,y)$ has derivative $\pdf\rho(x,y)$ at $a=\rho$, and
\[
\Pup(\rho,x,y)=(1-\Phi(x))(1-\Phi(y))+\int_0^\rho\pdf a(x,y)\,\dd a .
\]
\item (Symmetries.) For $\rho\in(-1,1)$ and $x,y,b\in\R$: $\Pup(\rho,x,y)=\Pup(\rho,y,x)$,
$\Pup(\rho,b,b)=\HS\rho{1-\Phi(b)}$, and $1-\Phi(b)-\Pup(\rho,b,-b)=\Pup(-\rho,b,b)$.
\item (Derivatives in $x$ and $y$.) For all $\rho,x,y\in\R$, the function $x\mapsto\Pup(\rho,x,y)$ has
derivative $-\psi_{\rho,y}(x)$ at $x$. For $\rho\in(-1,1)$ and $x,y\in\R$, the function
$y\mapsto\Pup(\rho,x,y)$ has derivative $-\psi_{\rho,x}(y)$ at $y$, the map
$(z_1,z_2)\mapsto\Pup(\rho,z_1,z_2)$ is continuous on $\R^2$ and strictly differentiable at every
$(z_1,z_2)$ with derivative $(v_1,v_2)\mapsto-\psi_{\rho,z_2}(z_1)v_1-\psi_{\rho,z_1}(z_2)v_2$.
\item (Joint differentiability.) Let $p=(\rho,x,y)\in\R^3$ with $\rho\in(-1,1)$. The maps
$(\rho,x,y)\mapsto-\psi_{\rho,y}(x)$ and $(\rho,x,y)\mapsto-\psi_{\rho,x}(y)$ are continuous at $p$;
the map $(\rho,x,y)\mapsto\Pup(\rho,x,y)$ is continuous at $p$ and strictly differentiable at $p$
with derivative
\[
(\delta_\rho,\delta_x,\delta_y)\mapsto\pdf\rho(x,y)\,\delta_\rho-\psi_{\rho,y}(x)\,\delta_x-\psi_{\rho,x}(y)\,\delta_y .
\]
\item (Chain rule.) Let $\alpha,\kappa,\mu\colon\R\to\R$ have derivatives $\alpha',\kappa',\mu'$ at
$t$, and let $\alpha(t)\in(-1,1)$. Then $s\mapsto\Pup(\alpha(s),\kappa(s),\mu(s))$ has at $t$ the
derivative
\[
\pdf{\alpha(t)}(\kappa(t),\mu(t))\,\alpha'-\psi_{\alpha(t),\mu(t)}(\kappa(t))\,\kappa'
-\psi_{\alpha(t),\kappa(t)}(\mu(t))\,\mu' .
\]
\end{enumerate}
\item
Let $\rho,x,y\in\R$.
\begin{enumerate}[label=(\roman*)]
\item The function $((x,y),g)\mapsto\ind{(-\infty,x]}(g)\bigl(1-\Phibar((y-\rho g)/\sqrt{1-\rho^2})\bigr)$
on $(\R\times\R)\times\R$ and the function $(x,y)\mapsto\Jlo\rho(x,y)$ on $\R^2$ are measurable.
\item $0\le\Jlo\rho(x,y)\le1-\Phibar(x)$ and $\Jlo\rho(x,y)\le1$.
\item If $\rho^2<1$, then $\Jlo\rho(x,y)\le1-\Phibar(y)$,
\[
1-\Jlo\rho(x,y)=\Phibar(x)+\Phibar(y)-\int\ind{(x,\infty)}(g)\,\Phibar\Bigl(\frac{y-\rho g}{\sqrt{1-\rho^2}}\Bigr)\dd\gamma_1(g),
\]
and $1-\Jlo\rho(x,y)\le\Phibar(x)+\Phibar(y)$.
\item If $-1<\rho<1$, then
$\Phibar(x)+\Phibar(y)-\Phibar\bigl((x+y)/\sqrt{2+2\rho}\bigr)\le1-\Jlo\rho(x,y)$.
\item If $\rho^2<1$, then
\[
\begin{aligned}
\Jlo\rho(x,y)&=\int\!\!\int\ind{(-\infty,x]}(g)\,\ind{(-\infty,y]}\bigl(\rho g+\sqrt{1-\rho^2}\,h\bigr)\dd\gamma_1(h)\,\dd\gamma_1(g)\\
&=\int\!\!\int\ind{(-\infty,x)}(g)\,\ind{(-\infty,y)}\bigl(\rho g+\sqrt{1-\rho^2}\,h\bigr)\dd\gamma_1(h)\,\dd\gamma_1(g).
\end{aligned}
\]
\end{enumerate}
\item
Let $u\in\R^n$ with $\nrm u=1$, $b\in\R$ and $\rho\in(-1,1)$. Then
\[
\Stab\rho{\hs ub}=\Pup(\rho,b,b)\qquad\text{and}\qquad \Stab\rho{\hs ub}=\HS\rho{\gamma(\hs ub)} .
\]
\item
Let $u\in\R^n$ and $b\in\R$. Then $\hs ub$ is measurable. If $\nrm u=1$, then
$\gamma(\hs ub)=1-\Phi(b)$, and if moreover $s\in(-1,1)$, then for every $x\in\R^n$
\[
\T s\ind{\hs ub}(x)=\Phi\Bigl(\frac{s\ip ux-b}{\sqrt{1-s^2}}\Bigr).
\]
\item
Let $a,q\in\R$.
\begin{enumerate}[label=(\alph*)]
\item If $q\le0$, then $\HS aq=0$; if $q\ge1$, then $\HS aq=1$.
\item If $q\in[0,1]$, then $\HS0q=q^2$.
\item If $a\in(-1,1)$ and $q\in(0,1)$, then $\HS a\cdot$ has at $q$ the derivative
$2\Phi\bigl(\tfrac{\sqrt{1-a^2}}{1+a}\Phiinv(q)\bigr)$.
\item If $a\in(-1,1)$, then $\HS a\cdot$ is continuous on $\R$.
\end{enumerate}
\end{enumerate}
\end{proposition}

\subsection{The Gaussian spectral gap}\label{sec:gap}

For centred square-integrable functions the Ornstein--Uhlenbeck semigroup satisfies the spectral-gap
bound below, a standard fact; we state it in the correlation form used coordinatewise in
\cref{prop:quadratic-loss}. Its Lean proof treats first bounded $f$ and $\rho\in[0,1]$, by an
iteration of the Cauchy--Schwarz inequality along $\rho,\rho^2,\rho^4,\dots$ combined with the
gradient bound of \cref{lem:ou-semigroup}(F), then negative $\rho$, by factoring $\T{-r}$ through
$\T{\sqrt r}$, and finally square integrable $f$, by truncation. Throughout, $n\in\N$ and
$\gamma=\gamma_n$.

\begin{theorem}\label{thm:spectral-gap}
Let $f\colon\R^n\to\R$ be measurable.
\begin{enumerate}[label=(\roman*)]
\item If $f^2$ is $\gamma$-integrable, $\int f\,\dd\gamma=0$ and $\rho\in[-1,1]$, then
$\E\bigl[f(X)f(Y_\rho)\bigr]\le\abs\rho\int f^2\,\dd\gamma$.
\item If $f^2$ is $\gamma$-integrable, $m=\int f\,\dd\gamma$ and $\rho\in[-1,1]$, then
$\E\bigl[f(X)f(Y_\rho)\bigr]\le m^2+\abs\rho\bigl(\int f^2\,\dd\gamma-m^2\bigr)$.
\end{enumerate}
\end{theorem}

\subsection{Borell's inequality at nonpositive correlation}\label{sec:borell}

This subsection gives Borell's inequality in the form needed later: a lower bound for the noise
stability of one set at nonpositive correlation, and the resulting lower bound
$k\,\Stab\rho{\hs ub}\le\sum_i\Stab\rho{A_i}$ for every partition into $k$ cells
(\cref{thm:borell-neg}). The noise stability of half-spaces is the function $\HS\rho\cdot$ of
\cref{def:hs}, evaluated at the measure (\cref{prop:plackett}(C)). Part (A) is reduced by a
reflection to Borell's inequality for two sets at positive correlation~\cite{Borell1985}, a standard
fact, whose Lean proof follows a variant of the semigroup interpolation of Mossel and
Neeman~\cite{MosselNeeman2015}; part (B) follows from (A), the convexity of $\HS\rho\cdot$ and Jensen's
inequality. Both parts are used in the proof of \cref{thm:a-implies-lower}. Throughout, $n\in\N$ and
$\gamma=\gamma_n$.

\begin{theorem}\label{thm:borell-neg}
\leavevmode
\begin{enumerate}[label=(\Alph*)]
\item Let $A\subseteq\R^n$ be measurable and $\rho\in(-1,0]$. Then $\HS\rho{\gamma(A)}\le\Stab\rho A$.
\item
\begin{enumerate}[label=(\roman*)]
\item For $a\in(-1,1)$, the function $\HS a\cdot$ is convex on $[0,1]$.
\item Let $\rho\in\R$ with $-1<\rho\le0$, let $d,k\in\N$, let $(A_i)_{i<k}$ be a partition of $\R^d$, and let
$u\in\R^d$ with $\nrm u=1$ and $b\in\R$ with $\gamma_d(\hs ub)=1/k$. Then
$k\,\Stab\rho{\hs ub}\le\sum_i\Stab\rho{A_i}$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(A) Put $p=\gamma(A)\in[0,1]$. If $\rho=0$, then $\Stab0A=p^2$ (\cref{lem:ou-semigroup}(A)(k)) and $\HS0p=p^2$
(\cref{prop:plackett}(E)(b)). Otherwise $\rho=-r$ with $r\in(0,1)$, and
$\Stab{-r}A=\int\ind A\,\T r\ind{-A}\,\dd\gamma$ (\cref{lem:ou-semigroup}(D)(vii)), where $-A=\{x:-x\in A\}$
is measurable. If $p=0$, then $\HS\rho0=0$ (\cref{prop:plackett}(E)(a)), while the integrand
$\ind A\T r\ind{-A}$ is nonnegative because $\T r\ind{-A}$ takes values in $[0,1]$
(\cref{lem:ou-semigroup}). Let now $p>0$ and $C=\R^n\setminus(-A)$. Then $\ind{-A}=1-\ind C$, and
linearity of $\T r$ together with $\T r1=1$ (\cref{lem:ou-semigroup}) gives $\T r\ind{-A}=1-\T r\ind C$,
so that
\[
\Stab\rho A=p-\int\ind A\,\T r\ind C\,\dd\gamma .
\]
Since $\gamma$ is invariant under $x\mapsto-x$, $\gamma(-A)=\gamma(A)$ and $\gamma(C)=1-p$. If $p=1$,
then $\ind C=0$ almost everywhere and $\T r\ind C=\T r0=0$ everywhere (\cref{lem:ou-semigroup}); hence
$\Stab\rho A=1=\HS\rho1$ (\cref{prop:plackett}(E)(a)).

Let finally $p\in(0,1)$, so that $\gamma(C)\in(0,1)$. By Borell's inequality for two sets~\cite{Borell1985},
$\int\ind{A'}\,\T r\ind{D}\,\dd\gamma\le\Pup\bigl(r,-\Phiinv(\gamma(A')),-\Phiinv(\gamma(D))\bigr)$
for all measurable $A',D\subseteq\R^n$ with $\gamma(A'),\gamma(D)\in(0,1)$ and every $r\in(0,1)$. With
$A'=A$ and $D=C$ this gives
$\int\ind A\T r\ind C\,\dd\gamma\le\Pup(r,-\Phiinv(p),-\Phiinv(1-p))$. Put $\beta=-\Phiinv(p)$; since
$\Phiinv(1-p)=-\Phiinv(p)$ (\cref{lem:phi}(E)(b)), the right-hand side is $\Pup(r,\beta,-\beta)$, and
$1-\Phi(\beta)=\Phi(\Phiinv(p))=p$. By \cref{prop:plackett}(A)(v),
$1-\Phi(\beta)-\Pup(r,\beta,-\beta)=\Pup(-r,\beta,\beta)$ and
$\Pup(-r,\beta,\beta)=\HS{-r}{1-\Phi(\beta)}=\HS\rho p$. Therefore
$\Stab\rho A\ge p-\Pup(r,\beta,-\beta)=\HS\rho p$.

(B)(i) By \cref{prop:plackett}(E)(c),(d), $\HS a\cdot$ is continuous on $[0,1]$ and differentiable at
every $q\in(0,1)$ with derivative $2\Phi\bigl(\sqrt{1-a^2}\,(1+a)^{-1}\Phiinv(q)\bigr)$. Since $\Phiinv$ is
increasing on $(0,1)$ (\cref{lem:phi}(E)(b)), $\sqrt{1-a^2}/(1+a)\ge0$ and $\Phi$ is increasing, this
derivative is nondecreasing on $(0,1)$, and a continuous function on $[0,1]$ whose derivative on $(0,1)$ is
nondecreasing is convex.

(B)(ii) If $k=0$, both sides are $0$. Let $k\ge1$. As $\rho\in(-1,1)$, \cref{prop:plackett}(C) gives
$\Stab\rho{\hs ub}=\HS\rho{\gamma_d(\hs ub)}=\HS\rho{1/k}$. The sets $A_i$ are measurable, pairwise
disjoint and cover $\R^d$, so $\sum_i\gamma_d(A_i)=1$, and every $\gamma_d(A_i)$ lies in $[0,1]$.
Jensen's inequality for the convex function $\HS\rho\cdot$ of (B)(i), with the weights $1/k$ at the points
$\gamma_d(A_i)$, gives
\[
\HS\rho{1/k}=\HS\rho{\textstyle\sum_ik^{-1}\gamma_d(A_i)}\le\frac1k\sum_i\HS\rho{\gamma_d(A_i)} .
\]
Multiplying by $k$ and applying (A) to each $A_i$ yields
$k\,\Stab\rho{\hs ub}\le\sum_i\HS\rho{\gamma_d(A_i)}\le\sum_i\Stab\rho{A_i}$.
\end{proof}

\section{Transport and localisation}\label{sec:transport}\label{sec:band}

This part of the section gives a lower bound for $\Stab\rho A$ at negative correlation in terms of
$\gamma(A)$ and the barycentre of $A$ (\cref{thm:crude-transport}); it is the first step of the proof
of \cref{thm:band}. It combines the transport inequality of Talagrand for bounded densities with
respect to the standard Gaussian measure (\cref{thm:talagrand}) with a comparison, through the Mehler
kernel, of the noise stability of a set with that of its image under a transport map
(\cref{prop:quadratic-loss}).

\subsection{Talagrand's inequality}\label{sec:transport-quantile}\label{sec:transport-line}\label{sec:transport-space}

For a measure $\mu$ and a measurable $f\ge0$ we write $f\mu$ for the measure with density $f$ with
respect to $\mu$.

\begin{definition}\label{def:bounded-density}
Let $X$ be a measurable space and $\mu$ a measure on $X$. A function $f\colon X\to\R$ is a
\emph{bounded probability density} for $\mu$ if $f$ is measurable, $f(z)\ge0$ for all $z$, there is
$C\in\R$ with $f(z)\le C$ for all $z$, and $\int f\,\dd\mu=1$.
\end{definition}

Part (ii) of the next theorem is the transport inequality of Talagrand~\cite{Talagrand1996} for bounded
densities, a standard fact. Its
Lean proof is the Knothe--Rosenblatt construction: on the line the transport map is the monotone
rearrangement $g\mapsto\quant\nu(\Phi(g))$, where $\quant\nu$ is the quantile function of the target
measure $\nu$, and on $\R^m$ the map is built one coordinate at a time, the conditional densities of
the later coordinates being transported measurably in the earlier ones; an orthonormal basis carries
the inequality from $\R^m$ to $E$.

\begin{theorem}\label{thm:talagrand}
\begin{enumerate}[label=(\roman*)]
\item Let $\mu$ be a finite measure on a measurable space $X$ and $f$ a bounded probability density for
$\mu$. Then $f$ and $z\mapsto f(z)\log f(z)$ are $\mu$-integrable, and $f\mu$ is a probability measure.
If $\mu$ is a probability measure, then $\int f\log f\,\dd\mu\ge0$.
\item Let $E$ be a finite-dimensional real inner product space with its Borel $\sigma$-algebra and $f$ a
bounded probability density for $\gamma_E$. Then there is a measurable $R\colon E\to E$ such that the image
of $\gamma_E$ under $R$ is $f\gamma_E$, the function $z\mapsto\nrm{R(z)-z}^2$ is $\gamma_E$-integrable, and
\[
\int\nrm{R(z)-z}^2\,\dd\gamma_E(z)\le2\int f\log f\,\dd\gamma_E .
\]
\end{enumerate}
\end{theorem}

\subsection{The Mehler comparison}\label{sec:transport-mehler}

For $\rho\in(-1,1)$ the pair $(X,Y_\rho)$ has the density $\Mk\rho$ with respect to $\gamma\otimes\gamma$,
and $\Mk\rho(a,b)$ depends on $(a,b)$ through $\Qf\rho(a,b)$ only, up to a constant factor. This turns a
transport map $T$ from a set $B$ to a set $A$ into a comparison between $\Stab\rho B$ and $\Stab\rho A$
(part (B)(vii) below), whose loss is controlled by part (A)(iii). Throughout, $n\in\N$, $\gamma=\gamma_n$,
and for a measurable $C\subseteq\R^n$, $\gamma|_C$ is the restriction of $\gamma$ to $C$.

\begin{proposition}\label{prop:quadratic-loss}
\leavevmode
\begin{enumerate}[label=(\Alph*)]
\item
\begin{enumerate}[label=(\roman*)]
\item For $\rho\in\R$ and $x,y,s,t\in\R^n$,
\[
\Qf\rho(x+s,y+t)-\Qf\rho(x,y)=\rho^2\bigl(2\ip xs+\nrm s^2\bigr)+\rho^2\bigl(2\ip yt+\nrm t^2\bigr)
-2\rho\bigl(\ip xt+\ip sy+\ip st\bigr).
\]
\item Let $\rho\in(-1,0)$ and let $S\colon\R^n\to\R^n$ be measurable with $\nrm S^2$
$\gamma$-integrable. Put $N=\int\nrm{S(z)}^2\,\dd\gamma(z)$ and $V=\sum_{i<n}\bigl(\int S(z)_i\,\dd\gamma(z)\bigr)^2$.
Then $\Qf\rho(X,Y_\rho)-\Qf\rho\bigl(X+S(X),Y_\rho+S(Y_\rho)\bigr)$ is $\gamma\otimes\gamma$-integrable and
\[
-4\rho^2N-2\abs\rho(1-\abs\rho)V\le\E\Bigl[\Qf\rho(X,Y_\rho)-\Qf\rho\bigl(X+S(X),Y_\rho+S(Y_\rho)\bigr)\Bigr].
\]
\item Let $\rho\in(-1,0)$ and let $R\colon\R^n\to\R^n$ be measurable with $z\mapsto\nrm{R(z)-z}^2$
$\gamma$-integrable. Then $\Qf\rho(X,Y_\rho)-\Qf\rho(R(X),R(Y_\rho))$ is $\gamma\otimes\gamma$-integrable and
\[
-4\rho^2\int\nrm{R(z)-z}^2\,\dd\gamma(z)-2\abs\rho(1-\abs\rho)\sum_{i<n}\Bigl(\int\bigl(R(z)-z\bigr)_i\,\dd\gamma(z)\Bigr)^2
\le\E\Bigl[\Qf\rho(X,Y_\rho)-\Qf\rho\bigl(R(X),R(Y_\rho)\bigr)\Bigr].
\]
\end{enumerate}
\item
\begin{enumerate}[label=(\roman*)]
\item For all $s\in\R$ and $x,z\in\R^n$, $\Mk s(x,z)=\Mk s(z,x)$; for every $\rho\in\R$ the map
$(x,z)\mapsto\Mk\rho(x,z)$ is measurable.
\item Let $\rho\in(-1,1)$. For all $x,z,a,b\in\R^n$,
\[
\Mk\rho(a,b)=\Mk\rho(x,z)\exp\Bigl(\frac{\Qf\rho(x,z)-\Qf\rho(a,b)}{2(1-\rho^2)}\Bigr).
\]
\item Let $\rho\in(-1,1)$. For every $x$, $z\mapsto\Mk\rho(x,z)$ is $\gamma$-integrable, and
$(x,z)\mapsto\Mk\rho(x,z)$ is $\gamma\otimes\gamma$-integrable.
\item Let $\rho\in(-1,1)$. The image of $\gamma\otimes\gamma$ under $(x,w)\mapsto(x,\rho x+\sqrt{1-\rho^2}\,w)$,
that is, the law of $(X,Y_\rho)$, is the measure with density $\Mk\rho$ with respect to $\gamma\otimes\gamma$.
\item Let $\rho\in(-1,1)$ and $G\colon\R^n\times\R^n\to\R$ measurable. Then $G(X,Y_\rho)$ is
$\gamma\otimes\gamma$-integrable if and only if $G\Mk\rho$ is, and
\[
\E\,G(X,Y_\rho)=\int G(q)\Mk\rho(q)\,\dd(\gamma\otimes\gamma)(q),\qquad \E\,G(Y_\rho,X)=\E\,G(X,Y_\rho).
\]
\item Let $\rho\in(-1,1)$ and $C\subseteq\R^n$ measurable. Then $\Stab\rho C$ equals the integral in
$[0,\infty]$ of $\Mk\rho$ with respect to $\gamma|_C\otimes\gamma|_C$; moreover $\Mk\rho$ is
$\gamma|_C\otimes\gamma|_C$-integrable and $\int\Mk\rho\,\dd(\gamma|_C\otimes\gamma|_C)=\Stab\rho C$.
\item Let $\rho\in(-1,1)$, let $A,B\subseteq\R^n$ be measurable, $T\colon\R^n\to\R^n$ measurable and
$\kappa\in[0,\infty)$ such that the image of $\gamma|_B$ under $T$ is $\kappa\,\gamma|_A$. Put
\[
g(q)=\Qf\rho(q_1,q_2)-\Qf\rho(T q_1,T q_2)\quad(q=(q_1,q_2)\in\R^n\times\R^n),\qquad
I=\E\bigl[\ind{B\times B}(X,Y_\rho)\,g(X,Y_\rho)\bigr],
\]
and assume that $\ind{B\times B}(X,Y_\rho)g(X,Y_\rho)$ is $\gamma\otimes\gamma$-integrable and
$\Stab\rho B>0$. Then
\[
\Stab\rho B\cdot\exp\Bigl(\frac{I}{2(1-\rho^2)\,\Stab\rho B}\Bigr)\le\kappa^2\,\Stab\rho A .
\]
\end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
We prove (B) first. Write $\sigma=\sqrt{1-\rho^2}$ and $k=2(1-\rho^2)$.

(B)(i) The formula of \cref{def:mehler} is symmetric in $(x,z)$, and it is built from continuous
functions of $(x,z)$.

(B)(ii) The exponent of $\Mk\rho(a,b)$ is
$(2\rho\ip ab-\rho^2(\nrm a^2+\nrm b^2))/k=-\Qf\rho(a,b)/k$, so
$\Mk\rho(a,b)=(\sigma^n)^{-1}e^{-\Qf\rho(a,b)/k}$, and the identity follows since $k\ne0$.

(B)(iii) By the Mehler formula (\cref{lem:ou-semigroup}(B)) with the constant function $1$,
$\int\Mk\rho(x,z)\,\dd\gamma(z)=\int1\,\dd\gamma=1\ne0$; a function whose Bochner integral is nonzero is
integrable. The second claim follows from (B)(iv): since $\Mk\rho>0$, the integral in $[0,\infty]$ of
$\Mk\rho$ against $\gamma\otimes\gamma$ is the total mass of the image of $\gamma\otimes\gamma$, which is $1$.

(B)(iv) Let $S\subseteq\R^n\times\R^n$ be measurable and $S_x=\{z:(x,z)\in S\}$. By Tonelli's theorem the
image measure of $S$ is $\int\gamma(\{w:\rho x+\sigma w\in S_x\})\,\dd\gamma(x)$. For fixed $x$, by the
Mehler formula applied to $\ind{S_x}$,
$\gamma(\{w:\rho x+\sigma w\in S_x\})=\int\ind{S_x}(z)\Mk\rho(x,z)\,\dd\gamma(z)$, a nonnegative
integrable function by (B)(iii). Integrating over $x$ and using Tonelli's theorem again gives
$\int_S\Mk\rho\,\dd(\gamma\otimes\gamma)$.

(B)(v) By (B)(iv), $G(X,Y_\rho)$ is integrable against $\gamma\otimes\gamma$ if and only if $G$ is
integrable against the measure with density $\Mk\rho$, that is, if and only if $G\Mk\rho$ is integrable
against $\gamma\otimes\gamma$ (the density is finite), and the integrals agree. For the second identity,
apply the first to $G\circ\mathrm{swap}$, $\mathrm{swap}(q_1,q_2)=(q_2,q_1)$; since $\gamma\otimes\gamma$ is
invariant under swap, $\E G(Y_\rho,X)=\int G(q)\Mk\rho(q_2,q_1)\,\dd(\gamma\otimes\gamma)(q)$, which by
(B)(i) is $\E G(X,Y_\rho)$.

(B)(vi) By \cref{lem:ou-semigroup}(E)(iv), $\Stab\rho C=\E\,\ind{C\times C}(X,Y_\rho)$. The integrand is
nonnegative and integrable, so this is the integral in $[0,\infty]$, which by (B)(iv) is
$\int\ind{C\times C}\Mk\rho\,\dd(\gamma\otimes\gamma)=\int\Mk\rho\,\dd(\gamma|_C\otimes\gamma|_C)$, using
$\gamma|_C\otimes\gamma|_C=(\gamma\otimes\gamma)|_{C\times C}$. Integrability follows from (B)(iii) by
restriction, and since $\Mk\rho>0$ and $\Stab\rho C\ge0$ (\cref{lem:ou-semigroup}(E)), the Bochner integral
equals $\Stab\rho C$.

(B)(vii) The function $g$ is measurable. By (B)(v) applied to $\ind{B\times B}g$, the function $g\Mk\rho$
is integrable against $\nu_B=\gamma|_B\otimes\gamma|_B=(\gamma\otimes\gamma)|_{B\times B}$ and
$\int g\Mk\rho\,\dd\nu_B=I$. By (B)(vi), $\int\Mk\rho\,\dd\nu_B=\Stab\rho B$ and
$\int\Mk\rho\,\dd\nu_A=\Stab\rho A$ with $\nu_A=\gamma|_A\otimes\gamma|_A$. The image of $\nu_B$ under
$T\times T$ is $\kappa^2\nu_A$, so $q\mapsto\Mk\rho(Tq_1,Tq_2)$ is $\nu_B$-integrable with integral
$\kappa^2\Stab\rho A$. Let $c=I/(k\,\Stab\rho B)$. By (B)(ii), $\Mk\rho(Tq_1,Tq_2)=\Mk\rho(q)e^{g(q)/k}$,
and the tangent line inequality $e^u\ge e^c(1+u-c)$ with $u=g(q)/k$ gives
\[
\Mk\rho(q)e^c\Bigl(1+\frac{g(q)}k-c\Bigr)\le\Mk\rho(Tq_1,Tq_2)\qquad\text{for every }q.
\]
The left-hand side is $\nu_B$-integrable with integral $\Stab\rho B\,e^c(1-c)+Ie^c/k=\Stab\rho B\,e^c$.
Integrating against $\nu_B$ gives $\Stab\rho B\,e^c\le\kappa^2\Stab\rho A$.

(A)(i) Expand $\nrm{x+s}^2=\nrm x^2+2\ip xs+\nrm s^2$, the same for $y+t$, and
$\ip{x+s}{y+t}=\ip xy+\ip xt+\ip sy+\ip st$ in \cref{def:mehler}.

(A)(ii) Write $Y=Y_\rho=\rho X+\sigma X'$ and $a=\int\ip x{S(x)}\,\dd\gamma(x)$, and consider
\[
\begin{gathered}
Z_1=\ip X{S(X)},\quad Z_2=\ip Y{S(Y)},\quad Z_3=\nrm{S(X)}^2,\quad Z_4=\nrm{S(Y)}^2,\\
Z_5=\ip{S(X)}Y,\quad Z_6=\ip X{S(Y)},\quad Z_7=\ip{S(X)}{S(Y)} .
\end{gathered}
\]
Since $X$, $X'$ and $Y$ have law $\gamma$ and $\nrm z^2$ is $\gamma$-integrable (\cref{lem:marginals}), the
functions $\nrm X^2$, $\nrm Y^2$, $\nrm{X'}^2$, $\nrm{S(X)}^2$ and $\nrm{S(Y)}^2$ are integrable, and an inner
product of two measurable vector functions with integrable squared norms is integrable; so
$Z_1,\dots,Z_7$ are integrable. Because $X$ and $Y$ have law $\gamma$, $\E Z_1=\E Z_2=a$ and
$\E Z_3=\E Z_4=N$. Since $X'$ is independent of $X$ with mean zero, $\E\ip{S(X)}{X'}=0$, and
$Z_5=\rho Z_1+\sigma\ip{S(X)}{X'}$ gives $\E Z_5=\rho a$. By (B)(v) applied to $G(q)=\ip{q_2}{S(q_1)}$,
$\E Z_6=\E\ip Y{S(X)}=\E Z_5=\rho a$. Finally $Z_7=\sum_{i<n}S(X)_iS(Y)_i$; each coordinate $S_i$ is
measurable with $S_i^2\le\nrm S^2$ integrable, so by \cref{thm:spectral-gap}(ii), with
$m_i=\int S_i\,\dd\gamma$,
\[
\E Z_7=\sum_{i<n}\E\,S_i(X)S_i(Y)\le\sum_{i<n}\Bigl(m_i^2+\abs\rho\Bigl(\int S_i^2\,\dd\gamma-m_i^2\Bigr)\Bigr)=V+\abs\rho(N-V).
\]
By (A)(i) with $x=X$, $y=Y$, $s=S(X)$, $t=S(Y)$,
\[
\Qf\rho(X,Y)-\Qf\rho\bigl(X+S(X),Y+S(Y)\bigr)=-2\rho^2Z_1-\rho^2Z_3-2\rho^2Z_2-\rho^2Z_4+2\rho Z_6+2\rho Z_5+2\rho Z_7 ,
\]
which is integrable with expectation $-2\rho^2N+2\rho\,\E Z_7$. Since $2\rho<0$ and $\abs\rho=-\rho$,
$2\rho\,\E Z_7\ge2\rho(V+\abs\rho(N-V))=-2\abs\rho V-2\rho^2N+2\rho^2V$, and the expectation is at least
$-4\rho^2N-2\abs\rho(1-\abs\rho)V$.

(A)(iii) Apply (A)(ii) to $S(z)=R(z)-z$, which is measurable; then $X+S(X)=R(X)$ and $Y+S(Y)=R(Y)$.
\end{proof}

\subsection{A lower bound for noise stability by transport}\label{sec:transport-bound}

\begin{theorem}\label{thm:crude-transport}
\begin{enumerate}[label=(\roman*)]
\item Let $A\subseteq\R^n$, let $T\colon\R^n\to\R^n$ be measurable and $c\in\R$, and suppose that the
image of $\gamma$ under $T$ is $c^+\gamma|_A$, where $c^+=\max\{c,0\}$. If $c\ge0$, $F$ is a real normed space and
$g\colon\R^n\to F$ is almost everywhere strongly measurable with respect to $T_\#\gamma$, then
$\int g(T(z))\,\dd\gamma(z)=c\int_Ag\,\dd\gamma$. If $g\colon\R^n\to\R$ is measurable and
$\gamma$-integrable, then $g\circ T$ is $\gamma$-integrable. The function $z\mapsto\nrm{T(z)-z}^2$ is
$\gamma$-integrable.
\item Let $\rho\in(-1,0)$, let $A\subseteq\R^n$ be measurable with $p=\gamma(A)>0$, and let
$T\colon\R^n\to\R^n$ be measurable with image of $\gamma$ under $T$ equal to $p^{-1}\gamma|_A$. Then
\[
p^2\exp\Bigl(\frac{\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho(T(X),T(Y_\rho))\bigr]}{2(1-\rho^2)}\Bigr)\le\Stab\rho A .
\]
\item Let $\rho\in(-1,0)$ and let $A\subseteq\R^n$ be measurable with $p=\gamma(A)>0$. Then
\[
p^2\exp\Bigl(-\frac{8\rho^2(-\log p)+2\abs\rho(1-\abs\rho)\nrm{p^{-1}\bary A}^2}{2(1-\rho^2)}\Bigr)\le\Stab\rho A ,
\]
where $\bary A=\int_Ay\,\dd\gamma(y)$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) By the change of variables for image measures, $\int g\circ T\,\dd\gamma=\int g\,\dd(T_\#\gamma)
=\int g\,\dd(c\,\gamma|_A)=c\int_Ag\,\dd\gamma$. If $g$ is $\gamma$-integrable, it is integrable against
$\gamma|_A$ and against $c^+\gamma|_A=T_\#\gamma$, so $g\circ T$ is $\gamma$-integrable. With
$g(y)=\nrm y^2$, which is $\gamma$-integrable (\cref{lem:marginals}), $\nrm{T(z)}^2$ is integrable, and
$\nrm{T(z)-z}^2\le2(\nrm{T(z)}^2+\nrm z^2)$.

(ii) By (i), $\nrm{T(z)-z}^2$ is integrable, so by \cref{prop:quadratic-loss}(A)(iii) the function
$\Qf\rho(X,Y_\rho)-\Qf\rho(T(X),T(Y_\rho))$ is integrable. Apply \cref{prop:quadratic-loss}(B)(vii) with
the measurable sets $A$ and $B=\R^n$, the map $T$ and $\kappa=p^{-1}$: then $\gamma|_B=\gamma$,
$\ind{B\times B}=1$, and $\Stab\rho{\R^n}=1>0$ (\cref{lem:ou-semigroup}(E)). It gives
$\exp\bigl(\E[\Qf\rho(X,Y_\rho)-\Qf\rho(T(X),T(Y_\rho))]/(2(1-\rho^2))\bigr)\le p^{-2}\Stab\rho A$;
multiply by $p^2$.

(iii) Let $f=p^{-1}\ind A$. It is a bounded probability density for $\gamma$: measurable,
$0\le f\le p^{-1}$, and $\int f\,\dd\gamma=p^{-1}p=1$. By \cref{thm:talagrand}(ii) there is a measurable
$R$ with $R_\#\gamma=f\gamma$, $\nrm{R(z)-z}^2$ integrable and
$\int\nrm{R(z)-z}^2\,\dd\gamma\le2\int f\log f\,\dd\gamma$. Here $f\gamma=p^{-1}\gamma|_A$, and
$f\log f=\ind A\,p^{-1}\log(p^{-1})$, so $\int f\log f\,\dd\gamma=-\log p$. Hence
$4\rho^2\int\nrm{R(z)-z}^2\,\dd\gamma\le8\rho^2(-\log p)$. The identity map is $\gamma$-integrable with
$\int z\,\dd\gamma(z)=0$, and $R$ is $\gamma$-integrable, since the identity is integrable against
$R_\#\gamma=p^{-1}\gamma|_A$; so $R-\mathrm{id}$ is integrable and, by (i) with $g=\mathrm{id}$,
\[
\int\bigl(R(z)-z\bigr)\dd\gamma(z)=\int R\,\dd\gamma=p^{-1}\int_Ay\,\dd\gamma(y)=p^{-1}\bary A .
\]
The sum of the squares of the coordinates of a vector integral is its squared norm, so
$\sum_{i<n}(\int(R(z)-z)_i\,\dd\gamma)^2=\nrm{p^{-1}\bary A}^2$. By
\cref{prop:quadratic-loss}(A)(iii),
\[
\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho(R(X),R(Y_\rho))\bigr]\ge-8\rho^2(-\log p)-2\abs\rho(1-\abs\rho)\nrm{p^{-1}\bary A}^2 .
\]
Divide by $2(1-\rho^2)>0$, apply the monotonicity of $\exp$, multiply by $p^2$, and use (ii) for $T=R$.
\end{proof}

\subsection{The barycentre and the mass below \texorpdfstring{$\theta b$}{theta b}}\label{sec:bandproof-barycentre}

This part of the section proves \cref{thm:band}. The symbols $\lambda,\lamb,\nu,\tau,\alpha$ denote the
constants of \cref{sec:defs-notation}, attached to the correlation $\rho\in(-1,0)$ of the statement
in which they occur. The argument has two steps. The first, a coarse localisation, compares the lower
bound of \cref{thm:crude-transport} with the upper bound for half-spaces of
\cref{cor:borell-loss}(B)(i); it shows that almost all of $A$ lies above $\theta b$ in the direction $u$
of its barycentre (\cref{lem:barycentre,prop:step-one}). The second applies to this part of $A$ a
triangular transport map: its component orthogonal to $u$ is the map of \cref{thm:talagrand} for the
density of the fibre masses, and along each fibre it is a one-dimensional quantile transport. The
entropy cost of the orthogonal component cancels against a gain in the direction $u$
(\cref{thm:fibre-estimate}), and the remaining terms put almost all of $A$ into the band
(\cref{sec:band-proof}). \Cref{thm:band} is used in the proof of \cref{thm:a-implies-lower}, for the
cells of moderate measure of a partition.

For a measurable map $T$ and a measure $\mu$, $T_\#\mu$ is the image measure, and $\mu|_A$ is the
restriction of $\mu$ to $A$. For $n\in\N$ we write $\gamma=\gamma_n$. For a measurable set
$A\subseteq E$ of a finite-dimensional real inner product space $E$, $\bary A=\int_Ay\,\dd\gamma_E(y)$
is the unnormalised barycentre of $A$; the barycentre in \cref{thm:crude-transport} is
$\gamma_E(A)^{-1}\bary A$.

The direction $u$ of \cref{thm:band} is the direction of the barycentre of $A$. The following lemma
collects the one-dimensional estimates used here and on the fibres in \cref{sec:bandproof-estimate}: an
entropy bound, a second-moment bound and a bound for first moments of sets.

\begin{lemma}\label{lem:entropy-moment}
Let $E$ be a finite-dimensional real inner product space with its Borel $\sigma$-algebra.
\begin{enumerate}[label=(\alph*)]
\item Let $b_0,\theta,t\in\R$ with $b_0\ge1$, $0<\theta\le1$ and $\theta b_0\le t$, and put
$G=\Phibar(t)$. Then
\[
b_0\bigl(\varphi(t)-Gb_0\bigr)\le-G\log\frac G{\Phibar(b_0)}+G\Bigl(\log\frac2\theta+\frac1\theta\Bigr).
\]
\item If $b>0$, then $\int\ind{(b,\infty)}(s)\,(s^2-b^2)\,\dd\gamma_1(s)\le2\Phibar(b)$.
\item If $B\subseteq E$ is measurable, $e\in E$ with $\nrm e=1$ and $t\in\R$, then
$\int_B\ip ex\,\dd\gamma_E(x)\le\varphi(t)+t\bigl(\gamma_E(B)-\Phibar(t)\bigr)$. If $B\subseteq\R$ is
measurable and $t\in\R$, then $\int_Bs\,\dd\gamma_1(s)\le\varphi(t)+t\bigl(\gamma_1(B)-\Phibar(t)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Here $b_0>0$ and $t\ge\theta b_0>0$, so $G>0$ and $\Phibar(b_0)>0$ (\cref{lem:thresholds}(a)). We
first show
\[
b_0(t-b_0)\le-\log\frac G{\Phibar(b_0)}+\log\frac2\theta .\tag{$*$}
\]
Note $\log(2/\theta)\ge0$. If $t\ge b_0$, then $G\le e^{-b_0(t-b_0)}\Phibar(b_0)$ by
\cref{lem:phi}(C)(a) with $x=b_0$, $y=t-b_0$; take logarithms. If $t<b_0$, then by
\cref{lem:phi}(B)(a),(b) and \cref{lem:phi}(A)(a),
\[
G\le\frac{\varphi(t)}t=\frac{\varphi(b_0)e^{(b_0^2-t^2)/2}}t
\le e^{(b_0^2-t^2)/2}\,\frac2\theta\,\frac{\varphi(b_0)}{1+b_0}\le e^{(b_0^2-t^2)/2}\,\frac2\theta\,\Phibar(b_0),
\]
where the middle step is $\theta(1+b_0)\le2t$, which holds since $\theta\le\theta b_0\le t$. Taking
logarithms, the right side of $(*)$ is at least $(t^2-b_0^2)/2$, and
$(t^2-b_0^2)/2-b_0(t-b_0)=(t-b_0)^2/2\ge0$. Now by \cref{lem:phi}(B)(c),
$\varphi(t)\le(t+t^{-1})G$, so
\[
b_0(\varphi(t)-Gb_0)\le b_0\bigl((t+t^{-1})G-Gb_0\bigr)=G\Bigl(b_0(t-b_0)+\frac{b_0}t\Bigr),
\]
and $b_0/t\le\theta^{-1}$ because $\theta b_0\le t$. Insert $(*)$.

(b) By \cref{lem:phi}(A)(a) the integral is $\int_{(b,\infty)}(s^2\varphi(s)-b^2\varphi(s))\,\dd s$. Since
$\int_{(b,\infty)}s^2\varphi(s)\,\dd s=b\varphi(b)+\Phibar(b)$ (integration by parts, $\varphi'(s)=-s\varphi(s)$)
and $\int_{(b,\infty)}\varphi=\Phibar(b)$ (\cref{lem:phi}(A)(c)), it equals
$b\varphi(b)+\Phibar(b)-b^2\Phibar(b)$. By \cref{lem:phi}(B)(c), $b\varphi(b)\le(b^2+1)\Phibar(b)$; so the
integral is at most $2\Phibar(b)$.

(c) Since $\ind B(x)(\ip ex-t)\le\max(\ip ex-t,0)$ and
$\int\max(\ip ew-t,0)\,\dd\gamma_E(w)=\varphi(t)-t(1-\Phi(t))$ (the law of $\ip e\cdot$ under $\gamma_E$
is $\gamma_1$, and $\int_{(t,\infty)}(s-t)\varphi(s)\,\dd s=\varphi(t)-t\Phibar(t)$), and
$1-\Phi(t)=\Phibar(t)$ (\cref{lem:phi}(A)(c)), integration gives
$\int_B\ip ex\,\dd\gamma_E-t\gamma_E(B)\le\varphi(t)-t\Phibar(t)$. The one-dimensional case is the same
argument with $s$ in place of $\ip ex$, the identity $s\mapsto s$ being $\gamma_1$-integrable.
\end{proof}

The next lemma bounds the barycentre in terms of the mass of $A$ below $\theta b$ in the direction $u$,
and the barycentre of the part of $A$ above a level in the orthogonal directions.

\begin{lemma}\label{lem:barycentre}
Let $E$ be a finite-dimensional real inner product space with its Borel $\sigma$-algebra, and let
$A\subseteq E$ be measurable.
\begin{enumerate}[label=(\roman*)]
\item Let $b>0$ and $\theta\in\R$ with $\Phibar(b)=\gamma_E(A)$, and let $u\in E$ with $\nrm u=1$ and
$\ip u{\bary A}=\nrm{\bary A}$. Then
\[
\nrm{\bary A}\le\bigl(b+b^{-1}\bigr)\gamma_E(A)-(1-\theta)b\,\gamma_E\bigl(A\cap\{y:\ip uy<\theta b\}\bigr).
\]
\item Let $u,v\in E$ with $\nrm v=1$ and $\ip v{\bary A}=0$, and let $c,t\in\R$ with $t\ge0$. Then
\[
\int_{A\cap\{y:c\le\ip uy\}}\ip vy\,\dd\gamma_E(y)\le\varphi(t)+t\,\gamma_E\bigl(A\cap\{y:\ip uy<c\}\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For every $c\in\R$ and $w\in E$, $A$ is the disjoint union of $A_{<c}=A\cap\{y:\ip uy<c\}$ and
$A_{\ge c}=A\cap\{y:c\le\ip uy\}$, so $\int_A\ip wy=\int_{A_{<c}}\ip wy+\int_{A_{\ge c}}\ip wy$ and
$\gamma_E(A_{\ge c})+\gamma_E(A_{<c})=\gamma_E(A)$. Since the identity of $E$ is
$\gamma_E$-integrable, $\ip w{\bary A}=\int_A\ip wy\,\dd\gamma_E(y)$.

(i) Take $c=\theta b$ and put $q=\gamma_E(A_{<c})$, so that $\gamma_E(A_{\ge c})=\Phibar(b)-q$. Then
$\nrm{\bary A}=\ip u{\bary A}=\int_{A_{<c}}\ip uy+\int_{A_{\ge c}}\ip uy$. On $A_{<c}$ the integrand is
below $\theta b$, so the first integral is at most $\theta b\,q$. \Cref{lem:entropy-moment}(c) at $t=b$
gives $\int_{A_{\ge c}}\ip uy\le\varphi(b)+b\bigl(\Phibar(b)-q-\Phibar(b)\bigr)=\varphi(b)-bq$, and
$\varphi(b)\le(b+b^{-1})\Phibar(b)$ by \cref{lem:phi}(B)(c). Hence
$\nrm{\bary A}\le\theta bq+(b+b^{-1})\Phibar(b)-bq$, which is the claim since $\Phibar(b)=\gamma_E(A)$.

(ii) Since $\int_A\ip vy=\ip v{\bary A}=0$,
$\int_{A_{\ge c}}\ip vy=-\int_{A_{<c}}\ip vy=\int_{A_{<c}}\ip{-v}y$. \Cref{lem:entropy-moment}(c) for the
unit vector $-v$ at $t$ gives
$\int_{A_{<c}}\ip{-v}y\le\varphi(t)+t\bigl(\gamma_E(A_{<c})-\Phibar(t)\bigr)\le\varphi(t)+t\gamma_E(A_{<c})$,
as $t\Phibar(t)\ge0$.
\end{proof}

\begin{proposition}\label{prop:step-one}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$, $\rho\in(-1,0)$ and $C\ge1$; let $A\subseteq\R^n$ be measurable, and let
$b,\theta\in\R$ with $b\ge1$, $0\le\theta\le1$ and $\Phibar(b)=\gamma(A)$; let $u\in\R^n$ with
$\nrm u=1$, $\ip u{\bary A}=\nrm{\bary A}$ and $\Stab\rho A\le C\,\Stab\rho{\hs ub}$. Put
$p=\gamma(A)$, $q=\gamma(A\cap\{y:\ip uy<\theta b\})$ and $y_0=(1-\theta)b\,(q/p)-b^{-1}$. If
$y_0\ge0$, then
\[
\nu\,b\,y_0\le\log(2C)+\tau\Bigl(\frac{\log(2\pi)}2+\log(1+b)\Bigr).
\]
\item Let $\rho\in(-1,0)$, $C\ge1$, $b\ge1$, $\theta<1$ and $x\in\R$, and suppose that
$0\le(1-\theta)bx-b^{-1}$ implies
\[
\nu\,b\bigl((1-\theta)bx-b^{-1}\bigr)\le\log(2C)+\tau\Bigl(\frac{\log(2\pi)}2+\log(1+b)\Bigr).
\]
Then, with
\[
\kappa_1=\frac{1+\bigl(\log(2C)+\tau\log(2\pi)/2\bigr)/\nu}{1-\theta},\qquad
\kappa_2=\frac\tau{\nu(1-\theta)},
\]
we have $b\,x\le(\kappa_1+\kappa_2\log(1+b))/b$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) We have $p>0$ since $\Phibar(b)>0$ (\cref{lem:thresholds}). Let $N=\nrm{\bary A}\ge0$.
By \cref{lem:barycentre}(i), $N\le(b+b^{-1})p-(1-\theta)bq$. By \cref{thm:crude-transport}(iii), in which
$\nrm{p^{-1}\bary A}=p^{-1}N$,
\[
p^2\exp\Bigl(-\frac{8\rho^2(-\log p)+2\abs\rho(1-\abs\rho)(p^{-1}N)^2}{2(1-\rho^2)}\Bigr)\le\Stab\rho A,
\]
and by \cref{cor:borell-loss}(B)(i), $\Stab\rho{\hs ub}\le2\Phibar(b)^2e^{\lambda b^2}=2p^2e^{\lambda b^2}$.
Dividing the first bound for $N$ by $p$ gives $p^{-1}N\le b-y_0$. Since $q\le p$, we have
$q/p\le1$ and $y_0\le(1-\theta)b-b^{-1}\le b$, as $\theta b\ge0$ and $b^{-1}>0$. Hence
$0\le p^{-1}N\le b-y_0$ and, using $y_0\ge0$ and $b-y_0\ge0$,
\[
(p^{-1}N)^2\le(b-y_0)^2=b^2-by_0-y_0(b-y_0)\le b^2-by_0 .
\]
Chaining the three bounds on $\Stab\rho A$ and dividing by $p^2>0$,
\[
\exp\Bigl(-\frac{8\rho^2(-\log p)+2(-\rho)(1+\rho)(p^{-1}N)^2}{2(1-\rho^2)}\Bigr)\le2Ce^{\lambda b^2},
\]
where $\abs\rho=-\rho$; taking logarithms, the left exponent is at most $\log(2C)+\lambda b^2$. By
\cref{lem:thresholds}, $-\log p=-\log\Phibar(b)\le b^2/2+\log(2\pi)/2+\log(1+b)$. Since
$8\rho^2\ge0$ and $2(-\rho)(1+\rho)\ge0$, the exponent is at least
\[
-\frac{8\rho^2\bigl(b^2/2+\log(2\pi)/2+\log(1+b)\bigr)+2(-\rho)(1+\rho)(b^2-by_0)}{2(1-\rho^2)}
=\lambda b^2+\nu\,by_0-\tau\Bigl(\frac{\log(2\pi)}2+\log(1+b)\Bigr).
\]
The identity holds because the coefficient of $b^2$ on the left is
$-(4\rho^2+2(-\rho)(1+\rho))/(2(1-\rho^2))=\rho/(1+\rho)=\lambda$, the coefficient of $by_0$ is
$2(-\rho)(1+\rho)/(2(1-\rho^2))=\nu$, and $8\rho^2/(2(1-\rho^2))=\tau$. Comparing with the upper bound
$\log(2C)+\lambda b^2$ gives (a).

(b) We have $\nu>0$, $1-\theta>0$ and $\tau\ge0$, and $\log(2C)$, $\log(2\pi)$ and $\log(1+b)$ are
nonnegative. We show
\[
(1-\theta)\nu\,b^2x\le\nu+\log(2C)+\tau\frac{\log(2\pi)}2+\tau\log(1+b).
\]
If $(1-\theta)bx-b^{-1}\ge0$, the hypothesis gives
$\nu\bigl((1-\theta)b^2x-1\bigr)\le\log(2C)+\tau(\log(2\pi)/2+\log(1+b))$, which is the claim.
Otherwise $(1-\theta)b^2x<1$, so $(1-\theta)\nu b^2x\le\nu$, and the remaining terms are
nonnegative. Since $(1-\theta)\nu\bigl(\kappa_1+\kappa_2\log(1+b)\bigr)=
\nu+\log(2C)+\tau\log(2\pi)/2+\tau\log(1+b)$, dividing by $(1-\theta)\nu>0$ gives
$bx\cdot b\le\kappa_1+\kappa_2\log(1+b)$, and dividing by $b>0$ gives (b).
\end{proof}

\subsection{Triangular transport along a fibre}\label{sec:bandproof-fibre}

\begin{proposition}\label{prop:fibre-transport}
Let $n\in\N$, let $u\in\R^n$ with $\nrm u=1$, let $A\subseteq\R^n$ be measurable with
$p=\gamma(A)>0$, and let $P\colon\R^n\to\orth u$ be measurable with $P(y)=y-\ip uy u$ for all
$y\in\R^n$. Then there are measurable maps $T\colon\R^n\to\R^n$ and $R\colon\orth u\to\orth u$ and a
function $x\colon\orth u\to\R$ such that
\begin{enumerate}[label=(\arabic*)]
\item $x(w)=\gamma_1\bigl(\{t\in\R:tu+w\in A\}\bigr)/p$ for every $w\in\orth u$;
\item $x$ is a bounded probability density for $\gamma_{\orth u}$ (\cref{def:bounded-density});
\item $T_\#\gamma=p^{-1}\,\gamma|_A$;
\item $T(y)-\ip u{T(y)}u=R(P(y))$ for every $y\in\R^n$;
\item the function $w\mapsto\nrm{R(w)-w}^2$ is $\gamma_{\orth u}$-integrable and
\[
\int\nrm{R(w)-w}^2\,\dd\gamma_{\orth u}(w)\le2\int x(w)\log x(w)\,\dd\gamma_{\orth u}(w).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Write $\iota(t,w)=tu+w$ for $t\in\R$ and $w\in\orth u$. By \cref{lem:marginals}(B), $\gamma$ is the
image of $\gamma_1\otimes\gamma_{\orth u}$ under $\iota$, so by Tonelli's theorem
\begin{equation*}\tag{$\ast$}
\gamma(S)=\int\gamma_1\bigl(\{t:tu+w\in S\}\bigr)\,\dd\gamma_{\orth u}(w)
\end{equation*}
for every measurable $S\subseteq\R^n$, where the integral is that of a function with values in
$[0,\infty]$. For $w\in\orth u$ let $F_w=\{t:tu+w\in A\}$, a measurable subset of $\R$, and
$m(w)=\gamma_1(F_w)\in[0,1]$. The function $m$ is measurable, as the measure of the sections of the
measurable set $\iota^{-1}(A)$, and ($\ast$) with $S=A$ gives
$\int m\,\dd\gamma_{\orth u}=p$. Put $x=m/p$. Then (1) holds, $x$ is measurable,
$0\le x\le p^{-1}$ because $m\le1$, and $\int x\,\dd\gamma_{\orth u}=1$; this is (2).

By \cref{thm:talagrand}(ii), applied on the space $\orth u$ to the density $x$, there is a measurable
$R\colon\orth u\to\orth u$ with $R_\#\gamma_{\orth u}=x\,\gamma_{\orth u}$ for which (5) holds.

Next we transport the fibres. For $w\in\orth u$ and $t\in\R$ let $f(w,t)=1$ if $m(w)=0$, and
$f(w,t)=m(w)^{-1}\ind{F_w}(t)$ if $m(w)\ne0$; $f$ is a measurable function on $\orth u\times\R$ with
values in $[0,\infty)$. Let $\kappa_w$ be the measure with density $f(w,\cdot)$ with respect to
$\gamma_1$. Since $f$ is jointly measurable, $\kappa$ is a kernel from $\orth u$ to $\R$: for every
measurable $G\subseteq\orth u\times\R$ the map $w\mapsto\kappa_w(\{s:(w,s)\in G\})$ is measurable.
If $m(w)=0$, then $\kappa_w=\gamma_1$. If $m(w)\ne0$, then
\begin{equation*}\tag{$\ast\ast$}
\kappa_w(B)=m(w)^{-1}\gamma_1(F_w\cap B)\qquad\text{for every measurable }B\subseteq\R,
\end{equation*}
and in particular $\kappa_w(\R)=m(w)^{-1}m(w)=1$. Thus every $\kappa_w$ is a probability measure. For
a probability measure $\mu$ on $\R$ and $v\in(0,1)$ let $\quant\mu(v)=\inf\{t\in\R:v\le\mu((-\infty,t])\}$
be its quantile function, and let $a(w,g)=\quant{\kappa_w}(\Phi(g))$ for $w\in\orth u$ and $g\in\R$
(recall $\Phi(g)\in(0,1)$). Then $a(w,g)\le t$ holds if and only if $\Phi(g)\le\kappa_w((-\infty,t])$,
by right continuity of $t\mapsto\kappa_w((-\infty,t])$. So the preimage of $(-\infty,t]$ under $a$ is
defined by an inequality between two measurable functions of $(w,g)$, and $a$ is measurable; and since
$\gamma_1(\{g:\Phi(g)\le c\})=c$ for $c\in[0,1]$, the image of $\gamma_1$ under $g\mapsto a(w,g)$ gives
every $(-\infty,t]$ the mass $\kappa_w((-\infty,t])$, so it is $\kappa_w$. Define
\[
T(y)=a\bigl(R(P(y)),\ip uy\bigr)\,u+R(P(y))\qquad(y\in\R^n).
\]
$T$ is measurable. Since $R(P(y))\in\orth u$ and $\nrm u=1$, $\ip u{T(y)}=a(R(P(y)),\ip uy)$, and (4)
follows. For $t\in\R$ and $w\in\orth u$ we have $P(tu+w)=w$ and $\ip u{tu+w}=t$
(\cref{lem:marginals}(B)), hence
\begin{equation*}\tag{$\dagger$}
T(tu+w)=a(R(w),t)\,u+R(w).
\end{equation*}

It remains to prove (3). Let $S\subseteq\R^n$ be measurable; for $w\in\orth u$ put
$S_w=\{s\in\R:su+w\in S\}$, a measurable set, and $\Psi(w)=\kappa_w(S_w)$, a measurable function of
$w$ by the kernel property. By ($\dagger$),
$\{t:T(tu+w)\in S\}=\{t:a(R(w),t)\in S_{R(w)}\}$, whose $\gamma_1$-measure is
$\kappa_{R(w)}(S_{R(w)})=\Psi(R(w))$. Hence, by ($\ast$) for $T^{-1}(S)$ and the
image law of $R$,
\[
\gamma\bigl(T^{-1}(S)\bigr)=\int\Psi(R(w))\,\dd\gamma_{\orth u}(w)=\int\Psi\,\dd\bigl(R_\#\gamma_{\orth u}\bigr)
=\int x(w)\Psi(w)\,\dd\gamma_{\orth u}(w).
\]
For each $w$ we have $x(w)\Psi(w)=p^{-1}\gamma_1(F_w\cap S_w)$. Indeed, if $m(w)=0$, then $x(w)=0$
and $\gamma_1(F_w\cap S_w)\le\gamma_1(F_w)=0$; if $m(w)\ne0$, then by ($\ast\ast$)
$x(w)\Psi(w)=(m(w)/p)\,m(w)^{-1}\gamma_1(F_w\cap S_w)$. Since
$F_w\cap S_w=\{t:tu+w\in S\cap A\}$, a second application of ($\ast$) gives
$\gamma(T^{-1}(S))=p^{-1}\gamma(S\cap A)$. As $S$ was arbitrary, $T_\#\gamma=p^{-1}\gamma|_A$.
\end{proof}

\subsection{The fibre estimate}\label{sec:bandproof-estimate}

The coarse localisation compares two bounds whose exponents agree at leading order, $\lambda b^2$, and
it leaves a slack of order $\log b$ (\cref{prop:step-one}(a)): it puts almost all of $A$ above $\theta b$.
A transport of $\gamma$ onto
$p^{-1}\gamma|_A$ pays the entropy $-\log p$, of order $b^2/2$, through the term $-4\rho^2N$ of
\cref{prop:quadratic-loss}(A)(ii), and this cost is what produces the slack. The triangular map of
\cref{prop:fibre-transport} pays entropy only for its component orthogonal to $u$, which moves the fibre
masses $x$: by \cref{prop:fibre-transport}(5) the loss is at least $-8\rho^2D$ with
$D=\int x\log x\,\dd\gamma_{\orth u}$. Its component along $u$ is not paid for by entropy;
\cref{lem:fibre-ingredients}(v) bounds its effect through the second moment $X_2$ of $\ip u\cdot$ on
$A$, with the coefficient $-2(\rho^2-\rho)/p$. On the fibres, which lie above $\theta b_0$,
\cref{lem:fibre-1d} gives $pD-Kp\le Y_2$, with $K=\log(2/\theta)+\theta^{-1}$, for the first moment $Y_2=\int_Ab_0(b_0-\ip uy)\,\dd\gamma(y)$,
and the pointwise bound of \cref{lem:fibre-ingredients}(i) gives
$X_2\le b_0^2p-\alpha Y_2-(1+\theta-\alpha)Lq+2p$. So $D$ enters twice, with the coefficients $-8\rho^2$
and $2(\rho^2-\rho)\alpha$, and these cancel since
\[
2(\rho^2-\rho)\alpha=8\rho^2
\]
by the definition $\alpha=-4\rho/(1-\rho)$. What remains in \cref{thm:fibre-estimate} is the
exponent $\lambda b_0^2$ of a half-space of measure $p$, a gain $\lamb(1+\theta-\alpha)L\,q/p$ from the
mass $q$ of $A$ more than $L/b_0$ below $b_0$, and losses that depend on $\theta$ and on the bound $M$ for
the orthogonal barycentre, but not on $b_0$ or $L$. The gain is nonnegative because $\alpha\le1+\theta$.

\begin{lemma}\label{lem:fibre-1d}
Let $b_0\ge1$ and $0<\theta\le1$, and let $B\subseteq\R$ be measurable with
$B\subseteq[\theta b_0,\infty)$. Then, with $m=\gamma_1(B)$,
\[
m\log\frac m{\Phibar(b_0)}-\Bigl(\log\frac2\theta+\theta^{-1}\Bigr)m\le\int_Bb_0(b_0-t)\,\dd\gamma_1(t).
\]
\end{lemma}

\begin{proof}
Since $t\mapsto t$ is $\gamma_1$-integrable, the right-hand side equals
$b_0\bigl(b_0m-\int_Bt\,\dd\gamma_1(t)\bigr)$. If $m=0$, then $B$ is a null set, so
$\int_Bt\,\dd\gamma_1=0$, and both sides vanish (recall $0\log0=0$). Let $m>0$. Since
$B\subseteq[\theta b_0,\infty)$, $m\le\gamma_1([\theta b_0,\infty))=\Phibar(\theta b_0)$
(\cref{lem:phi}), and $\Phibar(\theta b_0)\le\Phibar(0)=1/2$ because $\theta b_0\ge0$ and $\Phibar$ is
nonincreasing (\cref{lem:phi,lem:thresholds}). By \cref{lem:thresholds} there is $t_0$ with
$\Phibar(t_0)=m$, and $\Phibar(t_0)\le\Phibar(\theta b_0)$ gives $\theta b_0\le t_0$.
\Cref{lem:entropy-moment}(c) on $\R$ at $t=t_0$ gives
$\int_Bt\,\dd\gamma_1\le\varphi(t_0)+t_0(m-\Phibar(t_0))=\varphi(t_0)$, and
\cref{lem:entropy-moment}(a) at $t=t_0$, with $G=\Phibar(t_0)=m$, gives
\[
b_0\bigl(\varphi(t_0)-mb_0\bigr)\le-m\log\frac m{\Phibar(b_0)}+m\Bigl(\log\frac2\theta+\theta^{-1}\Bigr).
\]
Since $b_0\ge0$,
$b_0\bigl(b_0m-\int_Bt\,\dd\gamma_1\bigr)\ge b_0\bigl(b_0m-\varphi(t_0)\bigr)$, and the two
inequalities give the claim.
\end{proof}

\begin{lemma}\label{lem:fibre-ingredients}
Let $n\in\N$ and $u\in\R^n$, and put $\sigma_\rho=\sqrt{1-\rho^2}$ for $\rho\in\R$.
\begin{enumerate}[label=(\roman*)]
\item Let $\nrm u=1$, let $\rho,\theta,b_0,L\in\R$ with $\rho<0$, $b_0\ge1$, $L\ge0$ and
$\alpha\le1+\theta$, where $\alpha=-4\rho/(1-\rho)$, and let $A\subseteq\R^n$ be measurable with
$\Phibar(b_0)=\gamma(A)$ and $A\subseteq\{y:\theta b_0\le\ip uy\}$. Then
\[
\int_A\ip uy^2\,\dd\gamma(y)\le b_0^2\gamma(A)-\alpha\int_Ab_0(b_0-\ip uy)\,\dd\gamma(y)
-(1+\theta-\alpha)L\,\gamma\bigl(A\cap\{y:\ip uy<b_0-L/b_0\}\bigr)+2\gamma(A).
\]
\item Let $\nrm u=1$, let $b_0\ge1$ and $0<\theta\le1$, let $A\subseteq\R^n$ be measurable with
$\Phibar(b_0)=\gamma(A)$ and $A\subseteq\{y:\theta b_0\le\ip uy\}$, and let $x\colon\orth u\to\R$
satisfy $x(w)=\gamma_1(\{t:tu+w\in A\})/\gamma(A)$ for every $w\in\orth u$ and be a bounded
probability density for $\gamma_{\orth u}$. Then
\[
\gamma(A)\int x\log x\,\dd\gamma_{\orth u}-\Bigl(\log\frac2\theta+\theta^{-1}\Bigr)\gamma(A)
\le\int_Ab_0(b_0-\ip uy)\,\dd\gamma(y).
\]
\item Let $A\subseteq\R^n$ with $\gamma(A)>0$, let $T,S\colon\R^n\to\R^n$ with $T$ measurable,
$T_\#\gamma=\gamma(A)^{-1}\gamma|_A$ and $S$ $\gamma$-integrable, such that $\ip u{S(y)}=0$ for
every $y$ and $\ip e{S(y)}=\ip e{T(y)}-\ip ey$ for every $y$ and every $e$ with $\ip ue=0$, and let
$M\in\R$ satisfy $\int_A\ip vy\,\dd\gamma(y)\le M\gamma(A)$ for every $v$ with $\nrm v=1$ and
$\ip uv=0$. Then $\nrm{\int S\,\dd\gamma}^2\le M^2$.
\item Let $\nrm u=1$ and $\rho\in[-1,1]$. The function
$(x,w)\mapsto\rho^2\ip ux^2-2\rho\ip ux\ip u{\rho x+\sigma_\rho w}+\rho^2\ip u{\rho x+\sigma_\rho w}^2$
is $\gamma\otimes\gamma$-integrable, and
\[
\E\bigl[\rho^2\ip uX^2-2\rho\ip uX\ip u{Y_\rho}+\rho^2\ip u{Y_\rho}^2\bigr]=0.
\]
\item Let $\nrm u=1$ and $\rho\in(-1,0)$, let $A\subseteq\R^n$ with $\gamma(A)>0$, and let
$T,S\colon\R^n\to\R^n$ be measurable with $T_\#\gamma=\gamma(A)^{-1}\gamma|_A$,
$y\mapsto\nrm{S(y)}^2$ $\gamma$-integrable, $\ip u{S(y)}=0$ and
$T(y)=y+S(y)+(\ip u{T(y)}-\ip uy)u$ for every $y$. Then
\[
\begin{aligned}
&\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho\bigl(X+S(X),Y_\rho+S(Y_\rho)\bigr)\bigr]
-2(\rho^2-\rho)\gamma(A)^{-1}\int_A\ip uy^2\,\dd\gamma(y)\\
&\qquad\le\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho\bigl(T(X),T(Y_\rho)\bigr)\bigr].
\end{aligned}
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $\beta=1+\theta-\alpha\ge0$; note $\alpha\ge0$ since $\rho<0<1-\rho$, and $L/b_0\ge0$. We first
show that every $s\in\R$ with $\theta b_0\le s$ satisfies
\[
s^2\le b_0^2-\alpha\,b_0(b_0-s)-\beta L\,\ind{(-\infty,\,b_0-L/b_0)}(s)+\psi(s),\qquad
\psi(s)=\ind{(b_0,\infty)}(s)\,(s^2-b_0^2).\tag{$\ast$}
\]
If $s>b_0$, then $s\ge b_0-L/b_0$, the indicator vanishes, and ($\ast$) reduces to
$\alpha b_0(s-b_0)\ge0$. Let $s\le b_0$, so that $\psi(s)=0$. Since
$b_0^2-s^2-(1+\theta)b_0(b_0-s)=(b_0-s)(s-\theta b_0)\ge0$ and $\alpha+\beta=1+\theta$, we have
$(\alpha+\beta)b_0(b_0-s)\le b_0^2-s^2$. If $s<b_0-L/b_0$, then $L<b_0(b_0-s)$, so
$\beta L\le\beta b_0(b_0-s)$ and ($\ast$) follows; otherwise the indicator vanishes and ($\ast$) follows
from $\beta b_0(b_0-s)\ge0$.

Now $0\le\psi(t)\le t^2$. By \cref{lem:marginals}, $y\mapsto\ip uy^2$ is $\gamma$-integrable, hence so is
$\psi(\ip u\cdot)$, and
\[
\int_A\psi(\ip uy)\,\dd\gamma(y)\le\int\psi(\ip uy)\,\dd\gamma(y)=\int\psi\,\dd\gamma_1
\le2\Phibar(b_0)=2\gamma(A)
\]
by \cref{lem:marginals} and \cref{lem:entropy-moment}(b), applicable as $b_0>0$. For $y\in A$ we
have $\theta b_0\le\ip uy$, and ($\ast$) with $s=\ip uy$ gives, with $D=\{y:\ip uy<b_0-L/b_0\}$,
\[
\ip uy^2\le b_0^2-\alpha b_0(b_0-\ip uy)-\beta L\,\ind D(y)+\psi(\ip uy).
\]
All terms are $\gamma$-integrable. Integrating over $A$ and using the bound on $\int_A\psi(\ip uy)$ gives (i).

(ii) Let $p=\gamma(A)$, positive since $\Phibar(b_0)>0$ (\cref{lem:thresholds}), and
$K=\log(2/\theta)+\theta^{-1}$. The function $f=\ind A\,b_0(b_0-\ip u\cdot)$ is $\gamma$-integrable,
so by \cref{lem:marginals}(B) its composition with $(t,w)\mapsto tu+w$ is
$\gamma_1\otimes\gamma_{\orth u}$-integrable and
\[
\int_Ab_0(b_0-\ip uy)\,\dd\gamma(y)=\int\!\!\int f(tu+w)\,\dd\gamma_1(t)\,\dd\gamma_{\orth u}(w).
\]
Fix $w\in\orth u$ and let $B_w=\{t:tu+w\in A\}$, a measurable set. Since $\ip u{tu+w}=t$
(\cref{lem:marginals}(B)), $f(tu+w)=\ind{B_w}(t)\,b_0(b_0-t)$, and $B_w\subseteq[\theta b_0,\infty)$
because $A\subseteq\{\theta b_0\le\ip u\cdot\}$. Moreover $\gamma_1(B_w)=px(w)$. By
\cref{lem:fibre-1d} and $px(w)/\Phibar(b_0)=x(w)$,
\[
p\,x(w)\log x(w)-Kp\,x(w)\le\int f(tu+w)\,\dd\gamma_1(t).
\]
The functions $x$ and $x\log x$ are $\gamma_{\orth u}$-integrable (\cref{thm:talagrand}(i)), and
$\int x\,\dd\gamma_{\orth u}=1$. Integrating in $w$,
$p\int x\log x\,\dd\gamma_{\orth u}-Kp\le\int_Ab_0(b_0-\ip uy)\,\dd\gamma(y)$.

(iii) Let $p=\gamma(A)$ and $v_0=\int S\,\dd\gamma$. Then $\ip u{v_0}=\int\ip u{S(y)}\,\dd\gamma(y)=0$.
If $v_0=0$ the claim is $0\le M^2$. Otherwise let $e=v_0/\nrm{v_0}$; then $\nrm e=1$, $\ip ue=0$ and
$\ip e{v_0}=\nrm{v_0}$. By the change of variables for $T$ (\cref{thm:crude-transport}(i) with $c=p^{-1}$),
$y\mapsto\ip e{T(y)}$ is $\gamma$-integrable with $\int\ip e{T(y)}\,\dd\gamma(y)=
p^{-1}\int_A\ip ey\,\dd\gamma(y)$, and $\int\ip ey\,\dd\gamma(y)=0$ (\cref{lem:marginals}). Hence
\[
\nrm{v_0}=\int\ip e{S(y)}\,\dd\gamma(y)=\int\bigl(\ip e{T(y)}-\ip ey\bigr)\,\dd\gamma(y)
=p^{-1}\int_A\ip ey\,\dd\gamma(y)\le p^{-1}Mp=M,
\]
and $\nrm{v_0}^2\le M^2$ since $0\le\nrm{v_0}\le M$.

(iv) By \cref{lem:marginals}, $\ip u\cdot^2$ is $\gamma$-integrable with integral $1$, and
$\int\ip uy\,\dd\gamma(y)=0$. Since $X$, $X'$ and $Y_\rho=\rho X+\sigma_\rho X'$ have law $\gamma$,
$\ip uX^2$ and $\ip u{Y_\rho}^2$ are integrable with $\E\ip uX^2=\E\ip u{Y_\rho}^2=1$; the product
$\ip uX\ip u{Y_\rho}$ of two functions with integrable squares is integrable, and
$\ip uX\ip u{X'}$ is integrable with $\E\ip uX\ip u{X'}=0$ by independence. As
$\ip uX\ip u{Y_\rho}=\rho\ip uX^2+\sigma_\rho\ip uX\ip u{X'}$, $\E\ip uX\ip u{Y_\rho}=\rho$. The
function of the claim is a linear combination of these integrable functions, and its expectation is
$\rho^2-2\rho\cdot\rho+\rho^2=0$.

(v) Let $p=\gamma(A)$ and $Q=\Qf\rho$. Fix $y,z\in\R^n$ and put $a=\ip u{T(y)}$, $a'=\ip u{T(z)}$,
$c=a-\ip uy$ and $c'=a'-\ip uz$, so that $T(y)=(y+S(y))+cu$ and $T(z)=(z+S(z))+c'u$. Since
$\ip u{y+S(y)}=\ip uy$, $\ip u{z+S(z)}=\ip uz$ and $\nrm u=1$, \cref{prop:quadratic-loss}(A)(i) with the
translations $cu$ and $c'u$ gives
\[
Q(T(y),T(z))=Q\bigl(y+S(y),z+S(z)\bigr)+\rho^2\bigl(2c\ip uy+c^2\bigr)+\rho^2\bigl(2c'\ip uz+c'^2\bigr)
-2\rho\bigl(c'\ip uy+c\ip uz+cc'\bigr).
\]
Here $2c\ip uy+c^2=a^2-\ip uy^2$, $2c'\ip uz+c'^2=a'^2-\ip uz^2$ and
$c'\ip uy+c\ip uz+cc'=aa'-\ip uy\ip uz$, so
\[
\begin{aligned}
Q(y,z)-Q(T(y),T(z))={}&\bigl[Q(y,z)-Q(y+S(y),z+S(z))\bigr]\\
&+\bigl[\rho^2\ip uy^2-2\rho\ip uy\ip uz+\rho^2\ip uz^2\bigr]-\bigl[\rho^2a^2-2\rho aa'+\rho^2a'^2\bigr].
\end{aligned}
\]
Since $\rho^2a^2-2\rho aa'+\rho^2a'^2=(\rho^2-\rho)(a^2+a'^2)+\rho(a-a')^2$ and $\rho<0$, the last
bracket is at most $(\rho^2-\rho)(a^2+a'^2)$. Hence, for all $y,z$,
\begin{multline*}
\bigl[Q(y,z)-Q(y+S(y),z+S(z))\bigr]+\bigl[\rho^2\ip uy^2-2\rho\ip uy\ip uz+\rho^2\ip uz^2\bigr]\\
-(\rho^2-\rho)\bigl(\ip u{T(y)}^2+\ip u{T(z)}^2\bigr)\le Q(y,z)-Q(T(y),T(z)).
\end{multline*}
We take $y=X$ and $z=Y_\rho$ and integrate. The first bracket is integrable by
\cref{prop:quadratic-loss}(A)(ii), the second is integrable with expectation $0$ by (iv). By the change
of variables for $T$ (\cref{thm:crude-transport}(i) with $c=p^{-1}$), $\ip u{T(\cdot)}^2$ is
$\gamma$-integrable with $\int\ip u{T(y)}^2\,\dd\gamma(y)=p^{-1}\int_A\ip uy^2\,\dd\gamma(y)$; since $X$
and $Y_\rho$ have law $\gamma$, $\ip u{T(X)}^2$ and $\ip u{T(Y_\rho)}^2$ are integrable with this
expectation. The right-hand side is integrable by \cref{prop:quadratic-loss}(A)(iii) applied to the map
$T$, whose displacement $\nrm{T(y)-y}^2$ is $\gamma$-integrable by \cref{thm:crude-transport}(i).
Integrating the pointwise inequality gives
\[
\E\bigl[Q(X,Y_\rho)-Q(X+S(X),Y_\rho+S(Y_\rho))\bigr]+0-2(\rho^2-\rho)p^{-1}\int_A\ip uy^2\,\dd\gamma(y)
\le\E\bigl[Q(X,Y_\rho)-Q(T(X),T(Y_\rho))\bigr].\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:fibre-estimate}
Let $n\in\N$, $\rho\in(-1,0)$ and $u\in\R^n$ with $\nrm u=1$; let $A\subseteq\R^n$ be measurable,
and let $b_0,\theta,L,M\in\R$ with $b_0\ge1$, $0<\theta\le1$, $\alpha\le1+\theta$, $L\ge0$,
$\Phibar(b_0)=\gamma(A)$ and $A\subseteq\{y:\theta b_0\le\ip uy\}$, such that
$\int_A\ip vy\,\dd\gamma(y)\le M\gamma(A)$ for every $v\in\R^n$ with $\nrm v=1$ and $\ip uv=0$. Then,
with $p=\gamma(A)$ and $q=\gamma\bigl(A\cap\{y:\ip uy<b_0-L/b_0\}\bigr)$,
\[
p^2\exp\Bigl(\lambda b_0^2+\lamb(1+\theta-\alpha)L\,\frac qp-\nu M^2
-\lamb\Bigl(\alpha\Bigl(\log\frac2\theta+\theta^{-1}\Bigr)+2\Bigr)\Bigr)\le\Stab\rho A.
\]
\end{theorem}

\begin{proof}
We have $p>0$ since $\Phibar(b_0)>0$ (\cref{lem:thresholds}). By \cref{lem:marginals}(B) there is a
measurable $P\colon\R^n\to\orth u$ with $P(y)=y-\ip uyu$, and $P_\#\gamma=\gamma_{\orth u}$. Let
$T$, $R$ and $x$ be given by \cref{prop:fibre-transport}, and define
$S(y)=R(P(y))-P(y)$, a measurable map $\R^n\to\R^n$. Write
\[
X_2=\int_A\ip uy^2\,\dd\gamma,\quad Y_2=\int_Ab_0(b_0-\ip uy)\,\dd\gamma,\quad
D=\int x\log x\,\dd\gamma_{\orth u},\quad K=\log\frac2\theta+\theta^{-1},
\]
$N=\int\nrm S^2\,\dd\gamma$, $V=\nrm{\int S\,\dd\gamma}^2$, and
\[
J=\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho(X+S(X),Y_\rho+S(Y_\rho))\bigr],\qquad
G=\E\bigl[\Qf\rho(X,Y_\rho)-\Qf\rho(T(X),T(Y_\rho))\bigr].
\]
We first verify the hypotheses of \cref{lem:fibre-ingredients} for $T$ and $S$. Since
$\nrm{S(y)}^2=\nrm{R(P(y))-P(y)}^2$ and $P_\#\gamma=\gamma_{\orth u}$,
\cref{prop:fibre-transport}(5) shows that $\nrm S^2$ is $\gamma$-integrable and
$N=\int\nrm{R(w)-w}^2\,\dd\gamma_{\orth u}(w)\le2D$; in particular $S$ is $\gamma$-integrable. Both
$R(P(y))$ and $P(y)$ lie in $\orth u$, so $\ip u{S(y)}=0$. By \cref{prop:fibre-transport}(4),
$T(y)=R(P(y))+\ip u{T(y)}u$, and with $P(y)=y-\ip uyu$ this is
$T(y)=y+S(y)+(\ip u{T(y)}-\ip uy)u$; taking the inner product with any $e$ with $\ip ue=0$ gives
$\ip e{S(y)}=\ip e{T(y)}-\ip ey$. Now:
\begin{enumerate}[label=(\alph*)]
\item $X_2\le b_0^2p-\alpha Y_2-(1+\theta-\alpha)Lq+2p$, by \cref{lem:fibre-ingredients}(i);
\item $pD-Kp\le Y_2$, by \cref{lem:fibre-ingredients}(ii) and \cref{prop:fibre-transport}(1), (2);
\item $V\le M^2$, by \cref{lem:fibre-ingredients}(iii);
\item $J-2(\rho^2-\rho)p^{-1}X_2\le G$, by \cref{lem:fibre-ingredients}(v);
\item $J\ge-4\rho^2N-2\abs\rho(1-\abs\rho)V$, by \cref{prop:quadratic-loss}(A)(ii), since the sum of the
squares of the coordinates of $\int S\,\dd\gamma$ is $V$; and $N\le2D$;
\item $p^2\exp\bigl(G/(2(1-\rho^2))\bigr)\le\Stab\rho A$, by \cref{thm:crude-transport}(ii) applied to
$T$, which satisfies $T_\#\gamma=p^{-1}\gamma|_A$ by \cref{prop:fibre-transport}(3).
\end{enumerate}
The rest is real algebra. Put $c=\rho^2-\rho$, which is nonnegative. From $\alpha(1-\rho)=-4\rho$ we
get $\alpha\ge0$ and
\[
c\,\alpha=-\rho(1-\rho)\alpha=4\rho^2 .
\]
Dividing (a) by $p$ gives $p^{-1}X_2\le b_0^2-\alpha p^{-1}Y_2-(1+\theta-\alpha)Lq/p+2$, and (b) gives
$D-K\le p^{-1}Y_2$. Using $\abs\rho=-\rho$, so that $2\abs\rho(1-\abs\rho)=2(-\rho)(1+\rho)\ge0$,
\begin{align*}
G&\ge J-2c\,p^{-1}X_2
\ge-4\rho^2N-2(-\rho)(1+\rho)V-2c\Bigl(b_0^2-\alpha p^{-1}Y_2-(1+\theta-\alpha)L\frac qp+2\Bigr)\\
&\ge-8\rho^2D-2(-\rho)(1+\rho)M^2-2c\Bigl(b_0^2-\alpha(D-K)-(1+\theta-\alpha)L\frac qp+2\Bigr)\\
&=-2(-\rho)(1+\rho)M^2-2c\Bigl(b_0^2+\alpha K-(1+\theta-\alpha)L\frac qp+2\Bigr),
\end{align*}
where the second line uses $N\le2D$, $V\le M^2$, $D-K\le p^{-1}Y_2$ and $c\,\alpha\ge0$, and the terms in $D$ cancel in
the last line because $2c\,\alpha D=8\rho^2D$. Finally, for all reals $B,a,c',\delta,m,L$,
\[
\bigl(\lambda B+\lamb\,aL\delta-\nu m-\lamb(c'+2)\bigr)\cdot2(1-\rho^2)
=-2(-\rho)(1+\rho)m-2(\rho^2-\rho)(B+c'-aL\delta+2),
\]
since $2(1-\rho^2)\lambda=2\rho(1-\rho)=-2(\rho^2-\rho)$, $2(1-\rho^2)\lamb=2(\rho^2-\rho)$ and
$2(1-\rho^2)\nu=2(-\rho)(1+\rho)$. With $B=b_0^2$, $a=1+\theta-\alpha$, $c'=\alpha K$,
$\delta=q/p$ and $m=M^2$, the exponent $\mathcal E$ of the claim therefore satisfies
$\mathcal E\cdot2(1-\rho^2)\le G$, that is, $\mathcal E\le G/(2(1-\rho^2))$, as $1-\rho^2>0$. Since
$\exp$ is increasing, (f) gives $p^2e^{\mathcal E}\le p^2\exp(G/(2(1-\rho^2)))\le\Stab\rho A$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:band}}{Theorem 1.1}}\label{sec:bandproof-band}\label{sec:band-proof}

The proof takes $C\ge1$ first and deduces the general case at the end. The constants are chosen in the
order of their dependence: $\theta$ and $c_0$ depend on $\rho$ only, $\Lambda$ on $\rho$ and $C$, and $L$,
$B_1$ and $p_0$ on $\rho$, $C$ and $\varepsilon$. The coarse localisation (Step 1) uses $B_1$ to make the
mass of $A$ below $\theta b$ small; the fibre estimate (Step 5) applied to the rest of $A$ yields the
bound $\lamb(c_0/2)LQ\le\Lambda$ for the relative mass $Q$ of that rest more than $L/b_0$ below $b_0$, and
$L$ is chosen so large that this forces $Q\le\varepsilon/3$.

\begin{proof}[Proof of \cref{thm:band}]
Constants for $C\ge1$. Let $\rho\in(-1,0)$, $C\ge1$ and $\varepsilon>0$. We take
\[
\theta=\frac{1-3\rho}{2(1-\rho)},\qquad c_0=1+\theta-\alpha .
\]
From $\theta\cdot2(1-\rho)=1-3\rho$ and $1-\rho>0$ we get $0<\theta<1$, and from
$\alpha(1-\rho)=-4\rho$ we get
\[
2(1-\rho)c_0=2(1-\rho)+(1-3\rho)+8\rho=3(1+\rho)>0,
\]
so $c_0>0$. Put
\[
K_0=\log\frac4\theta+\frac2\theta,\qquad
\Lambda=\log(8C)+3\lamb+16\nu+\lamb(\alpha K_0+2);
\]
then $\Lambda>0$, since $\log(8C)>0$, $\lamb>0$, $\nu>0$, $\alpha\ge0$ and $K_0\ge0$. Put
\[
L=\max\Bigl(\frac{6\Lambda}{\lamb c_0\varepsilon},\ \log\frac3\varepsilon,\ 0\Bigr),
\]
so that $6\Lambda\le\lamb c_0\varepsilon L$ (as $\lamb c_0\varepsilon>0$), $\log(3/\varepsilon)\le L$
and $L\ge0$. Let $\kappa_1,\kappa_2$ be as in \cref{prop:step-one}(b) for these $\rho$, $C$ and
$\theta$, and let $\delta=\min(\varepsilon/3,1/4)>0$. Since $\log(1+b)/b\to0$ and $1/b\to0$ as
$b\to\infty$, there is $B_1\ge1$ with $(\kappa_1+\kappa_2\log(1+b))/b\le\delta$ for every $b\ge B_1$. Put
\[
p_0=\min\Bigl(\frac12,\ \Phibar\bigl(\max(B_1,2/c_0)\bigr)\Bigr),
\]
which is positive by \cref{lem:thresholds}.

The set and its direction. Let $d\in\N$, let $A\subseteq\R^d$ be measurable and $b\in\R$, put
$p=\gamma(A)$, and suppose that $0<p\le p_0$, $\Phibar(b)=p$ and $\Stab\rho A\le C\,\Stab\rho{\hs wb}$
for every unit vector $w$. If $d=0$, then $\gamma(A)\in\{0,1\}$, since $\R^0$ is a point, which
contradicts $0<p\le1/2$; so $d>0$. Since $\Phibar(b)=p\le\Phibar(\max(B_1,2/c_0))$,
\cref{lem:thresholds} gives $\max(B_1,2/c_0)\le b$; hence $b\ge B_1\ge1$ and $b\ge2/c_0$. Let
$u=\bary A/\nrm{\bary A}$ if $\bary A\ne0$, and let $u$ be any unit vector of $\R^d$ if $\bary A=0$; then
$\nrm u=1$, $\ip u{\bary A}=\nrm{\bary A}$ and $\ip v{\bary A}=0$ for every $v$ with $\ip uv=0$. We use
the hypothesis on $\Stab\rho A$ only for $w=u$.

Step 1: coarse localisation. Let $q=\gamma(A\cap\{y:\ip uy<\theta b\})$. By
\cref{prop:step-one}(a), the hypothesis of \cref{prop:step-one}(b) holds for $x=q/p$, and
\cref{prop:step-one}(b) and the choice of $B_1$ give
\[
b\,\frac qp\le\frac{\kappa_1+\kappa_2\log(1+b)}b\le\delta .
\]
Since $b\ge1$, $q/p\le bq/p\le\delta\le\varepsilon/3$, so $q\le(\varepsilon/3)p$; and
$2bq\le2\delta p\le p/2$.

Step 2: the part above $\theta b$. Let $A'=A\cap\{y:\theta b\le\ip uy\}$ and $p'=\gamma(A')$.
Then $q+p'=p$, as $A$ is the disjoint union of $A'$ and $A\cap\{y:\ip uy<\theta b\}$. Since $b\ge1$,
$q\le bq\le p/4$, so $p'\ge3p/4>0$, and $p'\le p\le1/2$. By \cref{lem:thresholds} there is $b_0$ with
$\Phibar(b_0)=p'$, and $\Phibar(b_0)\le\Phibar(b)$ gives $b\le b_0$. By \cref{lem:phi}(C)(e),
$\Phibar(b+b^{-1})\le\Phibar(b)/2=p/2\le p'=\Phibar(b_0)$, so $b_0\le b+b^{-1}$. As $0<b^{-1}\le1$, we
get $b_0\ge1$, $b_0\le2b$ and $b_0^2\le(b+b^{-1})^2\le b^2+3$.

Step 3: the rescaled level. Let $\theta'=\theta b/b_0$, so that $\theta'b_0=\theta b$ and
$\theta'>0$. Since $\theta b\le b\le b_0$, $\theta'\le1$, and since $b_0\le2b$, $\theta/2\le\theta'$.
Next, $(\theta-\theta')b_0=\theta(b_0-b)\le b_0-b\le b^{-1}\le c_0/2$, the last inequality because
$b\ge2/c_0$; if $\theta-\theta'>0$, then $\theta-\theta'\le(\theta-\theta')b_0$ as $b_0\ge1$. In both
cases $\theta-\theta'\le c_0/2$, so
\[
\frac{c_0}2\le1+\theta'-\alpha,\qquad\text{in particular }\alpha\le1+\theta'.
\]
Moreover $2/\theta'\le4/\theta$ and $\theta'^{-1}\le2/\theta$, hence
$K'=\log(2/\theta')+\theta'^{-1}\le K_0$.

Step 4: the orthogonal barycentre. Let $v\in\R^d$ with $\nrm v=1$ and $\ip uv=0$. Then
$\ip v{\bary A}=0$, and \cref{lem:barycentre}(ii) with $c=\theta b$ and $t=2b$, together with
$\varphi(2b)\le\Phibar(b)=p$ (\cref{lem:phi}(C)(f)) and $2bq\le p/2$, gives
\[
\int_{A'}\ip vy\,\dd\gamma(y)\le\varphi(2b)+2bq\le\frac{3p}2\le4p'.
\]

Step 5: the fibre estimate. The set $A'$ is contained in $\{y:\theta'b_0\le\ip uy\}$, since
$\theta'b_0=\theta b$. By Steps 2 to 4, \cref{thm:fibre-estimate} applies to $A'$ with $b_0$, $\theta'$,
$L$ and $M=4$: with $Q=\gamma(A'\cap\{y:\ip uy<b_0-L/b_0\})/p'\ge0$,
\[
p'^2\exp\bigl(\lambda b_0^2+\lamb(1+\theta'-\alpha)LQ-16\nu-\lamb(\alpha K'+2)\bigr)\le\Stab\rho{A'}.
\]
Since $A'\subseteq A$, the monotonicity of $\Stab\rho\cdot$ (\cref{lem:ou-semigroup}(E)), the
hypothesis for $w=u$ and \cref{cor:borell-loss}(B)(i) give
$\Stab\rho{A'}\le\Stab\rho A\le C\,\Stab\rho{\hs ub}\le2Cp^2e^{\lambda b^2}$. As $p'^2\ge p^2/4>0$,
dividing by $p^2/4$ and taking logarithms gives
\[
\lambda b_0^2+\lamb(1+\theta'-\alpha)LQ-16\nu-\lamb(\alpha K'+2)\le\log(8C)+\lambda b^2 .
\]
Now $\lambda=-\lamb$ with $\lamb>0$, $b_0^2\le b^2+3$, $c_0/2\le1+\theta'-\alpha$, $K'\le K_0$,
$\alpha\ge0$ and $L,Q\ge0$; hence
\[
\lamb\frac{c_0}2LQ\le\lamb(1+\theta'-\alpha)LQ\le\log(8C)-\lamb b^2+\lamb(b^2+3)+16\nu+\lamb(\alpha K_0+2)=\Lambda .
\]
We have $L>0$, since otherwise $\lamb c_0\varepsilon L\le0<6\Lambda$. If $Q>\varepsilon/3$, then
$\lamb(c_0/2)LQ>\lamb c_0\varepsilon L/6\ge\Lambda$, a contradiction. Hence $Q\le\varepsilon/3$ and
$\gamma(A'\cap\{y:\ip uy<b_0-L/b_0\})=Qp'\le(\varepsilon/3)p$.

Step 6: the upper overshoot. By \cref{lem:marginals} and \cref{lem:phi}(C)(a), applicable as
$L/b\ge0$, $\gamma(\{y:b+L/b<\ip uy\})=\Phibar(b+L/b)\le e^{-L}\Phibar(b)=e^{-L}p$, and
$e^{-L}\le e^{-\log(3/\varepsilon)}=\varepsilon/3$.

Step 7: conclusion for $C\ge1$. Let $y\in A\setminus\Band ubL$, so $L<\abs{b(\ip uy-b)}$. If
$b(\ip uy-b)\ge0$, then $L/b<\ip uy-b$, that is, $b+L/b<\ip uy$. Otherwise $L<b(b-\ip uy)$, so
$\ip uy<b-L/b\le b_0-L/b_0$, because $b\le b_0$ and $L/b_0\le L/b$; then either $\ip uy<\theta b$,
or $y\in A'$ and $\ip uy<b_0-L/b_0$. Hence
\[
A\setminus\Band ubL\subseteq\bigl(A\cap\{y:\ip uy<\theta b\}\bigr)\cup
\bigl(A'\cap\{y:\ip uy<b_0-L/b_0\}\bigr)\cup\{y:b+L/b<\ip uy\},
\]
and by Steps 1, 5 and 6 its measure is at most
$(\varepsilon/3)p+(\varepsilon/3)p+(\varepsilon/3)p=\varepsilon p$.

The general case. Let $\rho\in(-1,0)$, $C\in\R$ and $\varepsilon>0$, and let $L$ and $p_0$ be
given by the case already proved for $\max(C,1)$ in place of $C$. If $d$, $A$ and $b$ satisfy the
hypotheses of \cref{thm:band} for $C$, then they satisfy them for $\max(C,1)$, because
$\Stab\rho{\hs wb}\ge0$ (\cref{lem:ou-semigroup}(E); half-spaces are measurable) and hence
$C\,\Stab\rho{\hs wb}\le\max(C,1)\,\Stab\rho{\hs wb}$. The conclusion follows.
\end{proof}

\section{Smooth duality on a band}\label{sec:revhc}\label{sec:onebound}

This section bounds $\int h\,W^{\rho/(1+\rho)}\dd\gamma$, for a smooth density $W$ built from $h$, by
$\bigl(\int h\T\rho h\,\dd\gamma\bigr)^{1/2}+\varepsilon$, with parameters independent of the dimension and
of $h$ (\cref{thm:dual-bound}). The bound is used in the one-band estimate, \cref{thm:sqrt-lower}.
Throughout the section $n\in\N$ and $\gamma=\gamma_n$; for a function $g$ and a real $\alpha$, $g^\alpha$ is
the function $z\mapsto g(z)^\alpha$.

\begin{lemma}\label{lem:holder-moments}
\begin{enumerate}[label=(\roman*)]
\item Let $G\colon\R^n\to\R$ be measurable, $\delta>0$ and $M\in\R$ with $G(z)\in[\delta,M]$ for every $z$,
let $q>0$ and $\kappa\in[0,1)$. Then
\[
\Bigl(\int G^q\,\dd\gamma\Bigr)^{1/q}\le\Bigl(\frac M\delta\Bigr)^\kappa
\Bigl(\int G^{q(1-\kappa)}\,\dd\gamma\Bigr)^{1/(q(1-\kappa))}.
\]
\item Let $h\colon\R^n\to\R$ be measurable with $\abs{h(z)}\le C$ for every $z$, and let $s,t\in[0,1]$. Then
\[
\int h\,\T{-(s(ts))}h\,\dd\gamma=\int\T sh\;\T{-t}(\T sh)\,\dd\gamma .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $M>0$, since $\delta\le G(0)\le M$. Put $q'=q(1-\kappa)>0$ and
$Y=(\int G^{q'}\dd\gamma)^{1/q'}$. As $G^{q'}$ is measurable with values in $[\delta^{q'},M^{q'}]$, so is its
integral against the probability measure $\gamma$, and $Y\ge\delta$. Pointwise
$G^q=G^{q\kappa}G^{q'}\le M^{q\kappa}G^{q'}$, so, with $(1-\kappa)/q'=1/q$ and $Y^\kappa\ge\delta^\kappa$,
\[
\Bigl(\int G^q\,\dd\gamma\Bigr)^{1/q}\le M^\kappa\Bigl(\int G^{q'}\dd\gamma\Bigr)^{1/q}=M^\kappa Y^{1-\kappa}
\le\Bigl(\frac M\delta\Bigr)^\kappa Y .
\]

(ii) The functions $h$ and $h\circ(-\mathrm{id})$ have linear growth (\cref{lem:ou-semigroup}(D)(i)), and
$ts\in[0,1]$. By \cref{lem:ou-semigroup}(D)(vii), $\T{-(s(ts))}h=\T{s(ts)}(h\circ(-\mathrm{id}))$, and by the
semigroup property (\cref{lem:ou-semigroup}(A)(i)), applied twice, $\T{s(ts)}=\T s\T t\T s$ on functions of
linear growth. Further $\T s(h\circ(-\mathrm{id}))(z)=\T sh(-z)$ and $\T t(\T sh\circ(-\mathrm{id}))=\T{-t}(\T sh)$
(\cref{lem:ou-semigroup}(D)(vii)). Hence $\T{-(s(ts))}h=\T s(\T{-t}(\T sh))$, and the symmetry of $\T s$
(\cref{lem:ou-semigroup}(A)(h)) gives the claim.
\end{proof}

The smooth-duality lemma below replaces the quadratic quantity $\int h\T\rho h\,\dd\gamma$, which the
one-band estimate produces, by $\int h\,W^{\rho/(1+\rho)}\dd\gamma$, which is linear in $h$. Part (B)(v) bounds
$\int h\,W^{1-1/q}\,\dd\gamma$, for $q=1+\rho\in(0,1)$ and the H\"older-dual density $W$ of $h$, by
$(\int G^q\,\dd\gamma)^{1/q}$ with $G=\T sh+\delta$, and reverse hypercontractivity at a negative correlation
bounds the square of $(\int G^{q'}\,\dd\gamma)^{1/q'}$, for an exponent $q'$ slightly below $q$, by
$\int G\,\T{-t}G\,\dd\gamma$. The smoothing by $\T s$, in $G$ and in $W$, is what the proof
of \cref{thm:banded-partitions} needs: there \cref{thm:weighted-thresholds} is applied to the functions
$\log(cW)$, which must be bounded, differentiable with a bounded derivative and invariant along the direction of
their half-space, and parts (B)(i), (iii) and (iv) give these properties of $W$. The reverse hypercontractive step
is at correlation $-t=-(1-q')s^2$; as $\T s$ enters twice, \cref{lem:holder-moments}(ii) turns
$\int\T sh\,\T{-t}(\T sh)\,\dd\gamma$ into $\int h\,\T{-(1-q')s^4}h\,\dd\gamma$, and $-(1-q')s^4$ must
equal $\rho$. Since $s<1$, this needs $1-q'>-\rho=1-q$; so the proof passes from $q$ to an exponent
$q'=q(1-\kappa)$ slightly below $q$, at the cost of the factor $((H+1)/\delta)^\kappa$ of
\cref{lem:holder-moments}(i). The parameters are chosen in this order: $\delta$ from $\varepsilon$ and $H$, then
$\kappa$ from $\delta$, $H$ and $\varepsilon$, then $s$ from $\rho$ and $\kappa$; none of them depends on $n$ or
on $h$.

\begin{lemma}\label{thm:dual-bound}
For $q,s,\delta\in\R$ and $h\colon\R^n\to\R$, the \emph{H\"older-dual density} of $h$ is the function
\[
\Wd qs\delta h=\T s\Bigl(x\mapsto\frac{(\T sh(x)+\delta)^q}{Z}\Bigr),\qquad
Z=\int(\T sh(z)+\delta)^q\,\dd\gamma(z).
\]
\begin{enumerate}[label=(\Alph*)]
\item Let $\rho,H,\varepsilon\in\R$ with $-1<\rho<0$, $H>0$ and $\varepsilon>0$. There are $s\in(0,1)$ and
$\delta\in(0,1]$ such that for every $n\in\N$ and every measurable $h\colon\R^n\to\R$ with $h(x)\in[0,H]$ for
every $x$,
\[
\int h\,\bigl(\Wd{1+\rho}s\delta h\bigr)^{\rho/(1+\rho)}\dd\gamma_n
\le\Bigl(\int h\,\T\rho h\,\dd\gamma_n\Bigr)^{1/2}+\varepsilon .
\]
\item Let $h\colon\R^n\to\R$ and $H,q,s,\delta\in\R$. Write
$W=\Wd qs\delta h$ and $w(x)=(\T sh(x)+\delta)^q/\int(\T sh+\delta)^q\,\dd\gamma$. In the second and third claims
of (i), in (ii), in the second claim of (iii) and in (v), $h$ is in addition measurable with $h(x)\in[0,H]$ for
every $x$.
\begin{enumerate}[label=(\roman*)]
\item If $h$ is measurable, then $w$ is measurable. If $\delta\le1$, then $\T sh(x)+\delta\in[\delta,H+1]$ for
every $x$. If $q\ge0$ and $\delta\in(0,1]$, then $w(x)$ and $W(x)$ lie in
$\bigl[(\delta/(H+1))^q,((H+1)/\delta)^q\bigr]$ for every $x$.
\item If $q\ge0$, $s\in[-1,1]$ and $\delta\in(0,1]$, then $\int W\,\dd\gamma=1$.
\item For every $c\ne0$, $W(x)=c\,\T s(w/c)(x)$ for every $x$. If $q\ge0$, $s\in(-1,1)$ and $\delta\in(0,1]$, then
$W$ is differentiable on $\R^n$, its derivative at every $x$ is $((H+1)/\delta)^q$ times the derivative at $x$ of
$\T s\bigl(w/((H+1)/\delta)^q\bigr)$ given by \cref{lem:ou-semigroup}(F), and
$\nrm{DW(x)}\le((H+1)/\delta)^q\,\abs s/\sqrt{1-s^2}$ for every $x$.
\item If $u\in\R^n$ and $h(x+\tau u)=h(x)$ for all $x\in\R^n$ and $\tau\in\R$, then $W(x+\tau u)=W(x)$ for all
$x$ and $\tau$.
\item If $0<q\le1$, $s\in[-1,1]$ and $\delta\in(0,1]$, then
\[
\int h\,W^{1-1/q}\,\dd\gamma\le\Bigl(\int(\T sh+\delta)^q\,\dd\gamma\Bigr)^{1/q}.
\]
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
We prove (B) first. Where $h$ is measurable with values in $[0,H]$, $\T sh$ is measurable with values in
$[0,H]$ for every $s$ (\cref{lem:ou-semigroup}(D)(iii)); in particular $H\ge0$.

(B)(i) Measurability is that of $\T sh$ for measurable $h$, of $x\mapsto x^q$ and of division by a constant. For
$\delta\le1$, $\T sh+\delta\in[\delta,H+\delta]\subseteq[\delta,H+1]$. For $q\ge0$ and $\delta\in(0,1]$ the
function $(\T sh+\delta)^q$ and its integral $Z$ lie in $[\delta^q,(H+1)^q]$, which gives the bounds for $w$,
and $W=\T sw$ inherits them (\cref{lem:ou-semigroup}(D)(iii)).

(B)(ii) $w$ is bounded and measurable, so $\int\T sw\,\dd\gamma=\int w\,\dd\gamma=Z/Z=1$ for $s\in[-1,1]$
(\cref{lem:ou-semigroup}(A)(h)), where $Z\ge\delta^q>0$.

(B)(iii) The first claim is the homogeneity of $\T s$ (\cref{lem:ou-semigroup}(A)(b)). Put
$c=((H+1)/\delta)^q>0$; by (i), $\abs{w/c}\le1$, so \cref{lem:ou-semigroup}(F) applied to $w/c$ gives the
Fr\'echet derivative of $\T s(w/c)$ at every $x$ and the bound $\abs s/\sqrt{1-s^2}$ for its norm. Multiplying by
$c$ gives the claims.

(B)(iv) By \cref{lem:marginals}(F), invariance along $u$ passes from $h$ to $\T sh$, hence to $w$, and from $w$ to
$\T sw$.

(B)(v) Let $G=\T sh+\delta\in[\delta,H+1]$, $Z=\int G^q\,\dd\gamma>0$ and $e=1-1/q\le0$, so that $W=\T sw$ with
$w=G^q/Z$, and $w$ is measurable with values in a compact interval of $(0,\infty)$ by (i). For each $x$, the number
$m=W(x)>0$ is the integral against $\gamma$ of $F(y)=w(sx+\sqrt{1-s^2}\,y)$, and integrating the tangent-line
inequality $m^e+em^{e-1}(F(y)-m)\le F(y)^e$ of the convex function $t\mapsto t^e$ on $(0,\infty)$ gives
$W(x)^e\le\T s(w^e)(x)$. Since $h\ge0$,
\[
\int hW^e\,\dd\gamma\le\int h\,\T s(w^e)\,\dd\gamma=\int w^e\,\T sh\,\dd\gamma\le\int w^eG\,\dd\gamma,
\]
by the symmetry of $\T s$ (\cref{lem:ou-semigroup}(A)(h)), $\T sh\le G$ and $w^e\ge0$; all integrands are bounded
and measurable. Since $qe+1=q$, pointwise $w^eG=Z^{-e}G^q$, so $\int w^eG\,\dd\gamma=Z^{1-e}=Z^{1/q}$.

(A) Put $q=1+\rho\in(0,1)$, $M=H+1$ and $\delta=\min\bigl(1,\varepsilon^2/(4(2H+1))\bigr)\in(0,1]$; then
$2\delta H+\delta^2\le\delta(2H+1)\le\varepsilon^2/4$. Since $t\mapsto(M/\delta)^t$ is continuous at $t=0$, there
is $r_0>0$ with $\abs{(M/\delta)^t-1}<\varepsilon/(2M)$ for $\abs t<r_0$; put $\kappa=\min(r_0/2,1/2)\in(0,1)$, so
that $(M/\delta)^\kappa-1\le\varepsilon/(2M)$, and $q'=q(1-\kappa)\in(0,1)$. Then $1-q'=-\rho+\kappa(1+\rho)>-\rho>0$,
so $-\rho/(1-q')\in(0,1)$, and $s=\bigl(-\rho/(1-q')\bigr)^{1/4}$, defined as $\sqrt{\sqrt{-\rho/(1-q')}}$, lies
in $(0,1)$ and satisfies $(1-q')s^4=-\rho$. Put $t=(1-q')s^2\in[0,1]$, so that $s(ts)=-\rho$.

Let $n$ and $h$ be given, write $W=\Wd qs\delta h$, $G=\T sh+\delta$, which takes values in $[\delta,M]$ by
(B)(i), $a=\int h\T\rho h\,\dd\gamma\ge0$ (as $h\ge0$ and $\T\rho h\ge0$) and
$Y=\bigl(\int G^{q'}\,\dd\gamma\bigr)^{1/q'}\in[0,M]$. Note that $\rho/(1+\rho)=1-1/q$. Then:
\begin{enumerate}[label=(\alph*)]
\item $\int hW^{1-1/q}\,\dd\gamma\le(\int G^q\,\dd\gamma)^{1/q}$ by (B)(v);
\item $(\int G^q\,\dd\gamma)^{1/q}\le(M/\delta)^\kappa\,Y$ by \cref{lem:holder-moments}(i);
\item $Y^2\le\int G\,\T{-t}G\,\dd\gamma$. This is the reverse hypercontractive inequality, a standard fact
\cite{Borell1982}, in the form: for measurable $F,F'\colon\R^n\to\R$ with values in $[c,1]$ for some $c>0$, for
$\alpha\ge1$, $r\in[0,1]$ with $\alpha r\le\alpha-1$ and $s_1\in[0,1)$,
$(\int F\,\dd\gamma)^\alpha(\int F'\,\dd\gamma)^\alpha\le\int F^\alpha\,\T{s_1(rs_1)}(F'^\alpha)\,\dd\gamma$. We apply
it to $F=(G/M)^{q'}$ and $F'=F\circ(-\mathrm{id})$, with $c=(\delta/M)^{q'}$, $\alpha=1/q'$, $r=1-q'$ (so that
$\alpha r=\alpha-1$) and $s_1=s$. Since $\int F\circ(-\mathrm{id})\,\dd\gamma=\int F\,\dd\gamma=M^{-q'}\int
G^{q'}\dd\gamma$, the left-hand side is $M^{-2}Y^2$; since $F^{1/q'}=G/M$, homogeneity and
\cref{lem:ou-semigroup}(D)(vii) turn the right-hand side into $M^{-2}\int G\,\T{-(s((1-q')s))}G\,\dd\gamma
=M^{-2}\int G\,\T{-t}G\,\dd\gamma$;
\item $\int G\,\T{-t}G\,\dd\gamma\le\int g\,\T{-t}g\,\dd\gamma+2\delta H+\delta^2$ with $g=\T sh\in[0,H]$: pointwise
$G\,\T{-t}G=g\,\T{-t}g+\delta\,\T{-t}g+\delta g+\delta^2$, all terms are bounded and measurable, and
$\int\T{-t}g\,\dd\gamma=\int g\,\dd\gamma\le H$ (\cref{lem:ou-semigroup}(A)(h));
\item $\int g\,\T{-t}g\,\dd\gamma=\int h\,\T{-(s(ts))}h\,\dd\gamma=a$ by \cref{lem:holder-moments}(ii), since
$-(s(ts))=\rho$.
\end{enumerate}
By (c) to (e), $Y^2\le a+\varepsilon^2/4\le(\sqrt a+\varepsilon/2)^2$, so $Y\le\sqrt a+\varepsilon/2$. By the choice of
$\kappa$, $(M/\delta)^\kappa\ge1$ and $0\le Y\le M$, we have $(M/\delta)^\kappa Y-Y\le\varepsilon/2$. With (a) and (b),
$\int hW^{\rho/(1+\rho)}\,\dd\gamma\le Y+\varepsilon/2\le\sqrt a+\varepsilon$.
\end{proof}

For bounded positive functions and $p$-norms, the inequality used in step (c) reads as follows.

\begin{corollary}\label{cor:reverse-hc}
Let $a,B,p,\rho\in\R$ with $a>0$ and $p>0$, and let $f,g\colon\R^n\to\R$ be measurable with $f(x),g(x)\in[a,B]$
for every $x$.
\begin{enumerate}[label=(\roman*)]
\item If $0\le\rho<1-p$, then
$\bigl(\int f^p\,\dd\gamma\bigr)^{1/p}\bigl(\int g^p\,\dd\gamma\bigr)^{1/p}\le\int f\,\T\rho g\,\dd\gamma$.
\item If $-(1-p)<\rho\le0$, then
$\bigl(\int f^p\,\dd\gamma\bigr)^{1/p}\bigl(\int g^p\,\dd\gamma\bigr)^{1/p}\le\int f\,\T\rho(g\circ(-\mathrm{id}))\,\dd\gamma$.
\end{enumerate}
\end{corollary}

\begin{proof}
(i) We have $B\ge f(0)\ge a>0$ and $1-p>0$. The functions $F=(f/B)^p$ and $F'=(g/B)^p$ are measurable with
values in $[(a/B)^p,1]$. Apply the inequality of step (c) in the proof of \cref{thm:dual-bound} with
$\alpha=1/p\ge1$, $r=1-p\in[0,1]$, so that $\alpha r=\alpha-1$, and $s_1=\sqrt{\rho/(1-p)}\in[0,1)$, so that
$s_1(rs_1)=\rho$. Since $F^{1/p}=f/B$, $F'^{1/p}=g/B$ and $(\int(f/B)^p\,\dd\gamma)^{1/p}=(\int f^p\,\dd\gamma)^{1/p}/B$,
and since $\T\rho(g/B)=\T\rho g/B$ (\cref{lem:ou-semigroup}(A)(b)), multiplying by $B^2$ gives (i).
(ii) By \cref{lem:ou-semigroup}(D)(vii), $\T\rho(g\circ(-\mathrm{id}))=\T{-\rho}g$, and (i) applies to $-\rho$.
\end{proof}

The one-band estimate below bounds the noise stability of a set $A$ in one normal band $\Band ubL$ from below.
The set is replaced by its tilted fibre average $h$ along $u$; on the band, the correlated Gaussian kernel
dominates a constant multiple of a product of two tilted marginals (part (D)), which gives
$\Stab\rho A\ge K_0(b)E_L(b)\Phibar(b)^2\int h\T\rho h\,\dd\gamma$ (part (B)), and the smooth-duality lemma turns
this into a lower bound for $\Stab\rho A^{1/2}$ by the integral over $A$ of $e^{\lambda b(\ip ux-b)}W(x)^\lambda$,
where $W$ is the H\"older-dual density of $h$ (part (A)). The parameters $s$, $\delta$ and $b_0$ depend only on
$\rho$, $L$ and $\varepsilon$.

Throughout, $n\in\N$, $\gamma=\gamma_n$, and for $\rho\in(-1,0)$ we use $\sigma$ and $\lambda$ of
\cref{sec:defs-notation}; note $\lambda<0$ and $1-\lambda=1/(1+\rho)$. For $b>0$ and $L\in\R$ we put
\[
K_0(b)=\frac{e^{\lambda b^2}}\sigma,\qquad
E_L(b)=\exp\Bigl(-\frac{(\rho^2-\rho)L^2}{(1-\rho^2)b^2}\Bigr),
\]
and for $x\in\R^n$ and $t\in\R$ we write $\rs xt=x+(t-\ip ux)u$.

\begin{theorem}\label{thm:sqrt-lower}
For $\rho,b\in\R$, $u\in\R^n$, $A\subseteq\R^n$ and $x\in\R^n$, the \emph{tilted fibre average} of $A$ is
\[
\htil{\rho,b,u,A}(x)=\frac1{\Phibar(b)}\int\ind A\bigl(x+(t-\ip ux)u\bigr)\,
\exp\Bigl(\frac\rho{1+\rho}\,b(t-b)\Bigr)\dd\gamma_1(t).
\]
\begin{enumerate}[label=(\Alph*)]
\item Let $\rho,L,\varepsilon\in\R$ with $-1<\rho<0$, $L>0$ and $\varepsilon>0$. There are $s\in(0,1)$,
$\delta\in(0,1]$ and $b_0\in\R$ such that every $b\ge b_0$ satisfies $b\ge1$ and $2L\le b^2$, and such that for
every $b\ge b_0$, every $n\in\N$, every $u\in\R^n$ with $\nrm u=1$ and every measurable $A\subseteq\R^n$ with
$A\subseteq\Band ubL$, writing $W=\Wd{1+\rho}s\delta{\htil{\rho,b,u,A}}$,
\[
\Phibar(b)\,K_0(b)^{1/2}\Bigl(\frac1{\Phibar(b)}\int\ind A(x)\,e^{\lambda b(\ip ux-b)}\,W(x)^{\lambda}\,\dd\gamma_n(x)
-\varepsilon\Bigr)\le\Stab\rho A^{1/2}.
\]
\item Let $\rho,b,L\in\R$ with $-1<\rho<0$ and $b>0$, let $u\in\R^n$ with $\nrm u=1$, and let $A\subseteq\R^n$ be
measurable with $A\subseteq\Band ubL$. Then, with $h=\htil{\rho,b,u,A}$,
$K_0(b)\,E_L(b)\,\Phibar(b)^2\int h\,\T\rho h\,\dd\gamma\le\Stab\rho A$.
\item Let $\rho,b,L\in\R$ and $u\in\R^n$, $A\subseteq\R^n$, and write $h=\htil{\rho,b,u,A}$.
\begin{enumerate}[label=(\roman*)]
\item If $\nrm u=1$, $A\subseteq\Band ubL$ and $x+(t-\ip ux)u\in A$, then $\abs{b(t-b)}\le L$. If $b>0$ and
$\abs{b(t-b)}\le L$, then $t\in[b-L/b,b+L/b]$.
\item Let $-1<\rho<0$, let $S$ be a set, $B\subseteq S$ and $r\colon S\to\R$ with $\abs{b(r(t)-b)}\le L$ for every
$t\in B$. Then $\ind B(t)\exp(\lambda b(r(t)-b))\le e^{-\lambda L}$ for every $t\in S$.
\item If $\nrm u=1$, then $h(x+\tau u)=h(x)$ for all $x\in\R^n$ and $\tau\in\R$.
\item If $A$ is measurable, then $(x,t)\mapsto\ind A(x+(t-\ip ux)u)\exp(\rho(1+\rho)^{-1}b(t-b))$ is measurable on
$\R^n\times\R$, and $h$ is measurable.
\item For every $x$, $\Phibar(b)\,h(x)=\int\ind A(x+(t-\ip ux)u)\exp(\rho(1+\rho)^{-1}b(t-b))\,\dd\gamma_1(t)$.
\item Let $-1<\rho<0$, $\nrm u=1$ and $A\subseteq\Band ubL$. Then
$\ind A(x+(t-\ip ux)u)\,e^{\lambda b(t-b)}\in[0,e^{-\lambda L}]$ for all $x$ and $t$; if moreover $A$ is measurable,
then $\Phibar(b)h(x)\in[0,e^{-\lambda L}]$ for every $x$.
\item Let $-1<\rho<0$, $L>0$, $b\ge1$, $2L\le b^2$, $\nrm u=1$, and let $A$ be measurable with
$A\subseteq\Band ubL$. Then $h(x)\in[0,4e^{(1-\lambda)L}]$ for every $x$.
\item Let $-1<\rho<0$, $\nrm u=1$, let $A$ be measurable with $A\subseteq\Band ubL$, and let
$W\colon\R^n\to\R$ be measurable with $W(x+\tau u)=W(x)$ for all $x,\tau$ and $\abs{W(x)}\le C$ for every $x$. Then
$\int\ind A(x)\,e^{\lambda b(\ip ux-b)}\,W(x)\,\dd\gamma(x)=\Phibar(b)\int h\,W\,\dd\gamma$.
\end{enumerate}
\item Let $\rho,b,L\in\R$ with $-1<\rho<0$ and $b>0$.
\begin{enumerate}[label=(\roman*)]
\item For $v,w\in\R$ with $\abs v\le L$ and $\abs w\le L$,
\[
-\frac{(\rho^2-\rho)L^2}{(1-\rho^2)b^2}+\lambda v-v-\frac{v^2}{2b^2}+\lambda w-w-\frac{w^2}{2b^2}
\le-\frac{v+w}{1+\rho}-\frac{v^2-2\rho vw+w^2}{2(1-\rho^2)b^2}.
\]
\item For $v,w\in\R$ with $\abs v\le L$ and $\abs w\le L$,
$K_0(b)E_L(b)\,e^{\lambda v}e^{\lambda w}\varphi(b+w/b)\le\sigma^{-1}\varphi\bigl((b+w/b-\rho(b+v/b))/\sigma\bigr)$.
\item For $t,y\in[b-L/b,b+L/b]$,
$K_0(b)E_L(b)\,e^{\lambda b(t-b)}e^{\lambda b(y-b)}\varphi(y)\le\sigma^{-1}\varphi\bigl((y-\rho t)/\sigma\bigr)$.
\end{enumerate}
\end{enumerate}
\end{theorem}

\begin{proof}
(D)(i) Since $\lambda-1=-1/(1+\rho)$, the linear terms of the two sides agree, and over the common denominator
$2(1-\rho^2)b^2>0$ the left-hand side minus the right-hand side has the numerator
$\rho^2(v^2+w^2)-2\rho vw-2(\rho^2-\rho)L^2\le0$, as $\rho^2(v^2+w^2)\le2\rho^2L^2$ and $-2\rho vw\le-2\rho L^2$.
(ii) Multiply both sides by $\varphi(b+v/b)>0$. By \cref{lem:substitution}(i) the right-hand side becomes
$\varphi(b)^2K_0(b)\exp\bigl(-(v+w)/(1+\rho)-(v^2-2\rho vw+w^2)/(2(1-\rho^2)b^2)\bigr)$, and by
$\varphi(b+v/b)=\varphi(b)\exp(-v-v^2/(2b^2))$ and the same for $w$ (\cref{lem:phi}(C)(d)) the left-hand side is
$\varphi(b)^2K_0(b)$ times an exponential; the inequality of the exponents is (i). (iii) is (ii) with
$v=b(t-b)$ and $w=b(y-b)$, for which $\abs v,\abs w\le L$, $b+v/b=t$ and $b+w/b=y$.

(C) Let $\nrm u=1$ where it is assumed. By \cref{lem:marginals}(F), $\ip u{\rs xt}=t$, $\rs{(x+\tau u)}t=\rs xt$,
and a bounded integrable $F$ satisfies $\int F\,\dd\gamma=\int\int F(\rs xt)\,\dd\gamma_1(t)\,\dd\gamma(x)$. This gives
(i), after division by $b>0$ for its second claim, and (iii). (ii) For $t\in B$, $b(r(t)-b)\ge-L$ and
$\lambda<0$ give $\lambda b(r(t)-b)\le-\lambda L$; for $t\notin B$ the left-hand side is $0$. (iv) The function is
the product of the indicator of a measurable set composed with a continuous map and a continuous function, and a
parametric integral of a jointly measurable function is measurable. (v) is the definition, as $\Phibar(b)>0$
(\cref{lem:thresholds}). (vi) The first claim is (ii) with $S=\R$, $B=\{t:\rs xt\in A\}$ and $r=\mathrm{id}$, by (i);
the second follows from (v), as $\gamma_1$ is a probability measure. (vii) By (i), $\rs xt\in A$ implies $t\ge b-L/b$, so by (ii) and (v)
$\Phibar(b)h(x)\le e^{-\lambda L}\Phibar(b-L/b)$. By \cref{lem:phi}(D)(c) with $y=Y_0=L$, whose hypotheses
$Lb^{-2}<1$ and $L/b<b$ follow from $2L\le b^2$ and $L>0$,
$\Phibar(b-L/b)\le(b^{-1}+1)(1-Lb^{-2})^{-1}\Phibar(b)e^L\le4\Phibar(b)e^L$, since $b\ge1$ and $Lb^{-2}\le1/2$;
nonnegativity is clear. (viii) By (ii) and (i) the integrand on the left is bounded by $e^{-\lambda L}C$. For
$F(x)=\ind A(x)e^{\lambda b(\ip ux-b)}W(x)$ we have $F(\rs xt)=\ind A(\rs xt)e^{\lambda b(t-b)}W(x)$, as $W$ is
invariant along $u$, and the inner integral is $W(x)\Phibar(b)h(x)$ by (v).

(B) Write $c_1=K_0(b)E_L(b)\ge0$. Let $x,y\in\R^n$, $z=\rho x+\sigma y$, $f(t)=\ind A(\rs xt)$, $g(t)=\ind A(\rs zt)$
and $w(t)=e^{\lambda b(t-b)}$. By (C)(i), $f$ and $g$ vanish outside $I=[b-L/b,b+L/b]$, and $fw,gw\le e^{-\lambda L}$
by (C)(vi). By (C)(v), $\Phibar(b)h(x)=\int fw\,\dd\gamma_1$ and $\Phibar(b)h(z)=\int gw\,\dd\gamma_1$. For $t\in I$,
the change of variables of \cref{lem:marginals}(C) gives
$\int g(\rho t+\sigma t')\,\dd\gamma_1(t')=\int\sigma^{-1}\varphi((y'-\rho t)/\sigma)g(y')\,\dd y'$, and (D)(iii),
multiplied by $f(t)g(y')\ge0$, compares the integrands for $y'\in I$; for $y'\notin I$ and for $t\notin I$ both
sides vanish. Integrating, and using $\rho\rs xt+\sigma\rs y{t'}=\rs z{\rho t+\sigma t'}$ (\cref{lem:marginals}(F)),
\[
c_1\bigl(\Phibar(b)h(x)\bigr)\bigl(\Phibar(b)h(z)\bigr)
\le\int\!\!\int\ind A(\rs xt)\,\ind A\bigl(\rho\rs xt+\sigma\rs y{t'}\bigr)\,\dd\gamma_1(t')\,\dd\gamma_1(t).
\]
By \cref{lem:ou-semigroup}(E), $\Stab\rho A=\int\int\ind A(x)\ind A(\rho x+\sigma y)\,\dd\gamma(y)\,\dd\gamma(x)$,
and by \cref{lem:marginals}(F), applied in both variables to this bounded jointly measurable integrand, it is the
integral over $(x,y)$ of the right-hand side above, which is jointly measurable in $(x,y)$. By the definition of
$\T\rho$, the left-hand side of (B) is the integral over $(x,y)$ of the left-hand side above. Both integrands are
bounded, by $c_1e^{-2\lambda L}$ and by $1$, and iterated integrals of bounded measurable functions are monotone,
which gives (B).

(A) Put $H=4e^{(1-\lambda)L}>0$, and let $s\in(0,1)$ and $\delta\in(0,1]$ be given by \cref{thm:dual-bound}(A) for
$\rho$, $H$ and $\varepsilon/2$. Put $m=(\delta/(H+1))^{1+\rho}>0$, $Q_{\max}=Hm^\lambda\ge0$ and
$c_0=(\rho^2-\rho)L^2/(2(1-\rho^2))\ge0$, and choose $b_0$ such that every $b\ge b_0$ satisfies
$c_0b^{-2}Q_{\max}\le\varepsilon/2$, $b\ge1$ and $2L\le b^2$.

Let $b\ge b_0$, $n$, $u$ and $A$ be as in (A), $h=\htil{\rho,b,u,A}$ and $W=\Wd{1+\rho}s\delta h$. By (C)(iv),(vii),
$h$ is measurable with values in $[0,H]$, so $W$ takes values in $[m,((H+1)/\delta)^{1+\rho}]$
(\cref{thm:dual-bound}(B)(i)) and $W^\lambda$ in $[0,m^\lambda]$. Since $W=\T sw$ with $w$ measurable
(\cref{thm:dual-bound}(B)(i)), $W$ is measurable as a parametric integral of a jointly measurable function, and so
is $W^\lambda$. By (C)(iii) and \cref{thm:dual-bound}(B)(iv), $W^\lambda$ is invariant along $u$, so (C)(viii) gives
\[
\frac1{\Phibar(b)}\int\ind A(x)\,e^{\lambda b(\ip ux-b)}\,W(x)^\lambda\,\dd\gamma(x)=Q,\qquad Q=\int hW^\lambda\,\dd\gamma .
\]
Put $X=\int h\T\rho h\,\dd\gamma\ge0$. By \cref{thm:dual-bound}(A) and $\lambda=\rho/(1+\rho)$,
$Q\le\sqrt X+\varepsilon/2$, and $0\le Q\le Q_{\max}$. Put $\beta=c_0b^{-2}$, so that $E_L(b)=e^{-2\beta}$ and
$\beta Q_{\max}\le\varepsilon/2$. By (B), $\Phibar(b)K_0(b)^{1/2}e^{-\beta}\sqrt X\le\Stab\rho A^{1/2}$. If
$Q\le\varepsilon/2$, the left-hand side of (A) is at most $0\le\Stab\rho A^{1/2}$. Otherwise $Q-\varepsilon/2>0$, and
with $Q-\varepsilon/2\le\sqrt X$, $1-\beta\le e^{-\beta}$ and $\beta Q\le\varepsilon/2$,
\[
Q-\varepsilon\le Q-\frac\varepsilon2-\beta Q\le(1-\beta)\Bigl(Q-\frac\varepsilon2\Bigr)\le e^{-\beta}\sqrt X;
\]
multiplying by $\Phibar(b)K_0(b)^{1/2}\ge0$ gives (A).
\end{proof}

\section{The high-threshold comparison}\label{sec:thresholds}

This section bounds from below the Gaussian measure of an intersection of many half-spaces
$\{x:\ip{u_i}x\le z_i\}$ with high thresholds $z_i$, uniformly in the dimension, the number of half-spaces and
the angles between the $u_i$, by $\exp(-\sum_i\Phibar(z_i))$ up to an arbitrarily small error
(\cref{thm:poisson}). \Cref{thm:weighted-thresholds} extends the bound to curved thresholds $b-\ell_i(x)/b$ at the
scale $\Phibar(b)=1/k$, with $k^{-1}\sum_i\int e^{\ell_i}\,\dd\gamma$ in place of $\sum_i\Phibar(z_i)$; it is the
estimate used for the level sets in the proof of \cref{thm:banded-partitions}.

\subsection{The Poisson bound}\label{sec:thresholds-poisson}

Lu \cite[Lemma~10.1, p.~27]{Lu2026} states the unweighted comparison
$\Prob(\exists i\colon Z_i>z_i)\le1-e^{-\Lambda}+o(1)$ as $\min_iz_i\to\infty$, where $\Lambda=\sum_i\Prob(Z_i>z_i)$,
for finite families of jointly Gaussian standard normal variables $Z_i$, possibly with singular covariance,
uniformly in the number of variables and their covariance.

\begin{theorem}\label{thm:poisson}
\begin{enumerate}[label=(\alph*)]
\item For every $\varepsilon$ with $0<\varepsilon\le1$ there is $T\in\R$ such that for all
$d,n\in\N$, every family $(u_i)_{i<n}$ of unit vectors of $\R^d$ and every $z\in\R^n$ with
$z_i\ge T$ for all $i$ and $\sum_i\Phibar(z_i)\le1/\varepsilon$,
\[
\exp\Bigl(-\sum_i\Phibar(z_i)\Bigr)-\varepsilon\le
\gamma_d\bigl\{x:\ip{u_i}x<z_i\text{ for all }i\bigr\}.
\]
\item For every $\varepsilon>0$ there is $T\in\R$ such that for all $d,n\in\N$, every family
$(u_i)_{i<n}$ of unit vectors of $\R^d$ and every $z\in\R^n$ with $z_i\ge T$ for all $i$,
\[
\gamma_d\bigl\{x:z_i<\ip{u_i}x\text{ for some }i\bigr\}\le
1-\exp\Bigl(-\sum_i\Phibar(z_i)\Bigr)+\varepsilon .
\]
Equivalently, $\exp(-\sum_i\Phibar(z_i))-\varepsilon\le\gamma_d\{x:\ip{u_i}x\le z_i\ \forall i\}$.
\end{enumerate}
\end{theorem}

\begin{proof}
(a) Let $0<\varepsilon\le1$, $\eta=\varepsilon^2/(16e)$, $s_1=\varepsilon^2/32$ and $T=2+4/\varepsilon^2+13/s_1^2$, and
let $d,n,u,z$ be as in (a); then $z_i\ge2$, $s_1^2z_i\ge13$ and $\Lambda=\sum_i\Phibar(z_i)\le1/\varepsilon$. Let
$E=\R^d\times\R^n$ with $\ip{(x,y)}{(x',y')}=\ip x{x'}+\ip y{y'}$ and $\gamma_E=\gamma_d\otimes\gamma_n$, put
$a_i=(u_i,0)$, $b_i=(0,e_i)$, $w_i(s)=\cos s\,a_i+\sin s\,b_i$ and $w_i'(s)=-\sin s\,a_i+\cos s\,b_i$. Then
$\nrm{w_i(s)}=1$, $\ip{w_i(s)}{w_i'(s)}=0$, $\frac{\dd}{\dd s}\ip{w_i(s)}g=\ip{w_i'(s)}g$, and for $j\ne i$
$\ip{w_j(s)}{w_i'(s)}=-\sin s\cos s\,\ip{u_j}{u_i}$ and $\ip{w_i(s)}{w_j(s)}=\cos^2s\,\ip{u_i}{u_j}$. Put
$z_i'=z_i-\eta/z_i$.

\emph{Step 1: rotation.} We show
\begin{equation}\label{eq:poisson-rotation}
\gamma_E\{g:\ip{w_i(s_1)}g\le z_i'\ \forall i\}-32e\,s_1^2\Lambda^2\le\gamma_d\{x:\ip{u_i}x<z_i\ \forall i\}.
\end{equation}
Let $\Sm$ be the smooth transition function of Mathlib: $\Sm(x)=0$ for $x\le0$, $\Sm(x)=1$ for $x\ge1$ and
$\Sm(x)=e^{-1/x}/(e^{-1/x}+e^{-1/(1-x)})$ for $0<x<1$. It is infinitely differentiable and nondecreasing with
values in $[0,1]$, so $\Sm'\ge0$, $\Sm'$ vanishes off $[0,1]$, is continuous and bounded by some $C\ge0$, and
$\int\Sm'((z-t)/\delta)/\delta\,\dd t=\Sm(1)-\Sm(0)=1$ for $\delta>0$. Put $\delta_i=\eta/z_i\in(0,1/2]$,
$\psi_i(t)=\Sm(t/\delta_i)$, $\psi_i'(t)=\Sm'(t/\delta_i)/\delta_i\ge0$ and
$f(s)=\int\prod_i\psi_i(z_i-\ip{w_i(s)}g)\,\dd\gamma_E(g)$. The integrand lies in $[0,1]$, is $0$ if
$\ip{w_i(s)}g\ge z_i$ for some $i$ and $1$ if $\ip{w_i(s)}g\le z_i-\delta_i$ for all $i$; as $w_i(0)=a_i$, this
gives $f(0)\le\gamma_d\{x:\ip{u_i}x<z_i\ \forall i\}$ and that $f(s_1)$ is at least the first term of
\eqref{eq:poisson-rotation}. The $s$-derivative of the integrand is $\sum_iD_i$ with
$D_i(s,g)=-\ip{w_i'(s)}g\,A_i(s,g)$, $A_i(s,g)=\psi_i'(z_i-\ip{w_i(s)}g)\prod_{j\ne i}\psi_j(z_j-\ip{w_j(s)}g)$,
and $\abs{D_i}$ is bounded by a constant times $\nrm g$, which is integrable (\cref{lem:marginals}(A)(c)); so
$f'(s)=\sum_i\int D_i(s,\cdot)\,\dd\gamma_E$. Stein's identity (\cref{lem:marginals}(E)) along $v=w_i'(s)$ turns
$\int\ip vgA_i(s,g)\,\dd\gamma_E$ into the integral of the derivative of $A_i(s,\cdot)$ along $v$. Since
$\ip{w_i(s)}v=0$, the factor $\psi_i'$ is constant along $v$ and only the factors $\psi_j$ with $j\ne i$ are
differentiated, so no second derivative of $\psi_i$ occurs, and
\begin{gather*}
f'(s)=\sum_i\sum_{j\ne i}\ip{w_j(s)}{w_i'(s)}\,I_{ij}(s),\\
I_{ij}(s)=\int\prod_{l\notin\{i,j\}}\psi_l(\cdots)\,\psi_j'\bigl(z_j-\ip{w_j(s)}g\bigr)\,\psi_i'\bigl(z_i-\ip{w_i(s)}g\bigr)
\dd\gamma_E(g)\ge0 .
\end{gather*}
Let $0<s<s_1$, so that $\tan s\le2s\le2s_1$ and $\cos^2s<1$. The coefficient of $I_{ij}(s)$ is
$-\sin s\cos s\,\ip{u_i}{u_j}$, and the term is at most $0$ if $\ip{u_i}{u_j}\ge0$. Otherwise
$r=-\cos^2s\,\ip{u_i}{u_j}\in(0,1)$, $\ip{w_i(s)}{w_j(s)}=-r$, and the coefficient is $r\tan s$. Bounding
$\psi_l\le1$ and writing the remaining integral with the joint density
$\varphi(t)\varphi((y+rt)/\sqrt{1-r^2})/\sqrt{1-r^2}$ of $(\ip{w_i(s)}g,\ip{w_j(s)}g)$ (\cref{lem:marginals}(C)(a)),
the factors $\psi_i'(z_i-\cdot)$ and $\psi_j'(z_j-\cdot)$ have integral $1$ and vanish off
$[z_i-\delta_i,z_i]\times[z_j-\delta_j,z_j]$, where $t,y\ge3/2$ and \cref{lem:density-neg} bounds the density by
$16e\,\Phibar(z_i)\Phibar(z_j)/r$. So the term is at most $32e\,s_1\Phibar(z_i)\Phibar(z_j)$, $f'(s)\le32e\,s_1\Lambda^2$
on $(0,s_1)$, and the mean value inequality gives $f(s_1)-f(0)\le32e\,s_1^2\Lambda^2$, hence
\eqref{eq:poisson-rotation}.

\emph{Step 2: conditional independence.} With $c=\cos s_1>0$ and $\sigma'=\sin s_1>0$,
$\ip{w_i(s_1)}{(x,y)}=c\ip{u_i}x+\sigma'y_i$. Put $q_i(x)=\Phibar((z_i'-c\ip{u_i}x)/\sigma')\in[0,1]$. Integrating first
in $y$, with $\gamma_n=\gamma_1^{\otimes n}$ and $\int\ind{(-\infty,z]}(A+\sigma't)\,\dd\gamma_1(t)=1-\Phibar((z-A)/\sigma')$
(\cref{lem:marginals}(D)) for each factor, the first term of \eqref{eq:poisson-rotation} equals
$\int\prod_i(1-q_i)\,\dd\gamma_d$, and in the same way $\int q_i\,\dd\gamma_d=\gamma_E\{g:z_i'<\ip{w_i(s_1)}g\}=\Phibar(z_i')$
(\cref{lem:marginals}(A)(b)). Since $q_i\le\Phibar(1/\sigma')$ where $\ip{u_i}x\le(z_i'-1)/c$ and $q_i\le1$ elsewhere,
$\int q_i^2\,\dd\gamma_d\le\Phibar(1/\sigma')\Phibar(z_i')+\Phibar((z_i'-1)/c)$. Pointwise
$\prod_i(1-q_i)\ge\exp(-\sum_iq_i)-\sum_iq_i^2$, by induction over the factors, and Jensen's inequality gives
$\int\exp(-\sum_iq_i)\,\dd\gamma_d\ge\exp(-\sum_i\Phibar(z_i'))$. With $\Lambda'=\sum_i\Phibar(z_i')$ and
\eqref{eq:poisson-rotation},
\[
\gamma_d\{x:\ip{u_i}x<z_i\ \forall i\}\ge e^{-\Lambda'}
-\sum_i\Bigl(\Phibar\Bigl(\frac1{\sin s_1}\Bigr)\Phibar(z_i')+\Phibar\Bigl(\frac{z_i'-1}{\cos s_1}\Bigr)\Bigr)-32e\,s_1^2\Lambda^2 .
\]

\emph{Step 3: the errors.} First, \cref{lem:phi}(C)(c) and \cref{lem:density-neg}(b) give
$\Phibar(z_i')-\Phibar(z_i)\le(\eta/z_i)\varphi(z_i')\le4e\eta\,\Phibar(z_i)$, so $\Lambda'\le(1+4e\eta)\Lambda\le2\Lambda$
and, with $D=4e\eta\Lambda\le\varepsilon/4$, $e^{-\Lambda'}\ge e^{-\Lambda}e^{-D}\ge e^{-\Lambda}-D$. Second,
$\Phibar(1/\sin s_1)\le s_1/2$ (\cref{lem:phi}(B)), so the first sum is at most $s_1\Lambda\le\varepsilon/32$. Third,
$\cos s_1\le1-s_1^2/5$ (from $\cos x\le1-2x^2/\pi^2$ for $\abs x\le\pi$), $\eta/z_i\le1/2$ and $s_1^2z_i\ge13$ give
$(z_i'-1)/\cos s_1\ge z_i+1$, so $\Phibar((z_i'-1)/\cos s_1)\le e^{-z_i}\Phibar(z_i)\le e^{-T}\Phibar(z_i)$
(\cref{lem:phi}(C)(a)), and $e^T\ge4/\varepsilon^2$ bounds the second sum by $\varepsilon/4$. Fourth,
$32e\,s_1^2\Lambda^2\le e\varepsilon^2/32\le3\varepsilon/32$. The four errors add up to at most $\varepsilon$.

(b) Let $\varepsilon>0$, $\varepsilon'=\min(\varepsilon,1)$, and let $T$ be given by (a) for $\varepsilon'$. Let
$S=\{x:\ip{u_i}x\le z_i\ \forall i\}$, whose complement is the set on the left of (b), and $\Lambda=\sum_i\Phibar(z_i)$.
If $\Lambda\le1/\varepsilon'$, (a) gives $\gamma_d(S)\ge e^{-\Lambda}-\varepsilon$. Otherwise
$e^{-\Lambda}\le e^{-1/\varepsilon'}\le\varepsilon'\le\varepsilon$, so $\gamma_d(S)\ge0\ge e^{-\Lambda}-\varepsilon$.
\end{proof}

\subsection{Weighted thresholds}\label{sec:thresholds-weighted}

The following theorem concerns thresholds $b-\ell_i(x)/b$ that depend on the point $x$ through functions $\ell_i$
invariant along $u_i$, at the scale $\Phibar(b)=1/k$. \Cref{thm:poisson} needs thresholds that do not depend on
the point. The proof therefore rotates $X$ by the small angle $\theta=2/\sqrt b$ towards an independent copy $X'$:
$Z_\theta=\cos\theta\,X+\sin\theta\,X'$ has the law $\gamma_n$, and on the event in question $\ell_i(Z_\theta)$ is
replaced by $\ell_i(X)$, at a cost of order $\theta\ell_0$ summed over the $k$ indices (Steps 1 and 6(iii)).
Conditionally on $X=g$, the events $\ip{u_i}{Z_\theta}\le b-\ell_i(g)/b$ are half-spaces in $X'$; outside the event that
$\ip{u_i}g>b+1/2$ for some $i$, whose measure is at most $e^{-b/2}$, their thresholds are at least $\sqrt b/4$
(Steps 4 and 6(iv),(v)), so \cref{thm:poisson}(b) applies with an error independent of $n$ and $k$ (Step 2);
Jensen's inequality averages the exponent over $g$, and the conditional intensity averages to
$\sum_i\int\Phibar(b-\ell_i/b)\,\dd\gamma_n$, which is at most $(1+o(1))\,k^{-1}\sum_i\int e^{\ell_i}\,\dd\gamma_n$
(Steps 3 and 6(vi)). The invariance of $\ell_i$ along $u_i$ is used twice, in Step 1 and in Step 3. The angle
balances the two losses: the decorrelation loss is of order $\theta$, while the conditional thresholds are at
least $(1/2)/\sin\theta$, the gap $1/2$ coming from $\cos\theta\le1-2/b+5/(6b^2)$. For a differentiable
$\ell\colon\R^n\to\R$, $\nrm{D\ell(x)}$ is the operator norm of its derivative at $x$.

\begin{theorem}\label{thm:weighted-thresholds}
Let $Y_0,\ell_0,\varepsilon\in\R$ with $Y_0\ge0$, $\ell_0\ge0$ and $\varepsilon>0$. There is
$b_0\in\R$ such that for every $b\in\R$, all $k,n\in\N$, every family $(u_i)_{i<k}$ of vectors of
$\R^n$ and every family $(\ell_i)_{i<k}$ of functions $\R^n\to\R$ the following holds: if
$b_0\le b$, $\Phibar(b)=1/k$, $\nrm{u_i}=1$, $\ell_i$ is differentiable, $\abs{\ell_i(x)}\le Y_0$,
$\nrm{D\ell_i(x)}\le\ell_0$ and $\ell_i(x+\tau u_i)=\ell_i(x)$ for all $i<k$, $x\in\R^n$ and
$\tau\in\R$, then
\[
\exp\Bigl(-\frac{\sum_i\int e^{\ell_i}\,\dd\gamma_n}k\Bigr)-\varepsilon\le
\gamma_n\Bigl\{x:\ip{u_i}x\le b-\frac{\ell_i(x)}b\text{ for all }i\Bigr\}.
\]
\end{theorem}

\begin{proof}
On $\R^n\times\R^n$ we use $X,X',\E,\Prob$ of \cref{sec:defs-notation}, and for $\theta\in\R$ we put
$Z_\theta=\cos\theta\,X+\sin\theta\,X'$.

\emph{Step 1: replacing $\ell(Z_\theta)$ by $\ell(X)$.} Let $u$ be a unit vector and $\ell$ a
differentiable function with $\abs\ell\le Y_0$, $\nrm{D\ell}\le\ell_0$ and $\ell(x+\tau u)=\ell(x)$,
and let $b>0$ with $Y_0/b\le b$ and $\theta\in[0,\pi]$. We show
\begin{equation}\label{eq:weighted-step1}
\E\Bigl|\ind{\{\ip u{Z_\theta}\le b-\ell(Z_\theta)/b\}}-\ind{\{\ip u{Z_\theta}\le b-\ell(X)/b\}}\Bigr|
\le\frac{e^{Y_0}\varphi(b)}b\,\theta\ell_0 .
\end{equation}
First, for real $\beta_1,\beta_2$, $\abs{\ind{(-\infty,\beta_1]}-\ind{(-\infty,\beta_2]}}=
\ind{(-\infty,\max(\beta_1,\beta_2)]}-\ind{(-\infty,\min(\beta_1,\beta_2)]}$, so
$\int\abs{\ind{(-\infty,\beta_1]}-\ind{(-\infty,\beta_2]}}\,\dd\gamma_1=
\abs{\Phibar(\beta_1)-\Phibar(\beta_2)}$. Second, if $\abs{y_1},\abs{y_2}\le Y_0$, then
\begin{equation}\label{eq:weighted-lipschitz}
\abs{\Phibar(b-y_1/b)-\Phibar(b-y_2/b)}\le\frac{e^{Y_0}\varphi(b)}b\,\abs{y_1-y_2}.
\end{equation}
Indeed both arguments are at least $b-Y_0/b\ge0$; for $b-Y_0/b\le\beta_1\le\beta_2$,
\cref{lem:phi}(C)(c) and the monotonicity of $\varphi$ on $[0,\infty)$ (\cref{lem:phi}(A)) give
$\Phibar(\beta_1)-\Phibar(\beta_2)\le(\beta_2-\beta_1)\varphi(b-Y_0/b)$; and
$\varphi(b-Y_0/b)=\varphi(b)\exp(Y_0-(Y_0/b)^2/2)\le e^{Y_0}\varphi(b)$ by \cref{lem:phi}(A), since
$(b^2-(b-Y_0/b)^2)/2=Y_0-(Y_0/b)^2/2$. Now resample the $u$-coordinates of $X$ and $X'$
(\cref{lem:marginals}(F)): the left side of \eqref{eq:weighted-step1} is
$\int\int\int\int F(\rs xt,\rs y{t'})\,\dd\gamma_1(t')\,\dd\gamma_1(t)\,\dd\gamma_n(y)\,
\dd\gamma_n(x)$, where $F(x,y)$ is the integrand at $(X,X')=(x,y)$. By \cref{lem:marginals}(F),
$\cos\theta\,\rs xt+\sin\theta\,\rs y{t'}$ is the resampling of $\cos\theta\,x+\sin\theta\,y$ at
$\cos\theta\,t+\sin\theta\,t'$, its inner product with $u$ is $\cos\theta\,t+\sin\theta\,t'$, and,
$\ell$ being invariant along $u$, $\ell$ takes the values $\ell(\cos\theta\,x+\sin\theta\,y)$ and
$\ell(x)$ at the resampled points. So the inner double integral is
$\int\int\abs{\ind{(-\infty,\beta_1]}-\ind{(-\infty,\beta_2]}}(\cos\theta\,t+\sin\theta\,t')\,
\dd\gamma_1(t')\,\dd\gamma_1(t)$ with $\beta_1=b-\ell(\cos\theta\,x+\sin\theta\,y)/b$ and
$\beta_2=b-\ell(x)/b$, which by \cref{lem:marginals}(D) (with $\cos^2\theta+\sin^2\theta=1$) and the first
remark equals $\abs{\Phibar(\beta_1)-\Phibar(\beta_2)}$. By \eqref{eq:weighted-lipschitz} the left
side of \eqref{eq:weighted-step1} is at most
$e^{Y_0}\varphi(b)b^{-1}\,\E\abs{\ell(Z_\theta)-\ell(X)}$, and
$\E\abs{\ell(Z_\theta)-\ell(X)}\le\theta\ell_0$ by \cref{lem:decorrelation}.

\emph{Step 2: sections in $X'$.} Let $(u_i)_{i<k}$ be vectors of $\R^n$, $\beta_i\colon\R^n\to\R$
measurable, $c,s,v,\varepsilon',T\in\R$ with $s>0$ and $\varepsilon'\ge0$. Assume that
$e^{-\sum_i\Phibar(z_i)}-\varepsilon'\le\gamma_n\{x:\ip{u_i}x\le z_i\ \forall i\}$ for every
$z\in\R^k$ with all $z_i\ge T$, and that $\ip{u_i}g\le v$ for all $i$ implies
$(\beta_i(g)-c\ip{u_i}g)/s\ge T$ for all $i$. Then
\begin{equation}\label{eq:weighted-step2}
\int\exp\Bigl(-\sum_i\Phibar\Bigl(\frac{\beta_i(g)-c\ip{u_i}g}s\Bigr)\Bigr)\dd\gamma_n(g)
-\varepsilon'-\gamma_n\{g:v<\ip{u_i}g\text{ for some }i\}\le
\Prob\bigl(\ip{u_i}{cX+sX'}\le\beta_i(X)\ \forall i\bigr).
\end{equation}
For fixed $X=g$, the section of the event on the right is
$\{h:\ip{u_i}h\le(\beta_i(g)-c\ip{u_i}g)/s\ \forall i\}$, since $s>0$. If $\ip{u_i}g\le v$ for all
$i$, its $\gamma_n$-measure is at least the integrand on the left minus $\varepsilon'$ by the
assumptions; otherwise $g$ lies in $\Omega=\{g:v<\ip{u_i}g\text{ for some }i\}$, and the integrand
minus $\varepsilon'$ minus $\ind\Omega(g)=1$ is at most $0$. Integrating this pointwise bound in $g$
and using Fubini's theorem gives \eqref{eq:weighted-step2}.

\emph{Step 3: averaging the tail.} Let $u$ be a unit vector, $\beta$ measurable with
$\beta(x+\tau u)=\beta(x)$ for all $x,\tau$, and $c^2<1$, $s=\sqrt{1-c^2}$. Then
\begin{equation}\label{eq:weighted-step3}
\int\Phibar\Bigl(\frac{\beta(g)-c\ip ug}s\Bigr)\dd\gamma_n(g)=\int\Phibar(\beta)\,\dd\gamma_n .
\end{equation}
Indeed, resampling the $u$-coordinate (\cref{lem:marginals}(F)) turns the left side into
$\int\int\Phibar((\beta(x)-ct)/s)\,\dd\gamma_1(t)\,\dd\gamma_n(x)$, and
$\int\Phibar((y-ct)/s)\,\dd\gamma_1(t)=\Phibar(y)$ by \cref{lem:marginals}(D).

\emph{Step 4: an elementary inequality.} If $b\ge4$, $b\ge2(Y_0+1)$, $0\le c\le1-2/b+5/(6b^2)$,
$y\le Y_0$ and $v\le b+1/2$, then $b-y/b-cv\ge1/2$. Indeed $y/b\le1/2$, and
$cv\le c(b+1/2)\le(1-2/b+5/(6b^2))(b+1/2)=b-3/2-1/(6b)+5/(12b^2)$ with $5/(12b^2)\le1/2$.

\emph{Step 5: choice of $b_0$.} Let $T$ be given by \cref{thm:poisson}(b) for $\varepsilon/4$. As
$b\to\infty$, the three functions $e^{-b/2}$, $(1+b^{-1})e^{Y_0}(2/\sqrt b)\ell_0$ and
$\omega(b)e^{Y_0}$ with $\omega(b)=(b^{-1}+1)/(1-Y_0b^{-2})-1$ tend to $0$. We take $b_0$ such that
for every $b\ge b_0$ their sum is at most $3\varepsilon/4$, $b\ge4$, $b\ge2(Y_0+1)$ and
$\sqrt b\ge4T$.

\emph{Step 6: proof of the bound.} Let $b,k,n,u,\ell$ be as in the statement. Then $k\ne0$, since
otherwise $\Phibar(b)=1/0=0$, contradicting $\Phibar(b)>0$ (\cref{lem:thresholds}). Put
$\theta=2/\sqrt b$; then $0<\theta\le1$, $\theta^2=4/b$, $0<\sin\theta\le\theta$, $\cos\theta\ge0$,
$\sqrt{1-\cos^2\theta}=\sin\theta$ and $\cos^2\theta<1$. The bound
$\abs{\cos\theta-(1-\theta^2/2)}\le\frac5{96}\theta^4$ for $\abs\theta\le1$ gives
$\cos\theta\le1-2/b+5/(6b^2)$. Also $Y_0/b<b$ and $Y_0b^{-2}<1$, as $b\ge2(Y_0+1)$ and $b\ge4$.
Write $S_{1,i}=\{\ip{u_i}{Z_\theta}\le b-\ell_i(Z_\theta)/b\}$ and
$S_{2,i}=\{\ip{u_i}{Z_\theta}\le b-\ell_i(X)/b\}$.

(i) $Z_\theta$ has law $\gamma_n$ (\cref{lem:ou-semigroup}(A)(g), with $\rho=\cos\theta$), so the
measure on the right of the theorem equals $\Prob(\bigcap_iS_{1,i})$.

(ii) For sets $S_i,T_i$ and every point,
$\ind{\{\forall i:\,\cdot\in T_i\}}-\sum_i\abs{\ind{S_i}-\ind{T_i}}\le\ind{\{\forall i:\,\cdot\in S_i\}}$
(if some point lies in all $T_i$ but not in $S_{i_0}$, the $i_0$-th summand is $1$). Hence
$\Prob(\bigcap_iS_{1,i})\ge\Prob(\bigcap_iS_{2,i})-\sum_i\E\abs{\ind{S_{1,i}}-\ind{S_{2,i}}}$.

(iii) By \eqref{eq:weighted-step1}, $kb^{-1}\varphi(b)=\varphi(b)/(b\Phibar(b))$ and
\cref{lem:phi}(B)(d),
$\sum_i\E\abs{\ind{S_{1,i}}-\ind{S_{2,i}}}\le\frac{\varphi(b)}{b\Phibar(b)}e^{Y_0}\theta\ell_0\le
(1+b^{-1})e^{Y_0}\theta\ell_0$.

(iv) Apply Step 2 with $\beta_i(g)=b-\ell_i(g)/b$, $c=\cos\theta$, $s=\sin\theta$,
$\varepsilon'=\varepsilon/4$, $v=b+1/2$ and the $T$ of Step 5. If $\ip{u_i}g\le b+1/2$, Step 4 with
$y=\ell_i(g)$ gives $b-\ell_i(g)/b-\cos\theta\ip{u_i}g\ge1/2$, hence
$(\beta_i(g)-\cos\theta\ip{u_i}g)/\sin\theta\ge(1/2)/\sin\theta\ge(1/2)/\theta=\sqrt b/4\ge T$.
With $\Lambda(g)=\sum_i\Phibar((b-\ell_i(g)/b-\cos\theta\ip{u_i}g)/\sin\theta)$ and
$\Omega=\{g:b+1/2<\ip{u_i}g\text{ for some }i\}$, Step 2 gives
$\Prob(\bigcap_iS_{2,i})\ge\int e^{-\Lambda}\,\dd\gamma_n-\varepsilon/4-\gamma_n(\Omega)$.

(v) By \cref{lem:marginals}(A)(b) and \cref{lem:phi}(C)(a),
$\gamma_n(\Omega)\le k\Phibar(b+1/2)\le ke^{-b/2}\Phibar(b)=e^{-b/2}$.

(vi) By Jensen's inequality for the exponential function, $\int e^{-\Lambda}\,\dd\gamma_n\ge
\exp(-\int\Lambda\,\dd\gamma_n)$. By \eqref{eq:weighted-step3}, applied to $\beta_i$, which is
invariant along $u_i$, and by \cref{lem:phi}(D)(c),
$\int\Lambda\,\dd\gamma_n=\sum_i\int\Phibar(b-\ell_i/b)\,\dd\gamma_n\le\sum_i
\frac{b^{-1}+1}{1-Y_0b^{-2}}\Phibar(b)\int e^{\ell_i}\,\dd\gamma_n=(1+\omega)m$, where
$\omega=\omega(b)\ge0$ and $m=k^{-1}\sum_i\int e^{\ell_i}\,\dd\gamma_n$. Since $0\le m\le e^{Y_0}$, and
$e^{-(1+\omega)m}\ge e^{-m}(1-\omega m)\ge e^{-m}-\omega m$ for $m,\omega\ge0$, we get
$\exp(-(1+\omega)m)\ge e^{-m}-\omega e^{Y_0}$.

Collecting (i) to (vi),
\[
\gamma_n\Bigl\{x:\ip{u_i}x\le b-\frac{\ell_i(x)}b\ \forall i\Bigr\}\ge e^{-m}-\omega e^{Y_0}
-\frac\varepsilon4-e^{-b/2}-(1+b^{-1})e^{Y_0}\frac2{\sqrt b}\ell_0\ge e^{-m}-\varepsilon
\]
by Step 5.
\end{proof}

\section{Assembly and the reduction to arbitrary partitions}\label{sec:banded}\label{sec:partitions}

The first step of the assembly is the lower bound for partitions whose cells lie, up to a small total Gaussian
measure, in normal bands at the threshold $b$ with $\Phibar(b)=1/k$ (\cref{thm:banded-partitions}). Each cell is
cut down to its part $A^0_i$ in its band, and the one-band estimate bounds $\Stab\rho{A^0_i}^{1/2}$ from below by
$\Phibar(b)K_0^{1/2}$ times $\Phibar(b)^{-1}\int\ind{A^0_i}V_i\,\dd\gamma$ minus a small error, where
$V_i(x)=e^{\lambda b(\ip{u_i}x-b)}W_i(x)^\lambda$ and $W_i$ is the H\"older-dual density of the tilted fibre
average of $A^0_i$. It remains to bound $\sum_i\int\ind{A^0_i}V_i\,\dd\gamma$ from below for every partition. The
cells are disjoint, so at each point at most one term is present, and the bound must come from the competition
of the cells for the space. The two factors of $V_i$ are chosen for this. The tilt $e^{\lambda b(\ip{u_i}x-b)}$
turns a level of $V_i$ into a curved half-space: $\ip{u_i}x\le b-\log(cW_i(x))/b$ implies $V_i(x)\ge c^{-\lambda}$.
At the discrete levels $c(j)^{-\lambda}$, $c(j)=jB/J$, the set $\Lev_j$ of the points $x$ with
$\ip{u_i}x\le b-\ell_i(x)/b$ for every $i$, $\ell_i=\log(c(j+1)W_i)$, is an intersection of $k$ curved half-spaces,
and a point of $\Lev_j$ that lies in $A^0_i$ has $V_i\ge c(j+1)^{-\lambda}$. The layer-cake sum therefore bounds
$\sum_i\int\ind{A^0_i}V_i\,\dd\gamma$ from below by the weighted sum of the measures $\gamma(\Lev_j)$, less the
measure of the points that lie in no $A^0_i$. The smoothness and invariance of $W_i$ are the hypotheses of
\cref{thm:weighted-thresholds}, and the normalisation $\int W_i\,\dd\gamma=1$ makes its intensity
$k^{-1}\sum_i\int e^{\ell_i}\,\dd\gamma$ equal to the level $c(j+1)$ for every partition. So
$\gamma(\Lev_j)\ge e^{-c(j+1)}-\varepsilon$, and the layer-cake sum is a Riemann--Stieltjes sum for
$\int_0^\infty e^{-c}\,\dd(c^{-\lambda})=\Gamma(1/(1+\rho))$. The Cauchy--Schwarz inequality then turns the
bound on the sum of square roots into the bound on $\sum_i\Stab\rho{A_i}$. The tolerance $\varepsilon$ is fixed
before $L$, and $k_0$ after $L$.

\begin{theorem}\label{thm:banded-partitions}
Let $\rho\in\R$ with $-1<\rho<0$ and let $\eta\in\R$ with $\eta>0$. There is $\varepsilon\in\R$ with
$\varepsilon>0$ such that for every $L\in\R$ with $L>0$ there is $k_0\in\N$ with the following
property. For all $k,d\in\N$, every family $(A_i)_{i<k}$ of subsets of $\R^d$, every family
$(u_i)_{i<k}$ of vectors of $\R^d$ and every $b\in\R$: if $k_0\le k$, $(A_i)_{i<k}$ is a partition of
$\R^d$, $\nrm{u_i}=1$ for every $i$, $\Phibar(b)=1/k$ and
\[
\sum_i\gamma_d\bigl(A_i\setminus\Band{u_i}bL\bigr)\le\varepsilon,
\]
then $(1-\eta)\,\ck k(\rho)\le\sum_i\Stab\rho{A_i}$.
\end{theorem}

\begin{proof}
We use $\sigma$ and $\lambda=\rho/(1+\rho)<0$ of \cref{sec:defs-notation}, and write $p=\lamb=-\lambda>0$,
so that $p+1=1/(1+\rho)$; we put $\Gamma_a=\Gamma(1/(1+\rho))>0$ and $\eta_1=\min(\eta,1)\in(0,1]$.

\emph{Step 1: the choice of $\varepsilon$.} The function $f(c)=p\,e^{-c}c^{p-1}$ is integrable on $(0,\infty)$
with integral $p\,\Gamma(p)=\Gamma_a$ (Euler's integral), so there is $B>0$ with
$\int_0^Bf\ge(1-\eta_1/16)\Gamma_a$. Choose $J\in\N$ with $J>16B/\eta_1$ and put $\delta_0=B/J\in(0,\eta_1/16]$.
On $[j\delta_0,(j+1)\delta_0]$, $e^{-c}\le e^{-j\delta_0}=e^{\delta_0}e^{-(j+1)\delta_0}$, so
$e^{-\delta_0}\int_{j\delta_0}^{(j+1)\delta_0}f\le\bigl(((j+1)\delta_0)^p-(j\delta_0)^p\bigr)e^{-(j+1)\delta_0}$.
Summing over $j<J$, and using $(1-\eta_1/8)\le(1-\eta_1/16)^2$ and $1-\eta_1/16\le1-\delta_0\le e^{-\delta_0}$,
\begin{equation}\label{eq:banded-riemann}
\Bigl(1-\frac{\eta_1}8\Bigr)\Gamma_a\le\sum_{j<J}\Bigl(\Bigl(\frac{(j+1)B}J\Bigr)^p-\Bigl(\frac{jB}J\Bigr)^p\Bigr)
\exp\Bigl(-\frac{(j+1)B}J\Bigr).
\end{equation}
Put $Y=B^p>0$ and $\varepsilon=\eta_1\Gamma_a/(16Y)>0$. Let $L>0$.

\emph{Step 2: the choice of $k_0$.} \Cref{thm:sqrt-lower}(A) with $\rho$, $L$ and the tolerance
$\eta_1\Gamma_a/16>0$ gives $s\in(0,1)$, $\delta\in(0,1]$ and $b_1$ such that every $b\ge b_1$ has
$b\ge1$ and $2L\le b^2$, together with the lower bound of that theorem for all $b\ge b_1$. Put
\[
H=4e^{(1-\lambda)L},\quad m_1=\Bigl(\frac\delta{H+1}\Bigr)^{1+\rho}>0,\quad
m_2=\Bigl(\frac{H+1}\delta\Bigr)^{1+\rho},\quad C_1=m_2\,\frac{\abs s}{\sqrt{1-s^2}}\ge0,
\]
\[
Y_0=\abs{\log(B/J)}+\abs{\log B}+\bigl(\abs{\log m_1}+\abs{\log m_2}\bigr)\ge0 .
\]
\Cref{thm:weighted-thresholds} with $Y_0$, $\ell_0=C_1/m_1\ge0$ and $\varepsilon$ gives $b_2$. For
every $k\in\N$ with $k\ge2$ there is $b_k$ with $\Phibar(b_k)=1/k$ (\cref{lem:thresholds}(b)); for $k<2$ put
$b_k=0$. Then $b_k\to\infty$ (\cref{lem:thresholds}(e)) and
$\Gamma_a^2e^{\lambda b_k^2}/(\sigma k\,\ck k(\rho))\to1$ (\cref{lem:normalisation}(iii)), so there is $k_0$ such
that every $k\ge k_0$ has $k\ge2$, $b_k\ge\max(b_1,b_2)$ and
$\Gamma_a^2e^{\lambda b_k^2}/(\sigma k\,\ck k(\rho))\ge1-\eta_1/4$.

\emph{Step 3: the cells in their bands.} Let $k,d,(A_i),(u_i),b$ satisfy the hypotheses. Since
$\Phibar(b)=1/k=\Phibar(b_k)$ and $\Phibar$ is strictly decreasing (\cref{lem:thresholds}(a)),
$b=b_k$; so $b\ge b_1$, $b\ge b_2$, $b\ge1$, $2L\le b^2$, and $\Phibar(b)\,k=1$. Put
$A^0_i=A_i\cap\Band{u_i}bL$. These sets are measurable (\cref{lem:ou-semigroup}(E)), contained in
$\Band{u_i}bL$, and pairwise disjoint. Let $h_i=\htil{\rho,b,u_i,A^0_i}$. By \cref{thm:sqrt-lower}(C), $h_i$ is
measurable, $h_i(x)\in[0,H]$ and $h_i(x+\tau u_i)=h_i(x)$ for all $x$ and $\tau$. Let
$W_i=\Wd{1+\rho}s\delta{h_i}$. Since $1+\rho\ge0$, $s\in(-1,1)$ and $\delta\in(0,1]$, \cref{thm:dual-bound}(B) gives
$W_i(x)\in[m_1,m_2]$, $W_i$ differentiable with $\nrm{DW_i(x)}\le C_1$, $W_i(x+\tau u_i)=W_i(x)$, and
$\int W_i\,\dd\gamma=1$. Put
\[
V_i(x)=e^{\lambda b(\ip{u_i}x-b)}\,W_i(x)^\lambda,\qquad
Q_i=\frac1{\Phibar(b)}\int\ind{A^0_i}V_i\,\dd\gamma,\qquad K_0=\frac{e^{\lambda b^2}}\sigma\ge0 .
\]
\Cref{thm:sqrt-lower}(A), applied to $b\ge b_1$, $u_i$ and $A^0_i$, states
\begin{equation}\label{eq:banded-sqrt}
\Phibar(b)\sqrt{K_0}\,\bigl(Q_i-\eta_1\Gamma_a/16\bigr)\le\sqrt{\Stab\rho{A^0_i}}\qquad(i<k).
\end{equation}

\emph{Step 4: the layer cake.} For $j\in\N$ put $c(j)=jB/J$ and $y(j)=c(j)^p$; $y$ is nondecreasing,
$y(0)=0$, $y(J)=Y$, and $c(j+1)\in[B/J,B]$ for $j<J$. Let
\[
\Lev_j=\Bigl\{x\in\R^d:\ip{u_i}x\le b-\frac{\log\bigl(c(j+1)W_i(x)\bigr)}b\text{ for all }i<k\Bigr\},
\]
which is measurable, as $W_i$ is continuous. Each $V_i$ is measurable and positive, and
$\ind{A^0_i}V_i\le e^{-\lambda L}m_1^\lambda$, by \cref{thm:sqrt-lower}(C)(ii) and $W_i\ge m_1>0$, $\lambda\le0$.
If $x\in A^0_i\cap\Lev_j$, then $b(\ip{u_i}x-b)\le-\log c(j+1)-\log W_i(x)$, and multiplying by $\lambda<0$ and
exponentiating gives $y(j+1)=c(j+1)^{-\lambda}\le V_i(x)$. Put $\Delta_j=y(j+1)-y(j)\ge0$ and
$E=\{x:x\notin A^0_i\text{ for all }i\}$. For $x\in E$, $\sum_{j<J}\Delta_j\ind{\Lev_j}(x)\le y(J)=Y$. For $x\in
A^0_{i_0}$, with $i_0$ unique by disjointness, $\ind{\Lev_j}(x)\le\ind{\{y(j+1)\le V_{i_0}(x)\}}$; as $y$ is
nondecreasing, the indices $j<J$ with $y(j+1)\le V_{i_0}(x)$ form an initial segment, over which the sum of the
$\Delta_j$ telescopes to at most $V_{i_0}(x)$. So
$\sum_{j<J}\Delta_j\ind{\Lev_j}-Y\ind E\le\sum_i\ind{A^0_i}V_i$ pointwise, and integrating the bounded measurable
functions,
\begin{equation}\label{eq:banded-layer}
\sum_{j<J}\Delta_j\,\gamma(\Lev_j)-Y\gamma(E)\le\sum_i\int\ind{A^0_i}V_i\,\dd\gamma .
\end{equation}

\emph{Step 5: the level sets.} Let $j<J$ and $\ell_i(x)=\log(c(j+1)W_i(x))$. As $c(j+1)\in[B/J,B]$ and
$W_i(x)\in[m_1,m_2]$, $\abs{\ell_i(x)}\le Y_0$; $\ell_i$ is differentiable with
$D\ell_i(x)=DW_i(x)/W_i(x)$, so $\nrm{D\ell_i(x)}\le C_1/m_1$; and $\ell_i$ is invariant along $u_i$. Since
$b\ge b_2$, $\Phibar(b)=1/k$ and $\int e^{\ell_i}\,\dd\gamma=c(j+1)\int W_i\,\dd\gamma=c(j+1)$ for every $i$,
\cref{thm:weighted-thresholds} gives $e^{-c(j+1)}-\varepsilon\le\gamma(\Lev_j)$.

\emph{Step 6: the sum of the linear functionals.} Every point lies in some $A_i$, and a point of $E$ in $A_i$ lies
in $A_i\setminus\Band{u_i}bL$; so $\gamma(E)\le\sum_i\gamma(A_i\setminus\Band{u_i}bL)\le\varepsilon$ and
$Y\gamma(E)\le\eta_1\Gamma_a/16$. By Step 5, and since $\sum_{j<J}\Delta_j=Y$ and $\varepsilon Y=\eta_1\Gamma_a/16$, the left-hand
side of \eqref{eq:banded-layer} is at least $\sum_{j<J}\Delta_je^{-c(j+1)}-\eta_1\Gamma_a/8$, and the sum is that
of \eqref{eq:banded-riemann}. Hence
\begin{equation}\label{eq:banded-sum}
\Bigl(1-\frac{\eta_1}4\Bigr)\Gamma_a\le\sum_i\int\ind{A^0_i}V_i\,\dd\gamma .
\end{equation}

\emph{Step 7: Cauchy--Schwarz.} Since $\Phibar(b)k=1$, $(\sum_iQ_i)/k=\sum_i\int\ind{A^0_i}V_i\,\dd\gamma$. Put
$X=(\sum_iQ_i)/k-\eta_1\Gamma_a/16$; by \eqref{eq:banded-sum}, $X\ge(1-5\eta_1/16)\Gamma_a\ge0$. Summing
\eqref{eq:banded-sqrt} over $i$ gives $\sqrt{K_0}\,X\le\sum_i\Stab\rho{A^0_i}^{1/2}$. The numbers
$\Stab\rho{A^0_i}$ are nonnegative (\cref{lem:ou-semigroup}(E)), so the Cauchy--Schwarz inequality and squaring give
$K_0X^2\le k\sum_i\Stab\rho{A^0_i}\le k\sum_i\Stab\rho{A_i}$, by monotonicity (\cref{lem:ou-semigroup}(E);
$A^0_i\subseteq A_i$). As $(1-5\eta_1/16)^2=1-5\eta_1/8+25\eta_1^2/256$, $(1-5\eta_1/8)\Gamma_a^2\le X^2$, and
\[
\Bigl(1-\frac{5\eta_1}8\Bigr)\frac{\Gamma_a^2K_0}k\le\sum_i\Stab\rho{A_i} .
\]

\emph{Step 8: conclusion.} $\ck k(\rho)>0$, since $\Gamma_a$, $k^{-(1-\rho)/(1+\rho)}$, the real power of
$4\pi\log k>0$ and $\sqrt{1-\rho^2}$ are positive (\cref{def:simplex-constant}). The choice of $k_0$ gives
$(1-\eta_1/4)\ck k(\rho)\le\Gamma_a^2K_0/k$, and $(1-5\eta_1/8)(1-\eta_1/4)=1-7\eta_1/8+5\eta_1^2/32\ge1-\eta$ with
$1-5\eta_1/8\ge0$. Therefore
\[
(1-\eta)\ck k(\rho)\le\Bigl(1-\frac{5\eta_1}8\Bigr)\Bigl(1-\frac{\eta_1}4\Bigr)\ck k(\rho)
\le\Bigl(1-\frac{5\eta_1}8\Bigr)\frac{\Gamma_a^2K_0}k\le\sum_i\Stab\rho{A_i}. \qedhere
\]
\end{proof}

The lower bound over all partitions is derived from the statement of \cref{thm:band}
(\cref{thm:a-implies-lower}). The proof works at the threshold $\Phibar(b)=1/k$ and may assume that the total
noise stability is below a fixed multiple of $\ck k$. Each cell is then placed in a normal band at $b$ up to a part
of its measure that is small or bounded by a multiple of its noise stability: cells of measure far below $1/k$ are
controlled by their total measure, and cells of measure far above $1/k$, and cells whose noise stability is far
above that of a half-space of the same measure, are controlled by \cref{thm:borell-neg} and
\cref{cor:borell-loss}(B)(ii). Every other cell lies, up to a small fraction of its measure, in a normal band by
\cref{thm:band}, applied at the threshold of the cell, and this band lies in a band at the common threshold $b$.
\Cref{thm:banded-partitions} then gives the bound.

\begin{theorem}\label{thm:a-implies-lower}
Assume the statement of \cref{thm:band}: for every $\rho\in\R$ with $-1<\rho<0$, every $C\in\R$ and
every $\varepsilon\in\R$ with $\varepsilon>0$ there are $L,p_0\in\R$ with $p_0>0$ such that for every
$d\in\N$, every measurable $A\subseteq\R^d$ and every $b\in\R$, writing $p=\gamma_d(A)$: if $0<p$,
$p\le p_0$, $\Phibar(b)=p$ and $\Stab\rho A\le C\,\Stab\rho{\hs wb}$ for every $w\in\R^d$ with $\nrm w=1$,
then there is $u\in\R^d$ with $\nrm u=1$ and $\gamma_d(A\setminus\Band ubL)\le\varepsilon p$.

Then for every $\rho\in\R$ with $-1<\rho<0$ and every $\varepsilon\in\R$ with $\varepsilon>0$ there is
$k_0\in\N$ such that for all $k,d\in\N$ with $k_0\le k$ and every partition $(A_i)_{i<k}$ of $\R^d$,
\[
(1-\varepsilon)\,\ck k(\rho)\le\sum_i\Stab\rho{A_i}.
\]
\end{theorem}

\begin{proof}
Let $\rho\in(-1,0)$ and $\varepsilon>0$. We use $\sigma$ and $\lambda=\rho/(1+\rho)<0$ of
\cref{sec:defs-notation}, and $\Gamma_a=\Gamma(1/(1+\rho))>0$. The constants are chosen in this order:
$\varepsilon_d$, $c_0$, $R$, $c_1$ and $C_1$ depend only on $\rho$ and $\varepsilon$; $L'$ and $p_0$ on $\rho$,
$C_1$ and $\varepsilon_d$; $L$ on $L'$ and $R$; $k_3$ on $\rho$, $\varepsilon$ and $L$; and $k_0$ on all of them.
None depends on $d$ or on the partition.

\emph{Step 1: constants.} \Cref{thm:banded-partitions} with $\eta=\varepsilon$ gives
$\varepsilon_d>0$, and \cref{cor:borell-loss}(B)(ii) gives $c_0>0$ with
$c_0\Phibar(t)^2e^{\lambda t^2}\le\HS\rho{\Phibar(t)}$ for all $t\ge1$. Put
\[
R=\max\Bigl(1,\frac4{\varepsilon_d},\frac{8\Gamma_a^2}{\sigma c_0\varepsilon_d}\Bigr),\qquad
c_1=\frac{c_0e^{\lambda(2\log R+1)}}{R^2}>0,\qquad
C_1=\max\Bigl(1,\frac{8\Gamma_a^2R}{\sigma c_1\varepsilon_d}\Bigr),
\]
so that $R\ge1$, $\log R\ge0$ and $C_1>0$. The assumption with $\rho$, $C=C_1$ and $\varepsilon_d/4>0$
gives $L'$ and $p_0>0$. Put $L=2\abs{L'}+(\log R+1)>0$; \cref{thm:banded-partitions} with this $L$
gives $k_3$.

\emph{Step 2: the choice of $k_0$.} For $k\ge2$ let $b_k$ satisfy $\Phibar(b_k)=1/k$, and put $b_k=0$ for $k<2$;
then $b_k\to\infty$ (\cref{lem:thresholds}) and $\Gamma_a^2e^{\lambda b_k^2}/(\sigma k\,\ck k(\rho))\to1$
(\cref{lem:normalisation}(iii)). Choose $k_0'$ such that every $k\ge k_0'$ has $b_k\ge2+2(\log R+1)$,
$\Gamma_a^2e^{\lambda b_k^2}/(\sigma k\,\ck k(\rho))\ge1/2$ and
$k\ge R/\min(p_0,1/2)+2\Gamma_a^2/\sigma+2$, and put $k_0=\max(k_0',k_3)$.

\emph{Step 3: threshold relocation.} Let $b>0$, $R\ge1$ with $(\log R+1)^2\le2b^2$, and let $t,q$ satisfy
$\Phibar(t)=q$ and $\Phibar(b)/R\le q\le R\,\Phibar(b)$. Then
\begin{equation}\label{eq:partitions-relocation}
b-(\log R+1)/b\le t\le b+(\log R)/b .
\end{equation}
Indeed, for $y=-(\log R+1)/b\le0$ we have $-by-y^2/2\ge\log R$, since $y^2\le2$, so
$R\,\Phibar(b)\le\Phibar(b+y)$ by \cref{lem:phi}(C)(b), and $\Phibar(t)\le\Phibar(b+y)$ gives $t\ge b+y$, as
$\Phibar$ is strictly decreasing (\cref{lem:thresholds}). For $y=(\log R)/b\ge0$, \cref{lem:phi}(C)(a) gives
$\Phibar(b+y)\le\Phibar(b)/R\le\Phibar(t)$, hence $t\le b+y$.

\emph{Step 4: reduction to a small total noise stability.} Let $k\ge k_0$, $d\in\N$ and let $(A_i)$ be a
partition of $\R^d$. Then $k\ge2$. Put $b=b_k$ and $p=1/k$, so $\Phibar(b)=p>0$, $b\ge2$ and
$b\ge2(\log R+1)$; hence $(\log R+1)^2\le b^2\le2b^2$ and $(\log R+1)/b\le b/2$. Put $K=e^{\lambda b^2}\in(0,1]$ and
$M=2\Gamma_a^2Kp/\sigma$. Since $\ck k(\rho)>0$ (Step 8 of the proof of \cref{thm:banded-partitions}), the choice
of $k_0$ gives $\ck k(\rho)\le M$. If $M\le\sum_i\Stab\rho{A_i}$, then
$(1-\varepsilon)\ck k(\rho)\le M\le\sum_i\Stab\rho{A_i}$ and we are done. Assume from now on that
$\sum_i\Stab\rho{A_i}<M$. Since $K\le1$ and $2\Gamma_a^2/\sigma<k$, $M<1$. If $d=0$, the single point of $\R^0$
lies in some cell, which is then $\R^0$ and has noise stability $1$, and the other terms are nonnegative
(\cref{lem:ou-semigroup}(E)), so $\sum_i\Stab\rho{A_i}\ge1>M$; hence $d\ne0$, and we fix $e\in\R^d$ with $\nrm e=1$.

From $k\ge R/\min(p_0,1/2)$ we get $Rp\le p_0$ and $Rp\le1/2$, and $p/R\le Rp$. Choose $t_R$ with
$\Phibar(t_R)=Rp$ (\cref{lem:thresholds}). By \eqref{eq:partitions-relocation} with $q=Rp$,
$t_R\ge b-(\log R+1)/b\ge b/2\ge1$; and $t_R\le b$ since $\Phibar(b)\le\Phibar(t_R)$. The choice of $c_0$ at $t_R$
and $\lambda b^2\le\lambda t_R^2$ give
\begin{equation}\label{eq:partitions-HR}
c_0(Rp)^2K\le\HS\rho{Rp}.
\end{equation}
Put $\alpha_*=1/(c_0RpK)+R/(C_1c_1pK)\ge0$.

\emph{Step 5: each cell.} We show that for every $i<k$ there is $u_i\in\R^d$ with $\nrm{u_i}=1$ and
\begin{equation}\label{eq:partitions-cell}
\gamma_d\bigl(A_i\setminus\Band{u_i}bL\bigr)\le\frac{\varepsilon_d}4\,q+\frac pR+\alpha_*\Stab\rho{A_i},
\qquad q=\gamma_d(A_i).
\end{equation}
Here $0\le q\le1$, $\Stab\rho{A_i}\ge0$ (\cref{lem:ou-semigroup}(E)(i)), $\HS\rho q\le\Stab\rho{A_i}$
(\cref{thm:borell-neg}(A), as $\rho\in(-1,0]$), and $\gamma_d(A_i\setminus\Band ubL)\le q$ for every $u$; all three terms
on the right of \eqref{eq:partitions-cell} are nonnegative.

(a) If $q<p/R$, take $u_i=e$; the left-hand side is at most $q<p/R$.

(b) If $q>Rp$, take $u_i=e$. Then $\theta=Rp/q\in[0,1]$. By the convexity of $\HS\rho\cdot$ on $[0,1]$
(\cref{thm:borell-neg}(B)(i)) and $\HS\rho0=0$ (\cref{prop:plackett}(E)(a)),
$\HS\rho{Rp}\le\theta\,\HS\rho q\le\theta\,\Stab\rho{A_i}$. With \eqref{eq:partitions-HR},
$c_0(Rp)^2K\le Rp\,\Stab\rho{A_i}/q$, hence $q\le\Stab\rho{A_i}/(c_0RpK)\le\alpha_*\Stab\rho{A_i}$.

(c) Otherwise $p/R\le q\le Rp$, so $0<q\le1/2$; choose $t$ with $\Phibar(t)=q$ (\cref{lem:thresholds}). By
\eqref{eq:partitions-relocation}, $b-(\log R+1)/b\le t\le b+(\log R)/b$. Hence $t\ge b/2\ge1$, so $b\le2t$, and
$b\abs{t-b}\le\log R+1$. Next, $(\log R)/b\le1$, so $t^2\le b^2+2\log R+1$ and, as $\lambda<0$,
$Ke^{\lambda(2\log R+1)}\le e^{\lambda t^2}$. With $(p/R)^2\le q^2$ and the choice of $c_0$ at $t$,
\[
c_1p^2K=c_0\Bigl(\frac pR\Bigr)^2Ke^{\lambda(2\log R+1)}\le c_0q^2e^{\lambda t^2}\le\HS\rho q .
\]
(c1) Suppose $\Stab\rho{A_i}\le C_1\HS\rho q$. For every $w\in\R^d$ with $\nrm w=1$,
\cref{prop:plackett}(C), (D) and $\Phibar=1-\Phi$ (\cref{def:gaussian}) give
$\Stab\rho{\hs wt}=\HS\rho{\Phibar(t)}=\HS\rho q$, so $\Stab\rho{A_i}\le C_1\Stab\rho{\hs wt}$. Since $A_i$ is
measurable, $0<q\le Rp\le p_0$ and $\Phibar(t)=q$, the assumption (with $C_1$ and $\varepsilon_d/4$, at the
threshold $t$) gives $u_i$ with $\nrm{u_i}=1$ and $\gamma_d(A_i\setminus\Band{u_i}t{L'})\le(\varepsilon_d/4)q$. Let
$x\in\Band{u_i}t{L'}$, so $\abs{t(\ip{u_i}x-t)}\le\abs{L'}$. Then
$\abs{b(\ip{u_i}x-b)}\le b\abs{\ip{u_i}x-t}+b\abs{t-b}\le2\abs{t(\ip{u_i}x-t)}+\log R+1\le L$, so
$\Band{u_i}t{L'}\subseteq\Band{u_i}bL$ and $\gamma_d(A_i\setminus\Band{u_i}bL)\le(\varepsilon_d/4)q$.

(c2) Otherwise $C_1c_1p^2K\le C_1\HS\rho q<\Stab\rho{A_i}$. Since $q\le Rp$,
$q\,C_1c_1pK\le R\,C_1c_1p^2K<R\,\Stab\rho{A_i}$, so $q\le\alpha_*\Stab\rho{A_i}$; take $u_i=e$.

\emph{Step 6: summation.} The cells are measurable, pairwise disjoint and cover $\R^d$, so
$\sum_i\gamma_d(A_i)=1$. Summing \eqref{eq:partitions-cell}, with $kp/R=1/R$, $\alpha_*\ge0$ and
$\sum_i\Stab\rho{A_i}<M$,
\[
\sum_i\gamma_d\bigl(A_i\setminus\Band{u_i}bL\bigr)\le\frac{\varepsilon_d}4+\frac1R+\alpha_*M,\qquad
\alpha_*M=\frac{2\Gamma_a^2}{\sigma c_0R}+\frac{2\Gamma_a^2R}{\sigma C_1c_1}.
\]
By the choice of $R$ and $C_1$, each of $1/R$, $2\Gamma_a^2/(\sigma c_0R)$ and $2\Gamma_a^2R/(\sigma C_1c_1)$ is at
most $\varepsilon_d/4$, so the sum is at most $\varepsilon_d$. Since $k\ge k_3$, $\Phibar(b)=1/k$ and $\nrm{u_i}=1$,
\cref{thm:banded-partitions} gives $(1-\varepsilon)\ck k(\rho)\le\sum_i\Stab\rho{A_i}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:simplex}}{Theorem 1.2}}\label{sec:partitions-proof}

\begin{proof}[Proof of \cref{thm:simplex}]
Let $\rho\in(-1,0)$ and $\varepsilon>0$. \Cref{prop:simplex-value}, applicable since
$(-1,0)\subseteq(-1,1)$, gives $k_1$. The statement of \cref{thm:band} holds, by its proof in
\cref{sec:band-proof}, so \cref{thm:a-implies-lower} applies and gives $k_2$. Let $k_0=\max(k_1,k_2)$
and $k,d\in\N$ with $k_0\le k$. Part (a) of \cref{thm:simplex} is \cref{thm:a-implies-lower} for $k\ge k_2$.
If $k\le d+1$, part (b) is \cref{prop:simplex-value} for $k\ge k_1$.
\end{proof}

\section{Further consequences}\label{sec:consequences}

For a centred Gaussian vector $X=(X_i)_{i<m}$ of $\R^m$ whose covariance matrix $R$ has unit diagonal
and is such that $R-J/m$ is positive semidefinite, $J$ the matrix all of whose entries are $1$, Mulgund
\cite[Theorem~2.1 and eqs.~(2)--(3)]{Mulgund2026} shows that
$\Prob\{\max_iX_i\le c\}\ge\Phi(c)^m$ for every real $c$. The comparison of \cref{thm:poisson}(b)
gives, at the threshold $\Phibar(b)=1/k$, a lower bound for the probability that $k$ arbitrarily
correlated standard normal projections stay below $b$.

\begin{corollary}\label{cor:max-projections}
Let $\varepsilon\in\R$ with $\varepsilon>0$. There is $k_0\in\N$ such that for every $k\in\N$ with
$k_0\le k$, every $b\in\R$ with $\Phibar(b)=1/k$, every $d\in\N$ and every family $(u_i)_{i<k}$ of
vectors of $\R^d$ with $\nrm{u_i}=1$ for all $i$,
\[
e^{-1}-\varepsilon\le\gamma_d\bigl\{x:\ip{u_i}x\le b\text{ for all }i<k\bigr\}.
\]
\end{corollary}

\begin{proof}
Let $T$ be given by \cref{thm:poisson}(b), in its second form, for $\varepsilon$. Since $\Phibar(T)>0$
(\cref{lem:thresholds}(a)), choose $k_0\in\N$ with $k_0>1/\Phibar(T)$. Let $k\ge k_0$ and
$\Phibar(b)=1/k$. Then $k>0$ and $1/\Phibar(T)<k$, so $\Phibar(b)=1/k<\Phibar(T)$, and
\cref{lem:thresholds}(a) gives $T\le b$. Applying \cref{thm:poisson}(b) with $n=k$ and $z_i=b$ for
all $i$, and $\sum_{i<k}\Phibar(b)=k\cdot(1/k)=1$, gives the claim.
\end{proof}

\section{Open questions}\label{sec:open}

Throughout, $\rho\in(-1,0)$ is fixed, partitions are partitions of $\R^d$ into $k$ measurable
sets, and $v\colon\{0,\dots,k-1\}\to\R^d$ is a regular simplex (\cref{def:partition}).

\begin{enumerate}[label=(\arabic*)]
\item Is there $k_0$ such that for all $k\ge k_0$ and $d$ with $k\le d+1$, every partition
$(A_i)_{i<k}$ of $\R^d$ and every regular simplex $v$ satisfy
$\sum_{i<k}\Stab\rho{A_i}\ge\sum_{i<k}\Stab\rho{\Cell vi}$?
\item What is the order, as $k\to\infty$, of the least $\varepsilon_k\ge0$ such that
$\sum_{i<k}\Stab\rho{A_i}\ge(1-\varepsilon_k)\ck k$ for every $d$ and every partition $(A_i)_{i<k}$
of $\R^d$?
\end{enumerate}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{The value of the standard simplex partition}\label{sec:simplex}

This appendix computes the noise stability of the simplex cells of a regular simplex to first order as
$k\to\infty$, for every $\rho\in(-1,1)$ (\cref{prop:simplex-value}); for $-1<\rho<0$ this is part (b) of
\cref{thm:simplex}. The common-winner calculation (\cref{lem:simplex-law}) writes $\sum_i\Stab\rho{\Cell vi}$ as
$k$ times the integral $\In{k-1}$ of the $(k-1)$-st power of the lower orthant probability. After a truncation
(\cref{lem:truncation}) and the substitution $x=b+s/b$ at the threshold $\Phibar(b)=1/k$
(\cref{lem:substitution}), the integrand converges to a product of two integrable functions $e^{-as-e^{-s}}$, each
of integral $\Gamma(a)$, where $a=1/(1+\rho)$ (\cref{lem:gumbel,lem:gamma-dominated}), and
\cref{lem:normalisation} identifies the normalisation with $\ck k$.

Throughout, for $\rho\in\R$ we write $\sigma=\sqrt{1-\rho^2}$ and $\lambda=\rho/(1+\rho)$. For $k\in\N$ let
$(e_j)_{j<k}$ be the standard basis of $\R^k$ and $\Cell ei$ the standard cells
$\{f\in\R^k:f_j\le f_i\text{ for all }j,\ f_j<f_i\text{ for all }j<i\}$. For $t\in\R^k$ put
$\bar t=(\sum_{l<k}t_l)/k$; for a family $v=(v_j)_{j<k}$ in $\R^d$ and $x\in\R^d$ put
$Vx=(\ip{v_j}x)_{j<k}\in\R^k$, and for $g\in\R^k$ put $Pg=(g_j-\bar g)_{j<k}$. For $\rho,c\in\R$ and $n\in\N$ put
\[
\begin{aligned}
\In n(\rho)&=\int\!\!\int\Jlo\rho(g,\rho g+\sigma h)^n\,\dd\gamma_1(h)\,\dd\gamma_1(g),\\
\In n^{c}(\rho)&=\int\!\!\int\ind{[c,\infty)}(g)\,\ind{[c,\infty)}(\rho g+\sigma h)\,
\Jlo\rho(g,\rho g+\sigma h)^n\,\dd\gamma_1(h)\,\dd\gamma_1(g).
\end{aligned}
\]
By \cref{prop:plackett}(B)(v), for $\rho^2<1$, $\Jlo\rho(x,y)$ is the probability that $X\le x$ and
$\rho X+\sigma X'\le y$ for independent standard normal $X$ and $X'$.

\begin{lemma}\label{lem:simplex-law}
\begin{enumerate}[label=(\Alph*)]
\item Let $d,k\in\N$ and let $v=(v_j)_{j<k}$ be a family of vectors of $\R^d$.
\begin{enumerate}[label=(\roman*)]
\item If $m\le d$, then the vectors $e_a$ of the standard basis of $\R^d$ with $a<m$ satisfy
$\ip{e_a}{e_b}=\delta_{ab}$ for $a,b<m$.
\item If $2\le k\le d+1$, there is a regular simplex $(w_i)_{i<k}$ in $\R^d$.
\item Every simplex cell $\Cell vi$ is measurable.
\item If $k\ne0$ and $v$ is a regular simplex, then the image of $\gamma_d$ under $x\mapsto Vx$ equals
the image of $\gamma_k$ under $g\mapsto Pg$.
\item If $k\ne0$ and $v$ is a regular simplex, then for every $\rho\in\R$
\[
\sum_i\Stab\rho{\Cell vi}=\int\!\!\int\sum_i\ind{\Cell ei}(g)\,
\ind{\Cell ei}\bigl(\rho g+\sqrt{1-\rho^2}\,h\bigr)\,\dd\gamma_k(h)\,\dd\gamma_k(g).
\]
\end{enumerate}
\item Let $\rho\in\R$ with $\rho^2<1$ and $n\in\N$.
\begin{enumerate}[label=(\roman*)]
\item For $i,j<n+1$ and $p=(p',p'')\in\R^2$, let $c_{ji}(q)$ for $q=(q',q'')\in\R^2$ be
$\ind{(-\infty,p')}(q')\,\ind{(-\infty,\rho p'+\sigma p'')}(\rho q'+\sigma q'')$ if $j<i$, and
$\ind{(-\infty,p']}(q')\,\ind{(-\infty,\rho p'+\sigma p'']}(\rho q'+\sigma q'')$ otherwise. Then
$\int c_{ji}\,\dd(\gamma_1\otimes\gamma_1)=\Jlo\rho(p',\rho p'+\sigma p'')$.
\item For every $i<n+1$, with $\gamma_1^{\otimes(n+1)}$ the product measure on $\R^{n+1}$,
$\int\!\int\ind{\Cell ei}(g)\,\ind{\Cell ei}(\rho g+\sigma h)\,\dd\gamma_1^{\otimes(n+1)}(h)\,
\dd\gamma_1^{\otimes(n+1)}(g)=\In n(\rho)$.
\item For every $d\in\N$ and every regular simplex $v=(v_i)_{i<n+1}$ in $\R^d$,
$\sum_i\Stab\rho{\Cell vi}=(n+1)\,\In n(\rho)$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
(A)(i) is the orthonormality of the standard basis. (ii) Write $k=m+1$, so $1\le m\le d$, let $u_a=e_a$ for $a<m$,
$S=\sum_{a<m}u_a$, $r=\sqrt{m+1}$ and $c=(1+1/r)/m$, and put $w_a=u_a-cS$ for $a<m$ and $w_m=S/r$. Then
$\ip{w_m}{w_m}=m/r^2=1-1/k$, $\ip{w_m}{w_b}=(1-cm)/r=-1/k$ for $b<m$, and
$\ip{w_a}{w_b}=\delta_{ab}-2c+c^2m=\delta_{ab}-1/k$ for $a,b<m$, since $c^2m-2c=(1/r^2-1)/m=-1/k$. (iii) $\Cell vi$ is
a finite intersection of the closed sets $\{\ip{v_j}x\le\ip{v_i}x\}$ and the open sets $\{\ip{v_j}x<\ip{v_i}x\}$,
$j<i$.

For (iv) and (v) we use three facts, all immediate from the definitions: $x\in\Cell vi$ if and only if
$Vx\in\Cell ei$; $f\in\Cell ei$ if and only if $(f_j-c)_j\in\Cell ei$, for every $c\in\R$; and
$\ip{Vx}t=\ip x{\sum_jt_jv_j}$. For a regular simplex, expanding with $\ip{v_i}{v_j}=\delta_{ij}-1/k$ gives
$\nrm{\sum_jt_jv_j}^2=\sum_jt_j^2-(\sum_jt_j)^2/k=\nrm{Pt}^2$, and $\ip{Pg}t=\ip g{Pt}$ for all $g,t$.

(iv) Both images are finite Borel measures on $\R^k$, and their characteristic functions at $t$ are
$\int e^{\mathrm i\ip x{\sum_jt_jv_j}}\,\dd\gamma_d(x)=e^{-\nrm{\sum_jt_jv_j}^2/2}$ and
$\int e^{\mathrm i\ip g{Pt}}\,\dd\gamma_k(g)=e^{-\nrm{Pt}^2/2}$, which agree.

(v) Let $G(p,q)=\sum_i\ind{\Cell ei}(p)\ind{\Cell ei}(\rho p+\sigma q)$, a measurable function bounded by $k$.
Since $\Stab\rho{\Cell vi}=\int\!\int\ind{\Cell vi}(x)\ind{\Cell vi}(\rho x+\sigma y)\,\dd\gamma_d(y)\,\dd\gamma_d(x)$ and
$V(\rho x+\sigma y)=\rho Vx+\sigma Vy$, the sum over $i$ is $\int\!\int G(Vx,Vy)$. By the change of variables for
image measures in both variables and (iv), this is $\int\!\int G(Pg,Ph)\,\dd\gamma_k(h)\,\dd\gamma_k(g)$, and
$G(Pg,Ph)=G(g,h)$ by the invariance of $\Cell ei$ under subtracting constants, as
$\rho Pg+\sigma Ph=P(\rho g+\sigma h)$.

(B)(i) By Fubini's theorem the integral is the iterated integral over $q'$ and then $q''$, which is one of the two
expressions for $\Jlo\rho(p',\rho p'+\sigma p'')$ in \cref{prop:plackett}(B)(v). (ii) By the definition of the
cells, $\ind{\Cell ei}(f)=\prod_{j}c_j$ with $c_j=\ind{(-\infty,f_i)}(f_j)$ for $j<i$ and
$c_j=\ind{(-\infty,f_i]}(f_j)$ for $j\ge i$. Applied to both factors, with the coordinates
$\omega_j=(g_j,h_j)\in\R^2$, the integrand is $\prod_jc_{ji}(\omega_j)$ with $p=\omega_i$, and $c_{ii}(\omega_i)=1$.
For fixed $\omega_i$ the other $n$ factors depend on distinct coordinates of a product measure, so their integral
is $\Jlo\rho(p',\rho p'+\sigma p'')^n$ by (i); integrating over $p=\omega_i$ gives $\In n(\rho)$. (iii) By (A)(v)
with $k=n+1$, replacing $\gamma_{n+1}$ by $\gamma_1^{\otimes(n+1)}$ in both variables, exchanging the finite sum
with the integrals and applying (ii) to each of the $n+1$ cells.
\end{proof}

\begin{lemma}\label{lem:truncation}
Let $\rho\in\R$ with $-1<\rho<1$, $c\in\R$ and $n\in\N$. Then
$0\le\In n(\rho)-\In n^{c}(\rho)\le2(1-\Phibar(c))^{n+1}$.
\end{lemma}

\begin{proof}
Let $f(x)=\ind{(-\infty,c)}(x)(1-\Phibar(x))^n$. As $0\le\Jlo\rho(x,y)\le1-\Phibar(x)$ and
$\Jlo\rho(x,y)\le1-\Phibar(y)$ (\cref{prop:plackett}(B)(ii),(iii)), pointwise
$0\le(1-\ind{[c,\infty)}(x)\ind{[c,\infty)}(y))\Jlo\rho(x,y)^n\le f(x)+f(y)$. The difference $\In n-\In n^c$ is the
double integral of the middle term at $(x,y)=(g,\rho g+\sigma h)$, and $\rho g+\sigma h$ has the law $\gamma_1$
(\cref{lem:marginals}(D)), so $0\le\In n-\In n^c\le2\int f\,\dd\gamma_1$. Finally $1-\Phibar(x)\le1-\Phibar(c)$ for
$x<c$, so $\int f\,\dd\gamma_1\le\gamma_1((-\infty,c))(1-\Phibar(c))^n=(1-\Phibar(c))^{n+1}$.
\end{proof}

For $\rho,b\in\R$ and $k,n\in\N$ define $F^{(n)}_{k,b}\colon\R^2\to\R$ by
\[
F^{(n)}_{k,b}(s,t)=\Bigl(\frac{k\varphi(b)}b\Bigr)^2
\exp\Bigl(-\frac{s+t}{1+\rho}-\frac{s^2-2\rho st+t^2}{2(1-\rho^2)b^2}\Bigr)\,
\ind{[-b^2/2,\infty)}(s)\,\ind{[-b^2/2,\infty)}(t)\,\Jlo\rho\Bigl(b+\frac sb,b+\frac tb\Bigr)^n .
\]

\begin{lemma}\label{lem:substitution}
Let $\rho\in\R$ with $-1<\rho<1$ and $b\in\R$ with $b>0$.
\begin{enumerate}[label=(\roman*)]
\item For all $s,t\in\R$,
\[
\varphi\Bigl(b+\frac sb\Bigr)\cdot\frac1\sigma\,\varphi\Bigl(\frac{b+t/b-\rho(b+s/b)}\sigma\Bigr)
=\frac{\varphi(b)^2e^{\lambda b^2}}\sigma\,
\exp\Bigl(-\frac{s+t}{1+\rho}-\frac{s^2-2\rho st+t^2}{2(1-\rho^2)b^2}\Bigr).
\]
\item For all $k,n\in\N$, with Lebesgue measure in both variables,
$k^2\sigma e^{-\lambda b^2}\,\In n^{b/2}(\rho)=\int\!\int F^{(n)}_{k,b}(s,t)\,\dd t\,\dd s$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Put $x=b+s/b$ and $y=b+t/b$. Both sides carry the factor $(2\pi)^{-1}\sigma^{-1}$, and the exponent on the left
is $-(x^2-2\rho xy+y^2)/(2(1-\rho^2))$, where
$x^2-2\rho xy+y^2=2(1-\rho)b^2+2(1-\rho)(s+t)+(s^2-2\rho st+t^2)/b^2$. As $-b^2+\lambda b^2=-b^2/(1+\rho)$, this is the
exponent on the right. (ii) For fixed $g$ the affine change of variables $y=\rho g+\sigma h$ (\cref{lem:marginals}(C))
writes the inner integral of $\In n^{b/2}$ against the density $\sigma^{-1}\varphi((y-\rho g)/\sigma)$, and the
outer integral is the Lebesgue integral against $\varphi(g)$. The substitutions $g=b+s/b$ and $y=b+t/b$, with
$\int H(y)\,\dd y=b^{-1}\int H(b+t/b)\,\dd t$, turn the indicators of $[b/2,\infty)$ into those of
$[-b^2/2,\infty)$, and by (i) the integrand multiplied by $k^2\sigma e^{-\lambda b^2}$ is $F^{(n)}_{k,b}$.
\end{proof}

\begin{lemma}\label{lem:gumbel}
Let $\rho\in\R$ with $-1<\rho<1$, let $s,t\in\R$ and let $(b_k)$ be a threshold sequence. Then, as $k\to\infty$,
\[
\Jlo\rho\Bigl(b_k+\frac s{b_k},b_k+\frac t{b_k}\Bigr)^{k-1}\to\exp\bigl(-(e^{-s}+e^{-t})\bigr).
\]
\end{lemma}

\begin{proof}
Let $c=\sqrt{2+2\rho}\in(0,2)$, $\theta=2/c>1$ and $m=\abs{s+t}/c$. For $x\ge\max(1,(m+1)/(\theta-1))$, the
argument $(x+s/x+x+t/x)/c$ is at least $\theta x-m\ge x+1$, and the Mills bounds (\cref{lem:phi}(B)) give
\[
0\le\frac{\Phibar\bigl((x+s/x+x+t/x)/c\bigr)}{\Phibar(x)}\le\frac{x^{-1}+1}{\theta-mx^{-1}}
\exp\Bigl(\frac{x^2-(\theta x-m)^2}2\Bigr)\to0\qquad(x\to\infty),
\]
since $1-\theta^2<0$. Write $x_k=b_k+s/b_k$, $y_k=b_k+t/b_k$ and $w_k=1-\Jlo\rho(x_k,y_k)\in[0,1]$. By
\cref{lem:thresholds}, $b_k\to\infty$, $k\Phibar(x_k)\to e^{-s}$, $k\Phibar(y_k)\to e^{-t}$ and $k\Phibar(b_k)=1$ for
$k\ge2$, so the bound above along $x=b_k$ gives $k\Phibar((x_k+y_k)/c)\to0$. By \cref{prop:plackett}(B)(iii),(iv),
$\Phibar(x_k)+\Phibar(y_k)-\Phibar((x_k+y_k)/c)\le w_k\le\Phibar(x_k)+\Phibar(y_k)$, hence $kw_k\to e^{-s}+e^{-t}$,
and $(1-w_k)^{k-1}\to e^{-\lim kw_k}$, as for every sequence $0\le w_k\le1$ with $kw_k$ convergent.
\end{proof}

\begin{lemma}\label{lem:gamma-dominated}
Let $\rho\in\R$ with $-1<\rho<1$ and let $(b_k)$ be a threshold sequence. For all $s,t\in\R$, as $k\to\infty$,
\[
F^{(k-1)}_{k,b_k}(s,t)\to e^{-s/(1+\rho)}\exp(-e^{-s})\cdot e^{-t/(1+\rho)}\exp(-e^{-t}),
\qquad
\int\!\!\int F^{(k-1)}_{k,b_k}(s,t)\,\dd t\,\dd s\to\Gamma\Bigl(\frac1{1+\rho}\Bigr)^2 .
\]
\end{lemma}

\begin{proof}
Put $a=1/(1+\rho)>0$, $f(s)=e^{-as}\exp(-e^{-s})$ and $D(s)=2e^{1/4}e^{-as}\exp(-e^{-3s/4}/4)$. For $c>0$ the
substitution $y=e^{-s}$ and Euler's integral give $\int_\R e^{-cs}\exp(-e^{-s})\,\dd s=\Gamma(c)$, and the affine
substitution $u=3s/4+\log4$ writes $e^{-cs}\exp(-e^{-3s/4}/4)$ as a constant multiple of
$e^{-(4c/3)u}\exp(-e^{-u})$; so $f$ and $D$ are integrable and $\int f=\Gamma(a)$.

\emph{Pointwise limit.} By \cref{lem:thresholds}, $b_k\to\infty$ and $k\varphi(b_k)/b_k\to1$; the quadratic term of
the exponent tends to $0$, and both indicators equal $1$ for large $k$. With \cref{lem:gumbel}, $F^{(k-1)}_{k,b_k}(s,t)$
tends to $e^{-a(s+t)}\exp(-(e^{-s}+e^{-t}))=f(s)f(t)$.

\emph{Domination.} Let $k\ge2$, $b\ge1$ and $\Phibar(b)=1/k$. Then $0\le k\varphi(b)/b\le1+1/b\le2$ (\cref{lem:phi}(B)),
and the exponential factor is at most $e^{-as}e^{-at}$, as $s^2-2\rho st+t^2=(s-\rho t)^2+(1-\rho^2)t^2\ge0$. By
\cref{prop:plackett}(B)(ii),(iii), $0\le\Jlo\rho(x,y)\le1-(\Phibar(x)+\Phibar(y))/2$, and $1-w\le e^{-w}$ and
$(k-1)/2\ge k/4$ give $\Jlo\rho(x,y)^{k-1}\le\exp(-k\Phibar(x)/4)\exp(-k\Phibar(y)/4)$. For $s\ge-b^2/2$,
$\exp(-k\Phibar(b+s/b)/4)\le e^{1/4}\exp(-e^{-3s/4}/4)$: for $s\ge0$ the right-hand side is at least $1$, and for
$-b^2/2\le s<0$, \cref{lem:phi}(C)(b) gives $k\Phibar(b+s/b)\ge\exp(-s-s^2/(2b^2))\ge e^{-3s/4}$, since
$s^2\le-sb^2/2$. As the indicators vanish unless $s,t\ge-b^2/2$, multiplying the bounds gives $\abs{F^{(k-1)}_{k,b}(s,t)}\le D(s)D(t)$.

\emph{Limit of the integrals.} The functions $F^{(k-1)}_{k,b_k}$ are measurable, since the exponential factor is
continuous, the indicators are those of closed half-lines and $\Jlo\rho$ is measurable (\cref{prop:plackett}(B)(i));
for large $k$, $k\ge2$ and $b_k\ge1$, so they are dominated by the integrable function $D\otimes D$. The dominated
convergence theorem on $\R^2$ gives $\int_{\R^2}F^{(k-1)}_{k,b_k}\to(\int f)^2=\Gamma(a)^2$, and Fubini's theorem
identifies $\int_{\R^2}F^{(k-1)}_{k,b_k}$ with the iterated integral.
\end{proof}

\begin{lemma}\label{lem:normalisation}
\begin{enumerate}[label=(\roman*)]
\item For every $a\in\R$, $\exp\bigl(ax^2+2x-e^{3x^2/8}\bigr)\to0$ as $x\to\infty$.
\item Let $\rho\in\R$ with $-1<\rho$ and let $(b_k)$ be a threshold sequence. Then, as $k\to\infty$,
$k^2\sigma e^{-\lambda b_k^2}\cdot2\bigl(1-\Phibar(b_k/2)\bigr)^k\to0$.
\item Let $\rho\in\R$ with $-1<\rho<1$ and let $(b_k)$ be a threshold sequence. Then, as $k\to\infty$,
\[
\frac{\Gamma(1/(1+\rho))^2\,e^{\lambda b_k^2}}{\sigma k\,\ck k(\rho)}\to1 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(i) For $x\ge1$, $e^{3x^2/8}\ge(3x^2/8)^2/2=9x^4/128$, so $ax^2+2x-e^{3x^2/8}\le x^2(\abs a+2-9x^2/128)\to-\infty$.

(ii) Let $k\ge2$ with $b=b_k\ge1$, which holds for all large $k$ (\cref{lem:thresholds}). By \cref{lem:phi}(B),
$k=1/\Phibar(b)\le(1+b)/\varphi(b)\le e^b\sqrt{2\pi}\,e^{b^2/2}$, so $k^2\le2\pi e^{b^2+2b}$. By \cref{lem:phi}(C)(b)
with $y=-b/2$, $e^{3b^2/8}\le k\Phibar(b/2)$, and with $1-w\le e^{-w}$,
$(1-\Phibar(b/2))^k\le\exp(-e^{3b^2/8})$. As $1-\lambda=1/(1+\rho)$, the term is at most
$4\pi\sigma\exp\bigl(b^2/(1+\rho)+2b-e^{3b^2/8}\bigr)$, which tends to $0$ by (i) along $x=b_k$.

(iii) Let $k\ge2$, so $\log k=-\log\Phibar(b_k)>0$. Unfolding \cref{def:simplex-constant} and using
$-1+(1-\rho)/(1+\rho)=-2\lambda$, the quotient equals $\exp\bigl(\lambda(b_k^2-2\log k+\log\log k+\log(4\pi))\bigr)$,
and $b_k^2-2\log k+\log\log k+\log(4\pi)\to0$ by \cref{lem:thresholds}.
\end{proof}

The next proposition gives the value of the simplex cells to first order; its earlier forms are reported in
\cref{sec:intro-earlier}.

\begin{proposition}\label{prop:simplex-value}
Let $\rho\in\R$ with $-1<\rho<1$ and $\varepsilon\in\R$ with $\varepsilon>0$. There is $k_0\in\N$
such that for all $k,d\in\N$ with $k_0\le k$ and $k\le d+1$: there is a regular simplex $(v_i)_{i<k}$ in
$\R^d$, and every regular simplex $v=(v_i)_{i<k}$ in $\R^d$ satisfies
\[
\Bigl\lvert\sum_i\Stab\rho{\Cell vi}-\ck k(\rho)\Bigr\rvert\le\varepsilon\,\ck k(\rho).
\]
\end{proposition}

\begin{proof}
We have $\sigma>0$ and $\Gamma_a=\Gamma(1/(1+\rho))>0$. For $k\ge2$ let $b_k$ satisfy $\Phibar(b_k)=1/k$
(\cref{lem:thresholds}), and put $b_k=0$ for $k<2$; then $(b_k)$ is a threshold sequence and $b_k\to\infty$. By
\cref{lem:gamma-dominated} and \cref{lem:substitution}(ii) with $n=k-1$, for large $k$,
$k^2\sigma e^{-\lambda b_k^2}\,\In{k-1}^{b_k/2}(\rho)=\int\!\int F^{(k-1)}_{k,b_k}\to\Gamma_a^2$. By
\cref{lem:truncation} with $c=b_k/2$ and $n=k-1$,
$0\le k^2\sigma e^{-\lambda b_k^2}(\In{k-1}(\rho)-\In{k-1}^{b_k/2}(\rho))\le k^2\sigma e^{-\lambda b_k^2}\cdot
2(1-\Phibar(b_k/2))^k$, which tends to $0$ by \cref{lem:normalisation}(ii). Hence
$k^2\sigma e^{-\lambda b_k^2}\In{k-1}(\rho)\to\Gamma_a^2$, and multiplying by the quotient of
\cref{lem:normalisation}(iii) and dividing by $\Gamma_a^2$ gives $k\In{k-1}(\rho)/\ck k(\rho)\to1$. Choose $k_1$ with
$\abs{k\In{k-1}(\rho)/\ck k(\rho)-1}\le\varepsilon$ for $k\ge k_1$, and put $k_0=\max(k_1,2)$.

Let $k_0\le k\le d+1$. A regular simplex exists by \cref{lem:simplex-law}(A)(ii). For a regular simplex $v$,
$\sum_i\Stab\rho{\Cell vi}=k\In{k-1}(\rho)$ by \cref{lem:simplex-law}(B)(iii), and $\ck k(\rho)>0$, since $k\ge2$ and
$\Gamma(1/(1+\rho))$, $k^{-(1-\rho)/(1+\rho)}$, the real power of $4\pi\log k>0$ and $\sqrt{1-\rho^2}$ are
positive (\cref{def:simplex-constant}); multiplying by $\ck k(\rho)$ gives the claim.
\end{proof}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. For \cref{thm:band,thm:simplex} they are declarations of batch \texttt{B0124} of
\cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}} and of the Lake project
\href{https://github.com/yifen9/math/tree/main/papers/P0042/lean}{\texttt{papers/P0042/lean}} of
\cite{li2026math}; a row that names a file \path{P0042/Theorems.lean} or another file of that Lake
project lists declarations of that project; in a row that names a file whose path begins with
\path{Mathlib/}, the names that begin with \texttt{ProbabilityTheory.} or \texttt{Real.} are full names
of declarations of Mathlib, contained in those files; all other declarations are declarations of batch
\texttt{B0124}. A path such
as \path{B0124/Statements/Main.lean} denotes the file
\path{batches/B0124/B0124/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\rev}, the commit of the tag \texttt{B0124}, and the names in it are relative to the
namespace \texttt{B0124}. The batch \texttt{B0124} contains, in its directory
\path{batches/B0124/B0070}, unchanged copies of those files of batch \texttt{B0070} of
\cite{clarelab2026math} that the files of \path{batches/B0124/B0124} import directly or indirectly;
a path such as \path{B0070/Statements/Main.lean} denotes the file
\path{batches/B0124/B0070/Statements/Main.lean} of \cite{clarelab2026math} at commit
\texttt{\StrLeft{\rev}{8}}, and the names in it are relative to the namespace \texttt{B0070}. A path
such as \path{P0042/Theorems.lean} denotes the file \path{papers/P0042/lean/P0042/Theorems.lean}
of \cite{li2026math}, and the names in it are relative to the namespace \texttt{P0042}. A path such
as \path{Mathlib/Probability/Distributions/Gaussian/Multivariate.lean} denotes that file of Mathlib
at the commit \texttt{fc4f59e5} on which batch \texttt{B0124} is built, recorded in
\path{batches/B0124/lake-manifest.json}, and the names in it are full names.

The statements of the paper are to be read with the conventions of the corresponding Lean
expressions. For real $x$ we put $x/0=0$ and $0^{-1}=0$, and $\sqrt t=0$ for $t<0$. The logarithm is
natural, $\log0=0$ and $\log x=\log\abs x$ for $x<0$. For $x>0$ put $x^y=\exp(y\log x)$, with $0^0=1$
and $0^y=0$ for $y\ne0$; in definitions with unrestricted real inputs we use Mathlib's extension
$x^y=\abs x^y\cos(\pi y)$ for $x<0$. Subtraction of natural numbers is truncated at zero; thus
$k-1=0$ when $k=0$ in natural-number exponents. $\Gamma$ is the Gamma function of Mathlib, which on
$(0,\infty)$ is Euler's Gamma function. Integrals are Bochner integrals: for a measure $\mu$ and a
function $f$ with values in a real normed space, $\int f\,\dd\mu$ is the integral of $f$ if the space
is complete and $f$ is $\mu$-integrable, and $0$ otherwise; $\int_Bf\,\dd\mu$ is the integral with
respect to the restriction of $\mu$ to $B$, and integrals over subsets of $\R$ without a measure are
taken with respect to Lebesgue measure. For real $a$ and $c$, $\int_a^cf(r)\,\dd r$ is the oriented
integral, equal to $\int_{(a,c]}f$ if $a\le c$ and to $-\int_{(c,a]}f$ if $c<a$. For a probability
measure $\mu$ and an arbitrary set $B$, $\mu(B)$ is the real number given by the outer measure of $B$;
it lies in $[0,1]$.

\input{leanmap}

\end{document}